\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,calc}
\definecolor{linkblue}{RGB}{0,103,148}
\definecolor{accblue}{RGB}{40,95,125}
\definecolor{accamber}{RGB}{161,107,36}
\definecolor{paleblue}{RGB}{232,241,246}
\definecolor{paleamber}{RGB}{248,240,228}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Haiman's vanishing conjecture, Schur positivity across ranks for Delta operators, and diagonal harmonics in superspace},pdfauthor={Eren Ercan}}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\OO}{\mathcal O}
\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}
\newcommand{\cH}{\mathcal H}
\newcommand{\cM}{\mathcal M}
\newcommand{\cG}{\mathcal G}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cA}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathfrak d}
\newcommand{\fC}{\mathfrak C}
\newcommand{\fX}{\mathfrak X}
\newcommand{\fN}{\mathfrak N}
\newcommand{\fS}{\mathfrak S}
\newcommand{\Np}{N_+}
\newcommand{\Fr}{\mathcal F}
\newcommand{\SF}{\mathbb S}
\newcommand{\Ht}{\widetilde H}

\newcommand{\bw}{\textstyle\bigwedge\nolimits}
\newcommand{\Bp}{B'}
\newcommand{\Bpd}{B'^{\,*}}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\gr}{gr}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Id}{Id}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\av}{av}
\newcommand{\RG}{\mathrm{R}\Gamma}
\newcommand{\RHom}{\mathrm{R}\!\Hom}
\newcommand{\R}{\mathrm{R}}

\title[Haiman's vanishing conjecture and Delta operators]{Haiman's vanishing conjecture, Schur positivity across ranks for Delta operators, and diagonal harmonics in superspace}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{26 December 2026}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\usepackage{tabularx}
\begin{document}
\begin{abstract}
We prove Haiman's vanishing conjecture for the Procesi and tautological bundles $P,B$ on the Hilbert scheme of points in the plane,
\[
 H^i(H_n,P^*\otimes B^{\otimes l})=H^i(Z_n,P^*\otimes B^{\otimes l})=0
 \qquad(i>0,\ n\ge1,\ l\ge0),
\]
where $Z_n$ is the zero fibre. The vanishing gives Schur positivity of $\Delta_{s_\rho} e_n$ and $\Delta'_{s_\rho}e_n$ for every partition $\rho$. We prove Zabrocki's conjecture on the coinvariants of two commuting alphabets and one exterior alphabet, and Bergeron's Delta-by-Skewing conjecture (Conjecture~1). The Vandermonde determinant generates the corresponding harmonics.

For higher diagonal coinvariants we realize every rectangular Schur skew by the complementary Delta operator and prove the full-column identity in any number of alphabets. We present the global sections by determinants and give polynomial quotients for products of primed and unprimed Schur Delta operators. Identifying marked points with ordered points gives Schur-positive differences between ranks $n+d$ and $n$ for every $d$. With independent weights the finite quotients retain their characters on the weight stabilizer. Bergeron's quotient formula holds through total degree $n$ for independent label weights if every nonempty subsum is nonzero. We prove Vandermonde generation in arbitrary alphabets through seven labels and, at every label $\mu\vdash n$, through degree $n-\mu_2$, up to the first possible relation among the polynomial representatives. At row shape $\lambda\vdash d$ with $h$ boxes beyond column three, generation holds for $\mu_1>\lceil(d+h)/2\rceil$ and Bergeron's second skew identity holds for $\mu_1>\lceil(d+h)/2\rceil+2$.
\end{abstract}
\maketitle
\begingroup
\setcounter{tocdepth}{1}\small
\tableofcontents
\endgroup
\clearpage
\begin{table}[!htbp]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{11.5cm}@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\
\midrule
Vanishing&$H^i(H_n,P^*\otimes B^{\otimes l})=0$ for $i>0$ and all $n\ge1$, $l\ge0$ (Theorem~\ref{thm:A}, Section~\ref{sec:vanishing}).\\
Other surfaces&The vanishing theorem and the filtration hold for tensor products of tautological bundles on the Hilbert schemes of points of every smooth surface (Theorem~\ref{thm:surfaces}).\\
Global sections&$\Gamma(H_n,P^*\otimes B^{\otimes l})$ is given by congruences for each pair of points, with a filtration by covariants of commuting matrices and determinant generators over the point coordinates (Theorems~\ref{thm:sections}, \ref{thm:detgen}).\\
Delta operators&$\Delta_{s_\lambda}e_n$ and $\Delta'_{s_\lambda}e_n$ are Schur positive for every $\lambda$; closed formulas at $t=1/q$ and at $q=t=1$ (Theorem~\ref{thm:B}, Section~\ref{sec:delta}).\\
Exchange of ranks&The bigraded modules on $n$ points with $m-1$ tensor factors and on $m$ points with $n-1$ factors agree on $S_{n-1}\times S_{m-1}$ (Theorem~\ref{thm:C}).\\
Superspace coinvariants&$\Fr_{R_n}=\sum_bu^b\Delta'_{e_{n-1-b}}e_n$ for every $n$ (Theorem~\ref{thm:D}); $\dim R_n=\frac1{2n+2}\sum_k\binom{n+1}kk^n$ (Corollary~\ref{cor:dim}).\\
Restriction&Theorem~\ref{thm:restriction} gives Schur-positive differences across ranks. Theorem~\ref{thm:graphs} realizes the quotient on graphs of assignments.\\
Label weights&Theorem~\ref{thm:independent} determines the finite locus and its character. Theorem~\ref{thm:associated} gives associated primes, depth and the Cohen--Macaulay locus.\\
Vandermonde module&$(e_b^\perp\otimes\Id)\cE_n(q,t)=\Delta'_{e_{n-1-b}}e_n$ (Theorem~\ref{thm:E}); $\Delta_n(X)$ generates all harmonics with two even rows and one odd row, and all components with $\lambda_3\le1$ in any number of alphabets (Theorem~\ref{thm:F}).\\
Second skew&Theorem~\ref{thm:second} proves generation for $d\le n-\mu_2$ or $\mu_1>L(\lambda)$ and Bergeron's second skew identity at $\mu_1>L(\lambda)+2$, with $L$ given by \eqref{eq:budget}.\\
Higher coinvariants&$(s_\kappa^\perp\otimes\Id)\cE_n^{(m)}(q,t)=\Delta'_{s_{\kappa^\vee}}e_n$ for $\kappa_1\le m$, with $\kappa^\vee$ the complement of $\kappa$ in $(m^{n-1})$; $(e_{n-1}^\perp\otimes\Id)\cE_n^{(m)}=\cE_n^{(m-1)}$; $\cE_4^{(m)}$ for every $m$ in any number of alphabets, of dimension $(m+1)^4(4m+1)^2$ in three alphabets (Theorem~\ref{thm:G}, Section~\ref{sec:higher}).\\
Any number of alphabets&Bergeron's character formula through degree $n$ extends to independent weights (Lemma~\ref{lem:weighteddelete}). For $n\le7$ the Vandermonde determinant generates the diagonal harmonics in every number of alphabets; in three alphabets the dimension is $2^n(n+1)^{n-2}$ (Theorem~\ref{thm:H}, Section~\ref{sec:any}).\\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Principal results.}
\label{tab:results}
\end{table}

\section{Introduction}\label{sec:intro}

Let $H_n=\Hilb^n(\C^2)$ be the Hilbert scheme of $n$ points in the plane. Its tautological bundle $B$ has rank $n$ and fibre $\C[x,y]/I$ at an ideal $I$. Its Procesi bundle $P$ has rank $n!$, and $S_n$ acts on every fibre by the regular representation. Haiman proved that $H^i(H_n,P\otimes B^{\otimes l})=0$ for $i>0$ and deduced the character of the diagonal coinvariants \cite{Hai02}. He conjectured the same vanishing for the dual bundle $P^*$, which is isomorphic to $P\otimes\OO(-1)$ up to the sign character and is therefore less positive than $P$.

\begin{maintheorem}[Haiman's vanishing conjecture]\label{thm:A}
For all $n\ge1$, $l\ge0$ and $i>0$,
\[
H^i(H_n,\,P^*\otimes B^{\otimes l})=0,\qquad H^i(Z_n,\,P^*\otimes B^{\otimes l})=0,
\]
where $Z_n\subset H_n$ is the zero fibre of the map $H_n\to S^n\C^2$.
\end{maintheorem}

This is \cite[Conjecture~3.22]{Hai02}. By Schur--Weyl duality it is equivalent to the vanishing of the higher cohomology of $P^*\otimes\SF_\lambda B$ for every Schur functor $\SF_\lambda$.

\subsection{Delta operators}
Let $\Ht_\mu(Z;q,t)$ be the modified Macdonald polynomials, let $B_\mu=\sum_{(r,s)\in\mu}q^rt^s$ be the sum over the cells of $\mu$, and for a symmetric function $f$ put
\begin{equation}\label{eq:Delta}
\Delta_f\Ht_\mu=f[B_\mu]\,\Ht_\mu,\qquad \Delta'_f\Ht_\mu=f[B_\mu-1]\,\Ht_\mu .
\end{equation}
In degree $n$ one has $\nabla=\Delta_{e_n}=\Delta'_{e_{n-1}}$. Let $\Tr:B\to\OO$ be the trace and $\Bp=\ker\Tr$, so that $B=\OO\oplus\Bp$. We write $[k]_q=1+q+\dots+q^{k-1}$.

\begin{maintheorem}[Delta operators]\label{thm:B}
Let $\lambda$ be a partition of $l$ and let $n\ge1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The symmetric functions $\Delta_{s_\lambda}e_n$ and $\Delta'_{s_\lambda}e_n$ are Schur positive. They are the Frobenius series of $\sgn\otimes H^0(Z_n,P^*\otimes\SF_\lambda B)$ and $\sgn\otimes H^0(Z_n,P^*\otimes\SF_\lambda\Bp)$.
\item At $t=1/q$,
\[
\Delta_{s_\lambda}e_n\bigr|_{t=1/q}=q^{-(n-1)l}\;s_\lambda(1,q,\dots,q^{n-1})\;\frac{e_n\bigl[[l+1]_q\,Z\bigr]}{[l+1]_q}.
\]
Hence $\dim H^0(Z_n,P^*\otimes\SF_\lambda B)=s_\lambda(1^n)\,(l+1)^{n-1}$.
\end{enumerate}
\end{maintheorem}

Our $P^*$ has the contragredient action. In particular $\sgn\otimes P^*=P\otimes\OO(-1)$ by the alternating pairing, so for $\lambda=\varnothing$ the character in (i) is $e_n$.

The positivity of $\Delta_{s_\lambda}e_n$ was conjectured by Bergeron, Garsia, Haiman and Tesler \cite{BGHT99}, \cite[Conjecture~3.20]{Hai02}, and that of $\Delta'_{s_\lambda}e_n$ was observed by Haglund and Wilson \cite{HRS18}. For $\lambda$ with $n$ parts it is a theorem of Haiman \cite{Hai02}. For $\lambda$ with one row or one column it follows from the extended Delta theorem \cite{BHMPS23}. For $\lambda=(1^n)$ part (ii) is the known formula for $\nabla e_n$, with dimension $(n+1)^{n-1}$.

The factor $s_\lambda(1^n)$ is the rank of $\SF_\lambda B$, and $(l+1)^{n-1}$ depends only on the number of tensor factors. For all of $B^{\otimes l}$ with $l=m-1$ the dimension is $n^{m-1}m^{n-1}$. This is the number of spanning trees of $K_{n,m}$ \cite{Sco62}, which is symmetric in $n$ and $m$. The next theorem lifts the symmetry to the bigraded modules. 

\begin{maintheorem}[Exchange of $n$ and $m$]\label{thm:C}
Let $n,m\ge1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item There is an isomorphism of bigraded $S_{n-1}\times S_{m-1}$-modules
\[
H^0\bigl(Z_n,P^*\otimes B^{\otimes(m-1)}\bigr)\cong H^0\bigl(Z_m,P^*\otimes B^{\otimes(n-1)}\bigr).
\]
\item Suppose that $n$ and $m$ are coprime. Then there is an $S_m$-stable closed subscheme $\cZ_{n,m}$ of the $m$-fold fibre product of the universal family over $H_n$, with underlying space $Z_n$, such that the bigraded $S_n\times S_m$-modules $\cM_{n,m}=H^0(\cZ_{n,m},P^*)$ satisfy
\[
\cM_{n,m}\cong\cM_{m,n},\qquad
\cM_{n,m}\bigr|_{S_n\times S_{m-1}}\cong H^0\bigl(Z_n,P^*\otimes B^{\otimes(m-1)}\bigr).
\]
At $t=1/q$ the Frobenius series of $\cM_{n,m}$ is
\[
q^{-(n-1)(m-1)}\;\frac{h_n\bigl[[m]_qZ\bigr]}{[m]_q}\;\frac{h_m\bigl[[n]_qW\bigr]}{[n]_q}.
\]
\end{enumerate}
\end{maintheorem}

Multiplied by $q^{-(n-1)(m-1)/2}$, the two factors in part (ii) are the graded characters of the finite-dimensional irreducible representations $L_{m/n}$ and $L_{n/m}$ of the rational Cherednik algebras of $S_n$ and $S_m$ with parameters $m/n$ and $n/m$ \cite{BEG03}.

\subsection{Coinvariants in superspace}
Let $S_n$ permute the indices of three sets of variables
\[
X=(x_1,\dots,x_n),\qquad Y=(y_1,\dots,y_n),\qquad \Theta=(\theta_1,\dots,\theta_n),
\]
where the $x_i,y_i$ commute and the $\theta_i$ anticommute. Put
\begin{equation}\label{eq:Rn}
R_n=\C[X,Y,\Theta]/J_n,\qquad J_n=\bigl\langle\,\C[X,Y,\Theta]^{S_n}_+\,\bigr\rangle ,
\end{equation}
where $+$ denotes the invariants without constant term. The degree in $\Theta$ gives $R_n=\bigoplus_{b\ge0}R_{n,b}$. The ring $R_{n,0}$ is the ring of diagonal coinvariants, whose Frobenius series is $\nabla e_n$ \cite{Hai02}. Zabrocki introduced $R_n$ as a module for the Delta conjecture \cite{Zab19}. Write $\Fr_N(Z;q,t,u)$ for the Frobenius series of a graded $S_n$-module $N$; the variables $q,t,u$ record the degrees in $X,Y,\Theta$.

\begin{maintheorem}[Zabrocki's conjecture]\label{thm:D}
For every $n\ge1$,
\[
\Fr_{R_n}(Z;q,t,u)=\sum_{b=0}^{n-1}u^b\,\Delta'_{e_{n-1-b}}e_n .
\]
\end{maintheorem}

The symmetric functions $\Delta'_{e_a}e_n$ form one side of the Delta conjecture of Haglund, Remmel and Wilson \cite{HRW18}, whose rise version is a theorem \cite{DM22,BHMPS23}. Their values at $q=t=1$ are contained in Theorem~\ref{thm:B}.

\begin{corollary}\label{cor:dim}
For every $n\ge1$,
\[
\sum_{b\ge0}u^b\dim R_{n,b}=\frac1{(n+1)(1+u)}\sum_{k=1}^{n+1}\binom{n+1}k k^n\,u^{\,n+1-k},
\quad\
\dim R_n=\frac1{2n+2}\sum_{k=1}^{n+1}\binom{n+1}k k^n .
\]
\end{corollary}

The first values of $\dim R_n$ are $1$, $4$, $28$, $288$, $3936$, $67328$, $1385728$. 
A second module with the same series is defined in infinitely many alphabets of $n$ commuting variables, denoted $x^{(0)},x^{(1)},\dots$ Let $\cE_n$ be the smallest space of polynomials that contains the Vandermonde determinant $\Delta_n(x^{(0)})=\prod_{i<j}(x^{(0)}_i-x^{(0)}_j)$ and is closed under all partial derivatives and all higher polarization operators
\begin{equation}\label{eq:pol}
E^{(r)}_{a,b}=\sum_{i=1}^n x_i^{(a)}\Bigl(\frac{\partial}{\partial x_i^{(b)}}\Bigr)^{r},\qquad r\ge1 .
\end{equation}
This is a $\GL_\infty\times S_n$-module \cite[Section~2.1]{Be20}. Its character is a sum of products $s_\lambda\otimes s_\mu$, also denoted $\cE_n$. Setting the $\GL_\infty$-variables to $(q,t,0,0,\dots)$ gives $\nabla e_n$ \cite{Hai02}.

\begin{maintheorem}[Delta-by-Skewing]\label{thm:E}
For $n=a+b+1$ with $a,b\ge0$,
\[
\bigl((e_b^\perp\otimes\Id)\,\cE_n\bigr)(q,t;Z)=\Delta'_{e_a}e_n .
\]
\end{maintheorem}

This is Conjecture~1 of \cite{Be20,Be24}, and the staircase case of the skewing property for triangular partitions \cite[Property~3.4]{Be25}. Conjectures~2 and~3 of \cite{Be20} are proved in \cite{Erc26}, and Conjecture~4 in \cite{BCJLR26,Erc26}. Theorem~\ref{thm:E} completes the list. For $n=3$,
\[
\cE_3=1\otimes s_3+(s_1+s_2)\otimes s_{21}+(s_{11}+s_3)\otimes s_{111},
\]
and removing vertical strips from the left factors gives
\begin{align*}
b=0:&\quad s_3+(q+t+q^2+qt+t^2)s_{21}+(qt+q^3+q^2t+qt^2+t^3)s_{111}=\nabla e_3,\\
b=1:&\quad (1+q+t)s_{21}+(q+t+q^2+qt+t^2)s_{111}=\Delta'_{e_1}e_3,\\
b=2:&\quad s_{111}=e_3 .
\end{align*}
The dimensions $16$, $11$, $1$ add to $28$. Since $e_1^\perp=h_1^\perp$, the case $b=1$ is also the part of degree one in a third commuting alphabet, for every $n$.

Theorems~\ref{thm:D} and~\ref{thm:E} have the same right side because the superspace harmonics are generated by the Vandermonde determinant. Let
\[
\cH_n=\{g\in\C[X,Y,\Theta]:\ p(\partial)g=0\ \text{ for all }p\in\C[X,Y,\Theta]^{S_n}_+\}
\]
be the space of superspace diagonal harmonics, and put
\begin{equation}\label{eq:EF}
E_r=\sum_{i=1}^ny_i\,\partial_{x_i}^{\,r},\qquad F_r=\sum_{i=1}^n\theta_i\,\partial_{x_i}^{\,r}\qquad(1\le r\le n-1).
\end{equation}
For a vector space $V$ spanned by $k$ commuting alphabets let $\cH_n(V)\subset\Sym(V\otimes\C^n)$ be the space of diagonal harmonics in these alphabets.

\begin{maintheorem}[Generation by the Vandermonde]\label{thm:F}
\textup{(i)} The space $\cH_n$ is spanned by the polynomials
\[
\partial_{x_1}^{\beta_1}\cdots\partial_{x_n}^{\beta_n}\;E_1^{m_1}\cdots E_{n-1}^{m_{n-1}}\;F_{r_1}\cdots F_{r_b}\;\Delta_n(X).
\]
\textup{(ii)} Let $V$ be the span of finitely many of the alphabets $x^{(a)}$ and let $\lambda_3\le1$. The $\SF_\lambda V$-isotypic component of $\cH_n(V)$ is contained in $\cE_n$. If $C_\lambda$ is its multiplicity space, then
\[
\sum_{\lambda_3\le1}s_\lambda(q,t\,|\,u)\,\Fr_{C_\lambda}(Z)=\sum_{b=0}^{n-1}u^b\,\Delta'_{e_{n-1-b}}e_n,
\qquad
s_\lambda(q,t\,|\,u)=\sum_{b\ge0}u^b(e_b^\perp s_\lambda)(q,t).
\]
\end{maintheorem}

For $\Theta=\varnothing$ part (i) is Haiman's theorem that the operators $E_r$ and the derivatives generate the diagonal harmonics from $\Delta_n(X)$ \cite[Theorem~4.2]{Hai02}. The super Schur functions $s_\lambda(q,t\,|\,u)$ with $\lambda_3\le1$ are linearly independent, so the identity in part (ii) determines every $C_\lambda$ in this range.

\subsection{Higher diagonal coinvariants}
For a finite-dimensional vector space $V$ let $\cA_V\subset\Sym(V\otimes\C^n)$ be the ideal generated by the alternating polynomials and $J_n(V)$ the ideal generated by the $S_n$-invariants without constant term. For $m\ge1$ consider the $\GL(V)\times S_n$-module
\begin{equation}\label{eq:Rnm}
R_n^{(m)}(V)=\sgn^{\otimes(m-1)}\otimes\cA_V^{\,m-1}/J_n(V)\,\cA_V^{\,m-1}=\bigoplus_\lambda\SF_\lambda V\otimes C_\lambda^{(m)},
\end{equation}
where the $S_n$-modules $C_\lambda^{(m)}$ do not depend on $V$. Put $\cE_n^{(m)}=\sum_\lambda s_\lambda\otimes\Fr_{C_\lambda^{(m)}}$ and $\cE_n^{(0)}=1\otimes e_n$. For $m=1$ these are the diagonal coinvariants in $\dim V$ alphabets. For $\dim V=2$ the Frobenius series is $\nabla^me_n$ \cite{Hai02}. For $\dim V=3$ the modules were introduced by Bergeron and Pr\'eville-Ratelle \cite{BPR12}. In \cite{Be25} the character $\cE_n^{(m)}$ belongs to the triangular partition $m\delta_n=((n-1)m,\dots,2m,m)$.

For a partition $\kappa$ contained in the rectangle $(m^{n-1})$ with $n-1$ rows of length $m$ let $\kappa^\vee=(m-\kappa_{n-1},\dots,m-\kappa_1)$ be its complement.

\begin{maintheorem}[Higher diagonal coinvariants]\label{thm:G}
Let $n\ge2$ and $m\ge1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item Let $\kappa$ be a partition with $\kappa_1\le m$. If $\kappa$ has fewer than $n$ parts, then
\[
\bigl((s_\kappa^\perp\otimes\Id)\,\cE_n^{(m)}\bigr)(q,t;Z)=\Delta'_{s_{\kappa^\vee}}\,e_n .
\]
Otherwise the left side is zero. In particular
\[
\bigl((e_b^\perp\otimes\Id)\,\cE_n^{(m)}\bigr)(q,t;Z)=\Delta'_{e_{n-1-b}}\nabla^{\,m-1}e_n\qquad(0\le b\le n-1).
\]
\item In any number of alphabets, $(e_{n-1}^\perp\otimes\Id)\,\cE_n^{(m)}=\cE_n^{(m-1)}$, and $C_\lambda^{(m)}=0$ if $\lambda$ has $n$ or more parts.
\item Write $\nabla^ke_4=\sum_\nu s_\nu(q,t)\,F^{(k)}_\nu$, where $\nu$ runs over partitions with at most two parts. Then
\[
\cE_4^{(m)}=\sum_{i=0}^m\sum_\nu s_{(\nu_1+i,\,\nu_2+i,\,i)}\otimes F_\nu^{(m-i)} .
\]
\item Let $n\le4$ and $\dim V=3$. At $q_1=q_2=q_3=1$ the Frobenius series of $R_n^{(m)}(V)$ is
\begin{equation}\label{eq:tamari}
\cE_n^{(m)}(1,1,1;Z)=\sum_{|\lambda|=n}(-1)^{n-\ell(\lambda)}\,(mn+1)^{\ell(\lambda)-2}\prod_i\binom{(m+1)\lambda_i}{\lambda_i}\;\frac{p_\lambda}{z_\lambda},
\end{equation}
and $\dim R_n^{(m)}(V)=(m+1)^n(mn+1)^{n-2}$.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:shift} gives each $C_\lambda^{(m)}$ with $\lambda_3\le m$ from a single two-variable Schur coefficient. It also proves Schur positivity on $e_n$ for the product of any primed Schur Delta operator and the operator with eigenvalue $s_\eta[B_\mu-1-q-t]$ whenever $\ell(\eta)\le n-2$. This length bound is sharp. For longer indices we give a complete sign criterion.

Every $\Delta'_{s_\eta}e_n$ with $\ell(\eta)\le n-1$ occurs in part (i). Take $m=\max(1,\eta_1)$ and $\kappa=\eta^\vee$. When $\ell(\eta)<n-1$, this requires the boundary $\kappa_1=m$. For $\kappa=\varnothing$ the result is $\nabla^me_n$. For $\kappa=(d)$ the left side is the part of degree $d$ in a third commuting alphabet. The second identity of (i) proves Bergeron's Property~3.4 \cite{Be25} on every multiple of the staircase. Part (ii) removes a full staircase by skewing with $e_{n-1}$ and gives the upper bound in his Coefficient-Length conjecture for these shapes. The staircase being removed is $\delta(n)$ in Bergeron's notation. The right side of \eqref{eq:tamari} is, up to the sign character, the character of $S_n$ on the labelled intervals of the $m$-Tamari lattice \cite{BCP13}. Formula \eqref{eq:tamari} was conjectured for all $n$ in \cite{BPR12} and proved there for $n=3$.

\subsection{Any number of alphabets}
For $m=1$ write $C_\lambda=C_\lambda^{(1)}$, so $\bigoplus_\lambda\SF_\lambda V\otimes C_\lambda$ is the ring of diagonal coinvariants in $\dim V$ alphabets. The conjugate of $\lambda$ is written $\lambda'$.

\begin{maintheorem}[Diagonal harmonics in any number of alphabets]\label{thm:H}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item If $C_\lambda\ne0$, then $\lambda'_1+\lambda'_2\le n-1$, and $C_\mu\ne0$ for every $\mu\subseteq\lambda$.
\item If $n\le6$, then $C_\lambda\ne0$ only for $\lambda_3\le1$, and all $C_\lambda$ are determined by
\[
\sum_\lambda s_\lambda(q,t\,|\,u)\,\Fr_{C_\lambda}=\sum_{b=0}^{n-1}u^b\,\Delta'_{e_{n-1-b}}e_n .
\]
\item If $n\le7$, then $\cH_n(V)$ is contained in $\cE_n$ for every $V$: the Vandermonde determinant generates the diagonal harmonics in any number of alphabets.
\item If $n\le7$ and $\dim V=3$, then the Frobenius series of $\cH_n(V)$ at $q_1=q_2=q_3=1$ is \eqref{eq:tamari} with $m=1$, and $\dim\cH_n(V)=2^n(n+1)^{n-2}$.
\end{enumerate}
\end{maintheorem}

The dimensions in part (iv) are $4,32,400,6912,153664,4194304$ for $n=2,\dots,7$. The alternating components have dimensions $3,13,68,399,2530,16965$, the numbers of intervals in the Tamari lattices. The formula $2^n(n+1)^{n-2}$ was found experimentally by Haiman \cite{Hai94}, who also expected the operator theorem to hold in more than two alphabets \cite{Hai02}. For $n\le5$ the characters in three alphabets are listed in \cite{BPR12}. For $n\le6$ the proof uses only Theorem~\ref{thm:F} and the orthogonal group $\mathrm O(n-1)\supset S_n$. For $n=7$ there are $26$ further components, all with three rows and $\lambda_3\ge2$. We determine them by a computation modulo a prime that gives equal lower and upper bounds (Section~\ref{ss:seven}).

\subsection{Schur positivity across ranks}

Write $s_\rho^\perp$ for the Hall adjoint of multiplication by $s_\rho$ in the Frobenius alphabet $Z$. A Schur index of size $d$ can enter in two different ways. One may start in rank $n+d$ and take the $\rho$-multiplicity space on the last $d$ labels, or start in rank $n$ and apply $\Delta_{s_\rho}$. The first module maps onto the second.

\begin{maintheorem}[Restriction and Delta operators]\label{thm:restriction}
For $n\ge1$, $d\ge0$, $\rho\vdash d$, $0\le i<n$ and arbitrary partitions $\lambda,\mu$, put $F=\Delta_{s_\lambda}\Delta'_{s_\mu}$. Then
\begin{equation}\label{eq:restrictionDelta}
  \boxed{\ s_\rho^\perp\bigl(F\Delta'_{e_{i+d}}e_{n+d}\bigr)
              -\Delta_{s_\rho}F\Delta'_{e_i}e_n\ }
\end{equation}
has nonnegative integer coefficients in $s_{(a,b)}(q,t)s_\nu[Z]$. One may take for $F$ any product of primed and unprimed Schur Delta operators.
\end{maintheorem}

In particular, put $F=1$ and $i=0$. Every $\Delta_{s_\rho}e_n$ occurs as the character of a quotient of the $\rho$-multiplicity space in exterior degree $n-1$ of $R_{n+d}$. At $i=n-1$ the comparison is between $s_\rho^\perp\nabla e_{n+d}$ and $\Delta_{s_\rho}\nabla e_n$. In both cases the map evaluates the last $d$ points on the first $n$ in all possible ways. The relations have to be imposed on the resulting families of polynomials, before one separates the assignments. Theorem~\ref{thm:graphs} constructs the marked modules for every power of the alternating ideal and determines their finite locus with independent weights.

\subsection{Outline of the proofs}
A section of $P^*\otimes B^{\otimes l}$ is a family of polynomials $g_f\in\C[X,Y]$ indexed by the maps $f:\{1,\dots,l\}\to\{1,\dots,n\}$; the component $g_f$ is the coefficient where the $j$-th tensor factor is evaluated at the point $P_{f(j)}$. The scheme $H_n$ is the quotient by $\GL_n$ of the set of triples $(x,y,v)$, where $x$ and $y$ are commuting $n\times n$ matrices and $v\in V=\C^n$ is a cyclic vector. In these coordinates the section becomes the $\GL_n$-equivariant function
\begin{equation}\label{eq:intropole}
\sum_f\;g_f(P_1,\dots,P_n)\;\prod_{i=1}^nv_i^{\,|f^{-1}(i)|-1}\;\,e_{f(1)}\otimes\cdots\otimes e_{f(l)}\otimes\det\nolimits^{-1}
\end{equation}
on the set where $x$ and $y$ are diagonal. The term of $f$ has a pole at $v_i=0$ if and only if $f$ misses the value $i$. The sections with $g_f=0$ for every $f$ that is not surjective are therefore the ones that extend to all vectors $v$. They form a module of $\GL_n$-covariants. Ginzburg proved that the normalized isospectral commuting variety is Cohen--Macaulay \cite{Gin12}, and $\GL_n$ is reductive, so this module has large depth along the small diagonal $P_1=\dots=P_n$. The components with $|f(\{1,\dots,l\})|=m<n$ involve only $m$ points at a time and are controlled by induction on $n$. Local cohomology along the small diagonal then gives Theorem~\ref{thm:A} (Section~\ref{sec:vanishing}).

Haiman's Koszul resolution of $\OO_{Z_n}$ and localization turn Theorem~\ref{thm:A} into Theorem~\ref{thm:B}(i). The generating series of the modules in Theorem~\ref{thm:C} is symmetric by the reciprocity of Macdonald and Koornwinder. At $t=1/q$ only hooks contribute to it, and the symmetry then forces the product formula.

For the superspace coinvariants, let $a(\zeta)=\sum_{r=1}^{n-1}a_r\zeta^r$ and $\alpha(\zeta)=\sum_{r=1}^{n-1}\alpha_r\zeta^r$ have commuting coefficients $a_r$ and anticommuting coefficients $\alpha_r$. The substitution
\[
\tau_n:\quad x_i\mapsto\zeta_i,\qquad y_i\mapsto a(\zeta_i),\qquad\theta_i\mapsto\alpha(\zeta_i)
\]
with values in the coinvariants of $\C[\zeta_1,\dots,\zeta_n]$ and the parameters $a_r,\alpha_r$ has as its kernel the annihilator of the module generated by $\Delta_n(X)$ (Section~\ref{sec:vandermonde}). The curves $y=a(x)$, cut by $x^n=0$, form an open chart of $Z_n$, on which $\tau_n$ is the evaluation of functions at the points. This gives maps
\begin{equation}\label{eq:summary}
\begin{tikzcd}[column sep=2.1em]
\C[X,Y]\otimes\bw^b\Theta\arrow[r,two heads]\arrow[rrr,bend left=16,"\tau_n"]
&R_{n,b}\arrow[r]&H^0(Z_n,P\otimes\bw^b\Bpd)\arrow[r,hook]&C_n[a_\bullet]\otimes\bw^b\langle\alpha_\bullet\rangle ,
\end{tikzcd}
\end{equation}
where $C_n=\C[\zeta_1,\dots,\zeta_n]/(e_1,\dots,e_n)$. Since $P\otimes\bw^b\Bpd$ is $\sgn\otimes P^*\otimes\bw^{n-1-b}\Bp$, Theorem~\ref{thm:B} gives the Frobenius series of the third space. Theorem~\ref{thm:A} for $n$ and $n+1$ points gives explicit generators of the kernel of the restriction of sections to $Z_n$. It follows that the middle map is an isomorphism (Section~\ref{sec:super}), and this gives Theorems~\ref{thm:D}, \ref{thm:E} and~\ref{thm:F}.

For Theorem~\ref{thm:G} let $j<m$ and consider $j$ anticommuting alphabets. Every product of $m-1$ alternating elements is a section of $P\otimes\OO(m-1)\otimes\bw^{b_1}B^*\otimes\cdots\otimes\bw^{b_j}B^*$. Since $\bw^bB^*\otimes\OO(1)\cong\bw^{n-b}B$, this bundle is a summand of some $P\otimes B^{\otimes l}$, whose sections are known by Haiman's theorem, and they are spanned by such products. For $j=m$ one determinant twist is missing. We resolve sections by deleting labels and simultaneously take the quotient by insertions of units in the marked slots. A support dimension bound leaves a single determinant generator on surjections. Eliminating its columns in a block determinant produces $m-1$ alternating minors and separates the marked points. Averaging over these points gives the kernel on $Z_n$, completing part (i). For part (ii) the alternating elements with one anticommuting alphabet are written as Hodge duals $*\omega$ of decomposable multivectors. The product $*\omega\wedge*\omega'$ is a combination of elements $*\omega''$ whose coefficients are alternating polynomials without $\Theta$, and in degree $n-1$ one factor $\cA_V$ splits off. Parts (iii) and (iv) follow from (ii) and the case of two alphabets.

The bound in Theorem~\ref{thm:H}(i) comes from the invariants of degree two, which generate the invariants of $\mathrm O(n-1)$. For $n\le6$ it excludes all partitions with $\lambda_3\ge2$, and the remaining ones are seen by two commuting alphabets and one anticommuting alphabet.

\subsection{Earlier results}
Ginzburg described $\Gamma(H_n,P\otimes B^{\otimes l})$ by covariants of commuting matrices \cite[Theorem~1.9.1]{Gin12}. The bundle $P^*\otimes P\otimes B$ has higher cohomology on $H_6$ \cite[Section~2.3]{CO26}, so the vanishing does not extend to all bundles $P^*\otimes P\otimes B^{\otimes l}$. The symmetric functions $\Delta'_{s_\lambda}e_n$ at $t=0$ were computed by Haglund, Rhoades and Shimozono \cite{HRS18}, and the formula of Theorem~\ref{thm:B}(ii) for $\Delta_{e_k}e_n$ is in \cite{HRW18}. The alternating component of Theorem~\ref{thm:D} was proved by Gonz\'alez, Lentfer and Mularczyk \cite{GLM26}. The quotient $Y=0$ of $R_n$ is the superspace coinvariant ring; its Frobenius series was determined by Murai, Rhoades and Wilson \cite{MRW26}, and its Hilbert series and Vandermonde generation by Rhoades and Wilson \cite{RW24}. Lentfer proved that the coinvariants in any bosonic and fermionic alphabets have a common system of multiplicities \cite{Len26}, as Bergeron had conjectured \cite{Be20b}. The coinvariants in two anticommuting alphabets are due to Kim and Rhoades \cite{KR22}.

For comparison, in total degree $D\ge3$ the character in arbitrary commuting alphabets is known for $n\ge\max(D,2D-7)$ and Vandermonde generation for $n\ge2D-3$ \cite[Theorems~12.10 and~14.5]{Erc26}. Gonz\'alez and Manosalva \cite[Theorem~1.1 and p.~2]{GM26} use the presentation and first relations of \cite[Proposition~10.4, Theorems~10.8--10.9 and Corollary~10.11]{Erc26} to choose explicit polynomial representatives grouped into Specht bases for $n\ge2D-4$. Their Corollary~7.2 also follows from that resolution, as they note. Theorems~\ref{thm:F} and~\ref{thm:H} here concern all degrees in the indicated shapes or ranks.

\subsection{Conventions}
All schemes are over $\C$ and $S_n$-characters are encoded by the Frobenius map into symmetric functions of an alphabet $Z$. The two-dimensional torus $\mathbb T$ acts on $\C^2$ so that $x$ and $y$ have weights $q$ and $t$. All bundles are $\mathbb T$-equivariant and all identities of characters are identities of $\mathbb T\times S_n$-characters. We write $M=(1-q)(1-t)$ and use plethystic brackets, so $p_k[Z/M]=p_k/((1-q^k)(1-t^k))$ and $p_k[[m]_qZ]=\frac{1-q^{mk}}{1-q^k}p_k$. The involution $\omega$ acts on symmetric functions and exchanges $e_n$ and $h_n$; tensoring with $\sgn$ applies $\omega$. Points of $(\C^2)^n$ are written $(P_1,\dots,P_n)$, $P_i=(x_i,y_i)$. We put $[n]=\{1,\dots,n\}$ and $I_{ab}=(x_a-x_b,\,y_a-y_b)\subset\C[X,Y]$.

\section{Sections on the Hilbert scheme}\label{sec:hilb}

\subsection{Notation and known results}\label{ss:known}
Let $F_n\subset H_n\times\C^2$ be the universal family and regard $B$ as the bundle of algebras on $H_n$ with $F_n=\Spec B$. Put
\[
\OO(1)=\bw^nB=\bw^{n-1}\Bp .
\]
The isospectral Hilbert scheme $X_n$ is the reduced fibre product of $H_n$ and $(\C^2)^n$ over $S^n\C^2$, with projections $\rho:X_n\to H_n$ and $\pi:X_n\to(\C^2)^n$. Its points are $(I,P_1,\dots,P_n)$, where $P_1,\dots,P_n$ is an ordering of the support of $I$ with multiplicities. Then $P=\rho_*\OO_{X_n}$. Evaluation at $P_i$ defines
\[
\ev_i:\rho^*B\to\OO_{X_n},\qquad \ev_i\in H^0(H_n,P\otimes B^*),\qquad \Tr=\sum_{i=1}^n\ev_i .
\]
The following results of Haiman are used throughout.

\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3.1em,itemsep=3pt]
\item\label{H1} $X_n$ is normal, Cohen--Macaulay and Gorenstein, $\omega_{X_n}=\rho^*\OO(-1)$, and $\rho$ is finite and flat of degree $n!$. The multiplication of $P$ followed by the projection to $P^{\sgn}=\OO(1)$ is a perfect pairing, so $P^*\cong P\otimes\OO(-1)\otimes\sgn$ \cite[Theorem~1, (44), (45)]{Hai01}.
\item\label{H2} $\pi$ is the blowup of $(\C^2)^n$ along the ideal $J$ generated by the alternating polynomials, and $J\OO_{X_n}\cong\rho^*\OO(1)$. Under this isomorphism $\beta_1\wedge\cdots\wedge\beta_n$ corresponds to $\det(\beta_i(P_j))$ \cite[Propositions~3.4.2 and~3.4.3]{Hai01}.
\item\label{H3} Let $[n]=S\sqcup S'$ and let $U\subset(\C^2)^n$ be an open set on which $P_i\ne P_j$ for $i\in S$, $j\in S'$. Over $U$ there is an isomorphism $X_n\cong X_S\times X_{S'}$ under which $\rho^*B$ is the direct sum of the pullbacks of the two tautological bundles \cite[Lemma~3.3.1]{Hai01}. Here $X_S$ and $H_S$ are the schemes for the points indexed by $S$.
\item\label{H4} $H^i(H_n,P\otimes B^{\otimes l})=0$ for $i>0$, and $H^0(H_n,P\otimes B^{\otimes l})$ is the image of $\C[X,Y][p_1,\dots,p_l]$ in the functions on the union of the subspaces $\{p_1=P_{f(1)},\dots,p_l=P_{f(l)}\}\subset(\C^2)^n\times(\C^2)^l$, where $f$ runs over the maps $[l]\to[n]$ and $\C[p_j]$ is the coordinate ring of the $j$-th factor $\C^2$ \cite[Theorem~2.1]{Hai02}. In particular $H^0(H_n,P)=\C[X,Y]$.
\item\label{H5} The zero fibre $Z_n\subset H_n$, the scheme-theoretic fibre of $H_n\to S^n\C^2$ over $0$, is reduced and has the resolution
\begin{equation}\label{eq:koszul}
\cdots\to B\otimes\bw^2(\Bp\oplus\OO^2)\to B\otimes(\Bp\oplus\OO^2)\to B\to\OO_{Z_n}\to0 .
\end{equation}
It is the Koszul complex over the algebra $B$ of the map $\Bp\oplus\OO^2\to B$ given by the inclusion of $\Bp$ and by the sections $x,y$ \cite[Propositions~2.3 and~2.4]{Hai02}.
\item\label{H6} The fibre of $P$ at the torus-fixed point $I_\mu$ has Frobenius series $\Ht_\mu$. For a $\mathbb T$-equivariant bundle $A$ on $H_n$ with fibre characters $A_\mu(q,t)$,
\begin{equation}\label{eq:local}
\sum_i(-1)^i\Fr_{H^i(H_n,P^*\otimes A)}=\omega\sum_{|\mu|=n}\frac{A_\mu\Ht_\mu}{w_\mu},\qquad
w_\mu=\prod_{c\in\mu}\bigl(q^{a(c)}-t^{l(c)+1}\bigr)\bigl(t^{l(c)}-q^{a(c)+1}\bigr),
\end{equation}
where $a(c)$ and $l(c)$ are the arm and leg of the cell $c$ \cite[Proposition~3.4 and (68)]{Hai02}.
\end{enumerate}

The zero fibre is irreducible of dimension $n-1$ \cite{Bri77}. The fibre of $H_n\to S^n\C^2$ over a cycle with $k$ distinct points has dimension $n-k$. Since $S^n\C^2$ is affine,
\begin{equation}\label{eq:cohdim}
H^i(H_n,\cG)=0\qquad\text{for }i\ge n\text{ and every quasicoherent }\cG .
\end{equation}
Since $\pi$ is projective and $(\C^2)^n$ and $X_n$ have dimension $2n$ and canonical sheaves $\OO$ and $\rho^*\OO(-1)$, Grothendieck duality and \ref{H4} give
\begin{equation}\label{eq:Pdual}
\RG(H_n,P^*)\cong\RHom_{\C[X,Y]}\bigl(\RG(H_n,P),\C[X,Y]\bigr)=\C[X,Y].
\end{equation}
The top cohomology of $P^*\otimes B^{\otimes l}$ vanishes as well. For $n\ge2$ choose a surjection $\OO^r\to B^{\otimes l}$, which exists because $B$ is generated by the monomials in $x$ and $y$, and let $\mathcal K$ be its kernel. In the exact sequence
\[
H^{n-1}(H_n,P^*)^{\oplus r}\to H^{n-1}(H_n,P^*\otimes B^{\otimes l})\to H^n(H_n,P^*\otimes\mathcal K)
\]
the first group is zero by \eqref{eq:Pdual} and the last by \eqref{eq:cohdim}. Hence
\begin{equation}\label{eq:top}
H^{n-1}(H_n,P^*\otimes B^{\otimes l})=0\qquad(n\ge2).
\end{equation}

\subsection{Sections in codimension one}\label{ss:codimone}
For $a\ne b$ let $U_{ab}\subset X_n$ be the open set where $P_c\ne P_d$ for all $\{c,d\}\ne\{a,b\}$. The points of $X_n$ over a point of $(\C^2)^n$ with $k$ distinct entries form a set of dimension $n-k$, and these points of $(\C^2)^n$ form a set of dimension $2k$. So the complement of the union of the $U_{ab}$, where $k\le n-2$, has codimension at least two. Since $X_n$ is normal, sections of vector bundles on $X_n$ are the same as sections on $\bigcup U_{ab}$.

By \ref{H2} and \ref{H3}, $U_{ab}$ is the blowup of an open subset of $(\C^2)^n$ along $\{P_a=P_b\}$. Let $D_{ab}$ be the exceptional divisor. Then $\rho^*\OO(1)|_{U_{ab}}=J\OO_{U_{ab}}=\OO(-D_{ab})$. Where the points are distinct, $\rho^*B$ has the basis of idempotents $\eps_1,\dots,\eps_n$ with $\eps_i(P_c)=\delta_{ic}$, and a section $\beta$ of $B$ is $\sum_i\beta(P_i)\eps_i$. The functions $1$ and $x$ on two colliding points are
\[
1=\eps_a+\eps_b,\qquad x=\tfrac12(x_a+x_b)(\eps_a+\eps_b)+\tfrac12(x_a-x_b)(\eps_a-\eps_b),
\]
and similarly for $y$. Since $(x_a-x_b,y_a-y_b)\OO_{U_{ab}}=\OO(-D_{ab})$,
\begin{equation}\label{eq:Blocal}
\begin{aligned}
\rho^*B|_{U_{ab}}&=\OO\,(\eps_a+\eps_b)\ \oplus\ \OO(-D_{ab})\,(\eps_a-\eps_b)\ \oplus\textstyle\bigoplus_{c\ne a,b}\OO\,\eps_c ,\\
\rho^*B^*|_{U_{ab}}&=\OO\,(\ev_a+\ev_b)\ \oplus\ \OO(D_{ab})\,(\ev_a-\ev_b)\ \oplus\textstyle\bigoplus_{c\ne a,b}\OO\,\ev_c .
\end{aligned}
\end{equation}
A rational function on $U_{ab}$ that is regular outside $D_{ab}$ is regular, because the centre of the blowup has codimension two. The images of the $U_{ab}$ cover the complement of a set of codimension four in $(\C^2)^n$, so a rational function that is regular on every $U_{ab}$ is a polynomial. A polynomial vanishes to order $k$ along $D_{ab}$ if and only if it lies in $I_{ab}^{\,k}$.

These facts describe the sections of every tensor bundle by conditions for each pair of points. We need three cases. For a finite set $S$ put
\[
\C[S]=\C[x_i,y_i:i\in S].
\]
For a map $f:[l]\to S$ let $\eps_f=\eps_{f(1)}\otimes\cdots\otimes\eps_{f(l)}$, and consider sums $g=\sum_fg_f\eps_f$ over all such maps with $g_f\in\C[S]$. Fix $a\ne b$ in $S$, a subset $A\subseteq[l]$ and a map $h:[l]\setminus A\to S\setminus\{a,b\}$. The terms of $g$ for which $f^{-1}(\{a,b\})=A$ and $f=h$ outside $A$ have a unique expansion
\begin{equation}\label{eq:expand}
\sum_{D\subseteq A}g_D\;(\eps_a-\eps_b)^{\otimes D}\otimes(\eps_a+\eps_b)^{\otimes A\setminus D}\otimes\eps_h,\qquad g_D\in\C[S],
\end{equation}
where $\eps_h$ is the tensor product of the $\eps_{h(j)}$, $j\notin A$, in the positions outside $A$.

\begin{definition}\label{def:N}
Let $N(S,l)$ be the $\C[S]$-module of all $g=\sum_fg_f\eps_f$ such that
\begin{equation}\label{eq:N}
g_D\in I_{ab}^{\,|D|-1}\qquad\text{whenever }|D|\ge2,
\end{equation}
for all $a\ne b$ in $S$, all $A\subseteq[l]$ and all $h$. Put $N(n,l)=N([n],l)$.
\end{definition}

For $l\le1$ there is no condition. For $l=2$ the conditions are $g_{aa}+g_{bb}-g_{ab}-g_{ba}\in I_{ab}$ for all $a\ne b$.

\begin{lemma}\label{lem:sections}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{sec-a} $H^0(H_n,P^*\otimes B^{\otimes l})=N(n,l)$, with $S_n$ permuting the indices of $x_i,y_i,\eps_i$.
\item\label{sec-b} $H^0(H_n,P\otimes\bw^bB^*\otimes B^{\otimes l})$ is the space of all $\sum_f\beta_f\otimes\eps_f$ with $\beta_f\in\C[X,Y]\otimes\bw^b\langle\theta_1,\dots,\theta_n\rangle$, $\theta_i=\ev_i$, that satisfy the following condition for all $a\ne b$. In the expansion in products of $\eps_a\pm\eps_b$, $\theta_a\pm\theta_b$ and the $\eps_c,\theta_c$ with $c\ne a,b$, the coefficient of a product with $k$ factors $\eps_a-\eps_b$ and $r$ factors $\theta_a-\theta_b$ lies in $I_{ab}^{\,k-r}$ whenever $k>r$.
\item\label{sec-c} $H^0(H_n,P\otimes P)=\{(g_\sigma)_{\sigma\in S_n}:g_\sigma\in\C[X,Y],\ g_\sigma-g_{(ab)\sigma}\in I_{ab}\text{ for all }a\ne b\text{ and }\sigma\}$, where $g_\sigma$ is the value at the ordering $(P_{\sigma(1)},\dots,P_{\sigma(n)})$ in the second factor.
\end{enumerate}
\end{lemma}

\begin{proof}
By \ref{H1} and \ref{H2}, $P^*\otimes A=\rho_*\bigl((J\OO_{X_n})^{-1}\otimes\rho^*A\bigr)$ as $S_n$-equivariant bundles, for every bundle $A$ on $H_n$: the function $\det(\beta_i(P_c))$ is alternating, which accounts for the factor $\sgn$ in \ref{H1}. On $U_{ab}$ one has $(J\OO)^{-1}=\OO(D_{ab})$. By \eqref{eq:Blocal} a section of $\OO(D_{ab})\otimes\rho^*B^{\otimes l}$ has the expansions \eqref{eq:expand} with $g_D$ a section of $\OO(D_{ab}-|D|D_{ab})$. For $|D|\le1$ this means that $g_D$ is regular, and for $|D|\ge2$ that $g_D$ vanishes to order $|D|-1$ along $D_{ab}$. This proves (a). The proof of (b) is the same, with $\OO$ in place of $\OO(D_{ab})$ and the weights of $\ev_a\pm\ev_b$ from \eqref{eq:Blocal}. For (c), near $D_{ab}$ the orderings come in pairs $\sigma,(ab)\sigma$ that are exchanged by a transposition, and $\rho^*P$ is the direct sum over the pairs of $\OO\,(1,1)\oplus\OO(-D_{ab})\,(1,-1)$, as in \eqref{eq:Blocal}.
\end{proof}

\section{The vanishing theorem}\label{sec:vanishing}

\subsection{Statement}\label{ss:statement}
For a finite set $S$ let $\Np(S,l)\subseteq N(S,l)$ be the submodule of all $g=\sum_fg_f\eps_f$ with $g_f=0$ unless $f:[l]\to S$ is surjective, and put $\Np(n,l)=\Np([n],l)$. For $\varnothing$ this means $\Np(\varnothing,0)=\C$ and $\Np(\varnothing,l)=0$ for $l>0$. Filter $N(n,l)$ by
\[
N(n,l)^{\ge m}=\{g\in N(n,l):\ g_f=0\ \text{ whenever }|f([l])|<m\}.
\]

\begin{theorem}\label{thm:sections}
Let $n\ge1$ and $l\ge0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{van-a} $H^i(H_n,P^*\otimes B^{\otimes l})=0$ for $i>0$, and $H^0(H_n,P^*\otimes B^{\otimes l})=N(n,l)$.
\item\label{van-b} Taking the components with $|f([l])|=m$ induces isomorphisms
\[
N(n,l)^{\ge m}/N(n,l)^{\ge m+1}\ \cong\ G_m:=\bigoplus_{S\subseteq[n],\,|S|=m}\Np(S,l)\otimes\C\bigl[[n]\setminus S\bigr]\qquad(0\le m\le n).
\]
\end{enumerate}
\end{theorem}

For $n=l=2$ the elements of $N(2,2)$ are the quadruples $(g_{11},g_{12},g_{21},g_{22})$ of polynomials with $g_{11}+g_{22}-g_{12}-g_{21}\in I_{12}$. The factor $G_1$ consists of all pairs $(g_{11},g_{22})$, and $G_2=\Np(2,2)$ of all pairs $(g_{12},g_{21})$ with $g_{12}+g_{21}\in I_{12}$.

The map in (b) is defined and injective for every $n$ and $l$. Let $g\in N(n,l)^{\ge m}$, $|S|=m$ and $a,b\in S$. If $h$ takes values in $S\setminus\{a,b\}$ and $f=h$ outside $A=f^{-1}(\{a,b\})$, then $f([l])\subseteq S$, and $g_f=0$ unless $f([l])=S$. So the condition \eqref{eq:N} for $a,b$ and $h$ is a condition on the components $g_f$ with $f([l])=S$, and these components form an element of $\Np(S,l)\otimes\C[[n]\setminus S]$.

\subsection{Surjective maps and commuting matrices}\label{ss:commuting}
Let $V=\C^n$ with basis $e_1,\dots,e_n$. Let $\fC\subset\mathfrak{gl}_n\times\mathfrak{gl}_n$ be the variety of pairs of commuting matrices, which is irreducible of dimension $n^2+n$ \cite{MT55}. Joint eigenvalues give a map $\fC\to S^n\C^2$. Let $\fX$ be the normalization of the reduced fibre product of $\fC$ and $(\C^2)^n$ over $S^n\C^2$. A point of $\fX$ has an image $(x,y)\in\fC$ and an ordering $(P_1,\dots,P_n)$ of the joint eigenvalues of $(x,y)$. A vector $v\in V$ is cyclic for $(x,y)$ if $\C[x,y]v=V$. Put
\[
T=\fX\times V,\qquad \fS=\{v\text{ is not cyclic for }(x,y)\}\subset T,\qquad T^\circ=T\setminus\fS .
\]
We use the following facts.

\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=3.1em,itemsep=3pt]
\item\label{C1} $\fX$ is irreducible and Cohen--Macaulay, and the map $\fX\to\fC$ is finite \cite[Theorem~1.3.4]{Gin12}.
\item\label{C2} $T^\circ$ is a $\GL_n$-torsor over $X_n$, with $(x,y,v)$ lying over the ideal $I=\{h\in\C[x,y]:h(x,y)v=0\}$. The bundle associated with the representation $V$ is $\rho^*B$, by the isomorphism $\C[x,y]/I\to V$, $h\mapsto h(x,y)v$ \cite[Section~8.2]{Gin12}. Indeed the triples $(x,y,v)$ with $v$ cyclic form a $\GL_n$-torsor over $H_n$. Its pullback to $X_n$ is the reduced fibre product with $(\C^2)^n$ over $S^n\C^2$, and it is normal by \ref{H1}.
\item\label{C3} The pairs $(x,y)\in\fC$ for which neither $x$ nor $y$ has a cyclic vector form a subset of codimension at least two \cite[Lemma~2.6.4]{Gin12}.
\item\label{C4} The variety $\fN\subset\fC$ of pairs of commuting nilpotent matrices is irreducible of dimension $n^2-1$ \cite{Bar01,Bas03,Pre03}.
\end{enumerate}

\begin{proposition}\label{prop:covariants}
There is an isomorphism of $\C[X,Y]$-modules
\[
\Np(n,l)\ \cong\ \bigl(\C[T]\otimes V^{\otimes l}\otimes\det\nolimits^{-1}\bigr)^{\GL_n}.
\]
\end{proposition}

\begin{proof}
By \ref{C2} and the proof of Lemma~\ref{lem:sections}, elements $g\in N(n,l)$ correspond to $\GL_n$-equivariant functions $s:T^\circ\to V^{\otimes l}\otimes\det^{-1}$. Consider a point of $T^\circ$ at which $x$ and $y$ are diagonal and the $P_i$ are distinct, with $P_i$ the joint eigenvalue on $e_i$. The idempotent $\eps_i$ of $B$ corresponds to $\eps_i(x,y)v=v_ie_i$. By \ref{H2} the section $\eps_1\wedge\dots\wedge\eps_n$ of $\OO(1)$ corresponds to the function $1$, so the section $1$ of $(J\OO)^{-1}$ corresponds to $(v_1\cdots v_n)^{-1}(e_1\wedge\dots\wedge e_n)^{-1}$. Therefore
\begin{equation}\label{eq:pole}
s(x,y,v)=\sum_f\,g_f(P_1,\dots,P_n)\ \prod_{i=1}^nv_i^{\,|f^{-1}(i)|-1}\ e_{f(1)}\otimes\cdots\otimes e_{f(l)}\otimes(e_1\wedge\dots\wedge e_n)^{-1}.
\end{equation}

The variety $T$ is normal. So $s$ extends to $T$ if and only if it is regular at the generic point of every component $\fS_1$ of $\fS$ that has codimension one in $T$. By \ref{C3} one of the two matrices, say $x$, has a cyclic vector at the generic point of $\fS_1$. A vector that is not cyclic for $(x,y)$ is not cyclic for $x$, hence it lies in the union of finitely many hyperplanes of $V$, one for each eigenvalue of $x$. The pairs $(x,y)$ for which $x$ has a multiple eigenvalue form a set of codimension at least one in $\fC$, so the part of $\fS$ over it where $x$ has a cyclic vector has codimension at least two in $T$. Therefore the eigenvalues of $x$ are distinct at the generic point of $\fS_1$, and in a basis of eigenvectors only one coordinate $v_i$ is zero. The points of $T$ at which $x$ has distinct eigenvalues are the $\GL_n$-translates of those with $x$ and $y$ diagonal, where \eqref{eq:pole} holds. So $s$ is regular at the generic point of $\fS_1$ if and only if $g_f=0$ for all $f$ with $f^{-1}(i)=\varnothing$. Every $i\in[n]$ occurs for some $\fS_1$. Hence $s$ extends to $T$ if and only if $g_f=0$ for every $f$ that is not surjective.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\def\bw{1.12}\def\bh{0.72}\def\bs{0.14}
\foreach \k/\l in {0/1,1/2,2/3} \node[font=\footnotesize,text=black!75] at (\k*\bw+\k*\bs+0.5*\bw,3.40) {$P_\l$};
\node[font=\footnotesize,text=black!75,anchor=west] at (4.02,3.40) {factor in \eqref{eq:pole}};
\newcommand{\bxs}[3]{\draw[#3,line width=0.7pt,fill=white] (#1*\bw+#1*\bs,#2) rectangle ++(\bw,\bh);}
\newcommand{\bxe}[2]{\draw[accamber,line width=0.7pt,fill=paleamber] (#1*\bw+#1*\bs,#2) rectangle ++(\bw,\bh);
  \node[font=\footnotesize\itshape,text=accamber] at (#1*\bw+#1*\bs+0.5*\bw,#2+0.5*\bh) {pole};}
\newcommand{\ball}[4]{\fill[#4] (#1,#2) circle (0.13);\node[font=\fontsize{5.5}{5.5}\selectfont,text=white] at (#1,#2) {#3};}
\bxs{0}{2.40}{accblue}\bxs{1}{2.40}{accblue}\bxs{2}{2.40}{accblue}
\ball{0.56}{2.76}{1}{accblue}\ball{1.64}{2.76}{2}{accblue}\ball{2.00}{2.76}{3}{accblue}\ball{3.08}{2.76}{4}{accblue}
\bxs{0}{1.35}{accamber}\bxe{1}{1.35}\bxs{2}{1.35}{accamber}
\ball{0.38}{1.71}{1}{accamber}\ball{0.74}{1.71}{2}{accamber}\ball{2.90}{1.71}{3}{accamber}\ball{3.26}{1.71}{4}{accamber}
\bxe{0}{0.30}\bxs{1}{0.30}{accamber}\bxe{2}{0.30}
\ball{1.64}{0.83}{1}{accamber}\ball{2.00}{0.83}{2}{accamber}\ball{1.64}{0.49}{3}{accamber}\ball{2.00}{0.49}{4}{accamber}
\node[anchor=west] at (4.02,2.76) {$v_1^{0}\,v_2^{1}\,v_3^{0}$};
\node[anchor=west] at (4.02,1.71) {$v_1^{1}\,v_2^{-1}\,v_3^{1}$};
\node[anchor=west] at (4.02,0.66) {$v_1^{-1}\,v_2^{3}\,v_3^{-1}$};
\node[anchor=west,text=accblue] at (5.86,2.76) {$\Np(3,4)$};
\node[anchor=west,text=accamber] at (5.86,1.71) {$G_2$};
\node[anchor=west,text=accamber] at (5.86,0.66) {$G_1$};
\begin{scope}[xshift=9.4cm]
\def\w{0.94}\def\h{0.52}
\foreach \c/\lab in {0/0,1/1,2/\cdots,3/n{-}2,4/n{-}1,5/n} \node[font=\footnotesize,text=black!75] at (\c*\w+0.5*\w,3.40) {$\lab$};
\node[anchor=east,font=\footnotesize,text=black!75] at (-0.12,3.40) {$i$};
\foreach \y/\lab in {2.80/{H^i_{\mathfrak d}(\Np)},1.98/{H^i_{\mathfrak d}(\mathsf R)},1.16/{H^i_{\mathfrak d}(\mathsf Q)},0.34/{H^i_{\mathfrak d}(\widetilde Q)}}
 \node[anchor=east] at (-0.12,\y) {$\lab$};
\foreach \y in {2.80,1.98,1.16} {
 \foreach \c in {0,1,2,3} {\draw[black!30,fill=paleblue] (\c*\w,\y-\h/2) rectangle ++(\w,\h);\node[accblue] at (\c*\w+0.5*\w,\y) {$0$};}
 \foreach \c in {4,5} \draw[black!30,fill=black!9] (\c*\w,\y-\h/2) rectangle ++(\w,\h);}
\foreach \c in {0,1,2,3,4} {\draw[black!30,fill=paleamber] (\c*\w,0.34-\h/2) rectangle ++(\w,\h);\node[accamber] at (\c*\w+0.5*\w,0.34) {$0$};}
\draw[black!30,fill=black!9] (5*\w,0.34-\h/2) rectangle ++(\w,\h);
\draw[-{Latex[length=1.6mm]},accblue,line width=0.9pt] (4.5*\w,2.84) -- (4.5*\w,1.98);
\node[anchor=west,font=\scriptsize,text=accblue,inner sep=2pt] at (4.5*\w,2.39) {injective};
\end{scope}
\end{tikzpicture}

\caption{Left: the components of a section and the exponents in \eqref{eq:pole} for $n=3$, $l=4$. A component extends to all $v\in V$ if and only if no box is empty. Right: local cohomology along the small diagonal. The known zeros of the first two rows and of $\widetilde Q$ leave no room for $H^i(H_n,P^*\otimes B^{\otimes l})$ with $1\le i\le n-2$.}
\label{fig:proof}
\end{figure}

\subsection{Local cohomology along the small diagonal}\label{ss:local}
For a finite set $S$ let $\dd_S\subset\C[S]$ be the ideal generated by all $x_a-x_b$ and $y_a-y_b$ with $a,b\in S$, and put $\dd=\dd_{[n]}$. Its zero set is the small diagonal $\{P_1=\dots=P_n\}\cong\C^2$. A closed subset $D$ of a Cohen--Macaulay scheme satisfies $H^i_D(\cG)=0$ for every locally free $\cG$ and $i<\operatorname{codim}D$.

\begin{lemma}\label{lem:local}
Let $n\ge2$, $l\ge0$ and $\mathsf R=\RG(H_n,P^*\otimes B^{\otimes l})$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{loc-a} $H^i_\dd(\mathsf R)=0$ for $i\le n-2$.
\item\label{loc-b} $H^i_\dd(\Np(n,l))=0$ for $i\le n-2$, and the map $H^{n-1}_\dd(\Np(n,l))\to H^{n-1}_\dd(\mathsf R)$ induced by $\Np(n,l)\subseteq H^0(\mathsf R)\to\mathsf R$ is injective.
\item\label{loc-c} $H^i_\dd(G_m)=0$ for $i\le n-1$ and $m<n$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The fibres of $\pi$ over the small diagonal have dimension $n-1$ \cite{Bri77}. So its preimage in $X_n$ has dimension $n+1$ and codimension $n-1$. As in the proof of Lemma~\ref{lem:sections}, $\mathsf R$ is the cohomology of a vector bundle on the Cohen--Macaulay scheme $X_n$, and $H^i_\dd(\mathsf R)$ is its local cohomology along this preimage.

(b) Put $W=V^{\otimes l}\otimes\det^{-1}$ and let $D\subset T$ be the zero set of $\dd$. The generators of $\dd$ are $\GL_n$-invariant functions on $T$. Taking $\GL_n$-invariants is exact and commutes with the \v Cech complex of these generators, so Proposition~\ref{prop:covariants} and \ref{C2} give
\[
H^i_\dd(\Np(n,l))=\bigl(H^i_D(T,\OO)\otimes W\bigr)^{\GL_n},\qquad
H^i_\dd(\mathsf R)=\bigl(H^i_{D\cap T^\circ}(T^\circ,\OO)\otimes W\bigr)^{\GL_n}.
\]
The image of $D$ in $\fC\times V$ is the set of all $(x,y,v)$ such that $(x,y)$ has a single joint eigenvalue, which is $(\C^2+\fN)\times V$. By \ref{C4} it is irreducible of dimension $2+(n^2-1)+n$. So $D$ has codimension $n-1$ in $T$, and \ref{C1} gives $H^i_D(T,\OO)=0$ for $i\le n-2$. The kernel of the restriction map $H^{n-1}_D(T,\OO)\to H^{n-1}_{D\cap T^\circ}(T^\circ,\OO)$ is the image of $H^{n-1}_{D\cap\fS}(T,\OO)$. A regular nilpotent matrix has a cyclic vector, so $D\cap\fS$ lies over a proper closed subset of the irreducible set $(\C^2+\fN)\times V$. It has codimension at least $n$ in $T$, and $H^{n-1}_{D\cap\fS}(T,\OO)=0$.

(c) Let $|S|=m$. If $m=0$ then $\Np(\varnothing,l)\otimes\C[X,Y]$ is zero or equal to $\C[X,Y]$, where $H^i_\dd=0$ for $i<2n-2$. Let $1\le m<n$, choose $c\in S$, and let $z$ be the set of the $2(n-m)$ elements $x_i-x_c$, $y_i-y_c$ with $i\notin S$. Then $\C[X,Y]=\C[S][z]$, $\dd$ is generated by $\dd_S$ and $z$, and
\[
\RG_\dd\bigl(\Np(S,l)\otimes\C[[n]\setminus S]\bigr)=\RG_{\dd_S}(\Np(S,l))\otimes\RG_{(z)}(\C[z]).
\]
The first factor is zero in degrees below $m-1$, by (b) for $m\ge2$, and the second in degrees below $2(n-m)$. The sum of these bounds is $2n-m-1\ge n$.
\end{proof}

\subsection{Restriction to fewer points}\label{ss:restriction}
For $J\subseteq[n]$ put $N_J=N([n]\setminus J,l)\otimes\C[J]$. The condition \eqref{eq:N} for $a,b\notin J$ and $h$ with values outside $J$ involves only maps $f$ with values outside $J$. So the restriction of $g=\sum_fg_f\eps_f$ to the maps $f:[l]\to[n]\setminus J$ is a map $N(n,l)\to N_J$, and similarly $N_J\to N_{J'}$ for $J\subseteq J'$. With the usual signs these maps form a complex
\begin{equation}\label{eq:complex}
K^\bullet:\quad N(n,l)=K^0\to K^1\to\cdots\to K^n,\qquad K^j=\bigoplus_{|J|=j}N_J .
\end{equation}
The kernel of $K^0\to K^1$ is $\Np(n,l)$. Let $\widetilde Q$ be the kernel of $K^1\to K^2$. It contains $Q=N(n,l)/\Np(n,l)$.

\begin{lemma}\label{lem:complex}
Suppose that Theorem~\textup{\ref{thm:sections}\ref{van-b}} holds for all smaller numbers of points. Then $\widetilde Q$ has a finite filtration with factors $G_0,G_1,\dots,G_{n-1}$. The equality $Q=\widetilde Q$ holds if and only if Theorem~\textup{\ref{thm:sections}\ref{van-b}} holds for $n$ and $l$.
\end{lemma}

\begin{proof}
Filter every $N_J$ by $|f([l])|\ge m$. The hypothesis applies to $N_J$ for $J\ne\varnothing$, so for $j\ge1$
\[
\gr_mK^j=\bigoplus_{|S|=m}\Np(S,l)\otimes\C\bigl[[n]\setminus S\bigr]\otimes\Bigl(\,\bigoplus_{J\subseteq[n]\setminus S,\ |J|=j}\C\Bigr).
\]
The complex $\bigoplus_{J\subseteq[n]\setminus S}\C$, taken over all $J$ including $J=\varnothing$, is the tensor product of $n-m$ copies of $\C\xrightarrow{\,1\,}\C$. For $m<n$ it is exact, so its part $j\ge1$ has cohomology $\C$ in degree one and zero in all other degrees. For $m=n$ the part $j\ge1$ is zero. Hence the cohomology of $\gr_m(K^{\ge1})$ is $G_m$ in degree one for $m<n$. The spectral sequence of the filtration degenerates, and $\widetilde Q=H^1(K^{\ge1})$ has factors $G_m$, $m<n$.

The inclusion $Q\subseteq\widetilde Q$ is strictly compatible with the filtrations, and on $\gr_m$ it is the injection of Theorem~\ref{thm:sections}\ref{van-b}. It is an equality if and only if all these injections are surjective. For $m=n$ the statement of the theorem is trivial.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sections}}\label{ss:proof}
Lemma~\ref{lem:sections}\ref{sec-a} identifies $H^0$. We prove by induction on $n$, for all $l$ at once, that $H^i(\mathsf R)=0$ for $i>0$ and that $Q=\widetilde Q$. For $n=1$ one has $H_1=\C^2$, $B=P=\OO$, and there are no conditions, so both statements are clear. Let $n\ge2$ and assume the theorem for all smaller numbers of points.

\smallskip
\emph{Step 1: support.} The modules $H^i(\mathsf R)$, $i>0$, and $\widetilde Q/Q$ are supported on the small diagonal. Let $(P_1,\dots,P_n)$ be a point whose entries are not all equal. Choose a partition $[n]=S\sqcup S'$ into nonempty sets with $P_c\ne P_d$ for $c\in S$, $d\in S'$, and a linear form $\ell$ on $\C^2$ with $\ell(P_c-P_d)\ne0$ for all such $c,d$. Invert $\prod_{c\in S,d\in S'}\ell(P_c-P_d)$. By \ref{H3} the complex $\mathsf R$ becomes a localization of
\[
\bigoplus_{[l]=L\sqcup L'}\RG\bigl(H_S,P^*\otimes B^{\otimes L}\bigr)\otimes\RG\bigl(H_{S'},P^*\otimes B^{\otimes L'}\bigr),
\]
which has no higher cohomology by induction. The conditions \eqref{eq:N} for $c\in S$, $d\in S'$ become empty since $I_{cd}$ becomes the unit ideal, and $|f([l])|=|f(L)|+|f(L')|$ for $L=f^{-1}(S)$, $L'=f^{-1}(S')$. So $N(n,l)$ with its filtration becomes the sum of the products $N(S,L)\otimes N(S',L')$ with the product filtration, and $G_m$ becomes the sum of the corresponding products of the $G_{m_1}$ and $G_{m_2}$ with $m_1+m_2=m$. By induction the map of Theorem~\ref{thm:sections}\ref{van-b} becomes an isomorphism, and $\widetilde Q/Q$ becomes zero.

\smallskip
\emph{Step 2: $n=2$.} By \eqref{eq:cohdim} and \eqref{eq:top}, $H^i(\mathsf R)=0$ for $i>0$. If $l=0$ then $N(2,0)=\C[X,Y]=G_0$. If $l\ge1$, let $(g_1,g_2)\in G_1$, with $g_i\in\C[X,Y]$ the component at the constant map $i$. Put $u=\eps_1+\eps_2$ and $v=\eps_1-\eps_2$. The element
\[
\tfrac12(g_1+g_2)\,u^{\otimes l}+\tfrac12(g_1-g_2)\,v\otimes u^{\otimes(l-1)}
\]
lies in $N(2,l)$ by \eqref{eq:N}, and its components at the constant maps are $g_1$ and $g_2$.

\smallskip
\emph{Step 3: $n\ge3$.} Let $\mathsf Q$ be the cone of $\Np(n,l)\to\mathsf R$. Then
\begin{equation}\label{eq:cone}
H^0(\mathsf Q)=Q,\qquad H^i(\mathsf Q)=H^i(\mathsf R)\quad(i\ge1).
\end{equation}
In the exact sequence
\[
H^i_\dd(\mathsf R)\to H^i_\dd(\mathsf Q)\to H^{i+1}_\dd(\Np(n,l))\to H^{i+1}_\dd(\mathsf R)
\]
the first term is zero for $i\le n-2$ and the last map is injective for $i+1\le n-1$, by Lemma~\ref{lem:local}. Hence
\begin{equation}\label{eq:Qzero}
H^i_\dd(\mathsf Q)=0\qquad(i\le n-2).
\end{equation}

By Step 1 the complex $\tau^{\ge1}\mathsf Q$ has cohomology supported on the small diagonal, so $H^i_\dd(\tau^{\ge1}\mathsf Q)=H^i(\mathsf R)$ for $i\ge1$ and it is zero for $i\le0$. The triangle $Q\to\mathsf Q\to\tau^{\ge1}\mathsf Q$ and \eqref{eq:Qzero} for $i=1\le n-2$ give $H^1_\dd(Q)=0$. By Lemmas~\ref{lem:complex} and~\ref{lem:local}\ref{loc-c},
\begin{equation}\label{eq:Qtilde}
H^i_\dd(\widetilde Q)=0\qquad(i\le n-1).
\end{equation}
Since $\widetilde Q/Q$ is supported on the small diagonal, the sequence $H^0_\dd(\widetilde Q)\to\widetilde Q/Q\to H^1_\dd(Q)$ shows that $Q=\widetilde Q$. This is Theorem~\ref{thm:sections}\ref{van-b}.

It remains to use \eqref{eq:Qtilde} for $Q$. In the exact sequence
\[
H^i_\dd(\mathsf Q)\to H^i(\mathsf R)\to H^{i+1}_\dd(Q)\qquad(1\le i\le n-2)
\]
the first term is zero by \eqref{eq:Qzero} and the last by \eqref{eq:Qtilde}. So $H^i(\mathsf R)=0$ for $1\le i\le n-2$. For $i=n-1$ this is \eqref{eq:top}, and for $i\ge n$ it is \eqref{eq:cohdim}.\qed

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}]
The first statement is Theorem~\ref{thm:sections}\ref{van-a}. Tensor the resolution \eqref{eq:koszul} with $P^*\otimes B^{\otimes l}$. Every term is a direct summand of a sum of bundles $P^*\otimes B^{\otimes l'}$, so it has no higher cohomology. A sheaf with a left resolution by such sheaves has no higher cohomology.
\end{proof}

\begin{remark}\label{rem:exact}
By Theorem~\ref{thm:sections}\ref{van-b} and the proof of Lemma~\ref{lem:complex}, the complex
\[
0\to\Np(n,l)\to N(n,l)\to K^1\to\cdots\to K^n\to0
\]
is exact. Every module in it has a finite filtration whose factors are tensor products of polynomial rings with the modules of covariants of Proposition~\ref{prop:covariants}.
\end{remark}

\begin{remark}\label{rem:P}
The same argument with $V^{\otimes l}$ in place of $V^{\otimes l}\otimes\det^{-1}$ applies to $P\otimes B^{\otimes l}$. All exponents in \eqref{eq:pole} are then nonnegative, so $\Np$ is replaced by all of $H^0$, and \eqref{eq:Qzero} gives $H^i(H_n,P\otimes B^{\otimes l})=0$ for $1\le i\le n-2$ directly. For $P\otimes P$ the vanishing of higher cohomology follows from Boixeda Alvarez and Losev \cite[Proposition~3.1]{BAL21}. Its space of sections, up to sign, is $\Np(n,n)$ by \eqref{eq:N} and Lemma~\ref{lem:sections}\ref{sec-c}. The twist by $\det^{-1}$ in Theorem~\ref{thm:A} is the largest possible: $P^*\otimes\OO(-1)$ has the summand $\OO(-2)$ on $H_2$, and $H^1(H_2,\OO(-2))\ne0$.
\end{remark}

\subsection{Determinant generators in every rank}\label{ss:detgen}

A component indexed by $f:[l]\to[n]$ has $l$ marked points $p_j=P_{f(j)}$. Their coordinates act by multiplication in the corresponding tensor factors. For $S\subseteq[n]$ and $T\subseteq[l]$ with $|S|=|T|$, define
\[
 (D_{S,T})_f=\det\bigl({\bf1}_{f(j)=a}\bigr)_{j\in T,\,a\in S}.
\]
We use increasing orders and the empty determinant $1$. These are sections in $N(n,l)$, since an alternating tensor in the selected slots has at most one difference vector for any pair of labels, and the remaining factors are units.

\begin{theorem}\label{thm:detgen}
Over $\C[P_1,\ldots,P_n,p_1,\ldots,p_l]$, the module $N(n,l)$ is generated by the $D_{S,T}$, and $\Np(n,l)$ by those with $S=[n]$. In particular all generators have bidegree $(0,0)$.
\end{theorem}

\begin{proof}
We first keep every label in the image. Use a finite set $A$ for the marked slots. Resolve $\Np(n,A)$ by the restriction complex $K^\bullet([n],A)$ of Remark~\ref{rem:exact}, including $N(n,A)$ in degree zero. Restrictions commute with inserting $1$ at a new slot. We apply two operations to this resolution. We take the derived fibre at $P_i=p_j=0$ and divide, in the derived sense, by insertions of units. More explicitly, for each $A'\subseteq A$ place
\begin{equation}\label{eq:derivedslots}
 K^\bullet([n],A')\otimes^{\mathbf L}_{\C[P_1,\dots,P_n,p_j:j\in A']}\C
 \quad\text{in additional degree }-|A\setminus A'|.
\end{equation}
Use the Koszul complexes on the indicated coordinates. The maps adding a slot insert $1$ and include the old Koszul complex in the new one, with the signs of the subset complex. Write $C$ for the total complex.

Taking restriction cohomology first replaces $K^\bullet$ by $\Np$. Indeed the Koszul terms are free, and the complex is bounded. All remaining degrees are nonpositive. Thus $H^0(C)$ is $\Np(n,A)$ modulo the coordinate ideal and the images from proper subsets of $A$.

Now fix the deleted labels $J$ in restriction degree $j=|J|$ and put $k=n-j$. The coordinates in $J$ are free polynomial variables, so their derived fibre contributes just $\C$. For $k>0$, the other factors in \eqref{eq:derivedslots} are computed on $H_k$ by Theorem~\ref{thm:sections}. A single slot, including its omission, gives the complex
\[
 T=\bigl[B\xrightarrow{\ \beta\mapsto(-y\beta,x\beta,0)\ }
 B^{\oplus2}\oplus\OO\xrightarrow{\ (a,b,c)\mapsto xa+yb+c\ }B\bigr]
 \qquad(-2,-1,0).
\]
In fact the two coordinates act by $x,y$ in the tautological algebra, and the scalar summand inserts the unit. The column for $J$, before its shift by $j$, is therefore
\[
 \RG\bigl(H_k,(P_k^*\otimes^{\mathbf L}_{\C[P_i:i\notin J]}\C)\otimes T^{\otimes A}\bigr).
\]
Inside the coordinate ring $P_i$ denotes a point, while in the tensor product $P_k$ denotes the Procesi bundle at rank $k$. This computation uses the projection formula for the finite Koszul complexes. The first factor has nonpositive cohomology supported on $Z_k$. There the last arrow of $T$ is surjective because $1,xB,yB$ span every punctual algebra at the origin. Locally one can cancel the last term, leaving a complex in degrees at most $-1$. As $\dim Z_k=k-1$, the column contributes in degrees at most
\[
 j+k-1-|A|=n-1-|A|.
\]
For $J=[n]$ only $A'=\varnothing$ contributes, giving one copy of $\C$ in degree $n-|A|$.

Thus $H^0(C)=0$ if $|A|>n$, and $\dim H^0(C)\le1$ if $|A|=n$. At equality $D_{[n],A}$ is nonzero, has degree zero and cannot come from fewer slots, since there are no surjections from a smaller set. This proves generation of $\Np$ by induction on $|A|$ and graded Nakayama.

For the filtration of Theorem~\ref{thm:sections}\ref{van-b}, $D_{S,T}$ lies in filtration degree $|S|$ and projects there to the corresponding generator on $S$, with zero components for all other sets of the same size. Lifting generators through this finite filtration proves the assertion for $N$.
\end{proof}

For $l=n$, the component on bijections has a single generator. Multiplying its components by their permutation signs identifies it with the coordinate ring of the reduced union of the graphs $p_j=P_{w(j)}$, $w\in S_n$. Indeed the annihilator of this generator is the intersection of the graph ideals. This also describes the module of sections of $P\otimes P$ in Remark~\ref{rem:P}, with the corresponding sign convention.

\begin{corollary}\label{cor:fullrelations}
For $n\ge1$ there is a presentation of $\Np(n,A)$ on the oriented $n$-sets $T$ of marks. On a generator $D_T=D_{[n],T}$ impose the ideal
\[
       I_T=\bigcap_{\sigma:T\xrightarrow{\sim}[n]}
                   (p_i-P_{\sigma(i)}:i\in T).
\]
All further relations are generated by the single alternating relation on each ordered $(n+1)$-set $U$,
\[
                  \sum_{j=0}^n(-1)^jD_{U\setminus u_j}=0.
\]
In the derived construction \eqref{eq:derivedslots} the $i$th homology, for every $i\ge0$, vanishes for $|A|>n+i$. At equality it is one copy of $\sgn_A\otimes\sgn_n$ in bidegree zero.
\end{corollary}
\begin{proof}
The degree estimate just proved leaves at most the last column on $|A|=n+i$. The cycle
\[
     \sum_{|T|=n}[T,A\setminus T]\,D_T\otimes\epsilon_{A\setminus T}
\]
in the complex with restriction cohomology taken first attains the bound. Here $\epsilon$ is oriented volume and the bracket is the shuffle sign. Its boundary vanishes by adjoining a repeated unit column to the matrix of indicators, since the columns sum to one. A boundary into this cycle in bidegree zero would need an $n-1$ slot surjection. This proves the homology claim with both signs.

For clarity, apply the same coordinate and omission complexes to the free system $F(A)$ on the oriented $n$-sets over the full polynomial ring. Its only homology is in degree zero at $|A|=n$. Indeed the coordinate Koszul complex removes the polynomial variables, and for fixed $T$ the remaining complex is the augmented simplex on $A\setminus T$. Thus for $|A|>n$ the kernel of $F\to\Np$, modulo the coordinate ideal and insertions from smaller sets, is the first homology computed above. The connecting map at $n+1$ sends the displayed cycle to the alternating relation. At size $n$ the kernel is the graph ideal already identified. Induction and graded Nakayama give the presentation.
\end{proof}

\begin{corollary}\label{cor:mixedrelations}
For $N(n,l)$ itself use all the $D_{S,T}$. On each impose the graph ideal of bijections $T\to S$ as in Corollary~\ref{cor:fullrelations}. For $U=(u_0,\ldots,u_d)$ of distinct marks and $|S|=d$ impose also
\[
 \sum_{j=0}^d(-1)^jD_{S,U\setminus u_j}
               =\sum_{a\notin S}D_{(a,S),U},
\]
where the new column is put first. These relations give a presentation.
\end{corollary}
\begin{proof}
Expand the determinant with a first column of ones, writing that column as the sum of all indicator columns. Filter the presented module by generators with $|S|\ge d$. In the quotient at $d$ the right side vanishes, so Corollary~\ref{cor:fullrelations} gives a surjection from the sum of the modules on images of size $d$, with the remaining ordered variables free. Its composite with the map to the filtration quotient of $N(n,l)$ is the isomorphism of Theorem~\ref{thm:sections}\ref{van-b}. This proves the claim in every degree.
\end{proof}

\subsection{Other surfaces}\label{ss:surfaces}
The vanishing is a local statement over $S^n\C^2$ and carries over to every smooth surface. Let $S$ be a smooth quasi-projective complex surface, $S^{[n]}$ its Hilbert scheme of $n$ points, and $X_n(S)$ the reduced fibre product of $S^{[n]}$ and $S^n$ over the symmetric power $S^{(n)}$, with projections $\rho$ to $S^{[n]}$ and $\pi$ to $S^n$. A vector bundle $E$ on $S$ has the tautological bundle $E^{[n]}$ with fibre $H^0(E|_\xi)$ at $\xi\in S^{[n]}$. Put $\OO(1)=\det\OO_S^{[n]}$. For a line bundle $\mathcal L$ on $S$ let $\mathcal L_n$ be the pullback to $S^{[n]}$ of the line bundle on $S^{(n)}$ whose pullback to $S^n$ is $\mathcal L^{\boxtimes n}$.

\begin{theorem}\label{thm:surfaces}
Let $E_1,\dots,E_l$ be vector bundles and $\mathcal L$ a line bundle on $S$, and put $\mathbf E=E_1^{[n]}\otimes\cdots\otimes E_l^{[n]}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{surf-a} $\R^i\pi_*\,\rho^*(\mathbf E\otimes\OO(-1))=0$ for $i>0$.
\item\label{surf-b} If $H^*(S,\mathcal L)=0$, then $H^*(S^{[n]},\mathbf E\otimes\mathcal L_n)=0$ and $H^*(S^{[n]},\mathbf E\otimes\mathcal L_n\otimes\OO(-1))=0$ for all $n>l$.
\item\label{surf-c} If $H^*(S,\OO_S)=\C$, then $H^*(S^{[n]},\mathbf E\otimes\OO(-1))=0$ for all $n\ge l+2$.
\item\label{surf-d} If $S$ is projective, there are polynomials $f_+,f_-$ of degree at most $l$ with
\[
\sum_{n\ge0}\chi(S^{[n]},\mathbf E\otimes\mathcal L_n)\,z^n=\frac{f_+(z)}{(1-z)^{\chi(\mathcal L)}},\qquad
\sum_{n\ge0}\chi(S^{[n]},\mathbf E\otimes\mathcal L_n\otimes\OO(-1))\,z^n=(1+z)^{\chi(\mathcal L)}f_-(z).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
A point of $S^n$ has a neighbourhood $\prod_iU_i$ in the classical topology such that $U_i=U_k$ if its $i$-th and $k$-th entries are equal, $U_i\cap U_k=\varnothing$ otherwise, and $\bigcup_iU_i$ is biholomorphic to an open subset of $\C^2$. Over this neighbourhood $X_n(S)$, $\OO(1)$ and, after trivialization of the $E_i$, the bundles $E_i^{[n]}$ are those of $\C^2$. Since higher direct images commute with analytification, (a) is Theorem~\ref{thm:sections}\ref{van-a}.

Let $\mathcal N=\pi_*\bigl(\sgn\otimes\rho^*(\mathbf E\otimes\OO(-1))\bigr)$. It is the subsheaf of $\bigoplus_f\bigotimes_i\operatorname{pr}_{f(i)}^*E_i$, with $f:[l]\to[n]$, that is given locally by the conditions \eqref{eq:N}. By Theorem~\ref{thm:sections}\ref{van-b} it is filtered by $|f([l])|$ with the factors $\bigoplus_{|T|=m}\operatorname{pr}_T^*\mathcal N_+^{(m)}$, where $\mathcal N_+^{(m)}$ is the sheaf on $S^m$ of the components with $f$ surjective. It is zero for $m>l$. The cohomology of the $m$-th factor of $\mathcal N\otimes\mathcal L^{\boxtimes n}$ is
\[
\Ind_{S_m\times S_{n-m}}^{S_n}\Bigl(H^*\bigl(S^m,\mathcal N_+^{(m)}\otimes\mathcal L^{\boxtimes m}\bigr)\otimes H^*(S,\mathcal L)^{\otimes(n-m)}\Bigr).
\]
Since $(P^*)^{S_n}=\OO$ and $\Hom_{S_n}(\sgn,P^*)=\OO(-1)$, the two cohomology groups in (b) are the $S_n$-invariants and the $\sgn$-isotypic part of $H^*(S^n,\mathcal N\otimes\mathcal L^{\boxtimes n})$. In the $m$-th factor they have the tensor factors $S^{n-m}H^*(S,\mathcal L)$ and $\bw^{n-m}H^*(S,\mathcal L)$ in the graded sense. If $n>l$, then $n-m>0$ for every factor, which proves (b). In (c) one has $\bw^k\C=0$ for $k\ge2$. Part (d) follows from $\chi(S^kH)=\binom{\chi+k-1}k$ and $\chi(\bw^kH)=\binom\chi k$ for a graded vector space $H$ with Euler characteristic $\chi$.
\end{proof}

For $l=0$ this contains the known formulas for the line bundles $\mathcal L_n$ and $\mathcal L_n\otimes\OO(-1)$ \cite{EGL01}. Earlier results on the cohomology of $\mathbf E\otimes\mathcal L_n$ for small $l$ are due to Danila, Scala and Krug, see \cite{Kru14}.

\section{Delta operators}\label{sec:delta}

\subsection{Sections on the zero fibre}\label{ss:zerofibre}
For a partition $\mu$ of $n$ let $B_\mu$ be as in \eqref{eq:Delta} and put $\Pi_\mu=\prod_{(r,s)\in\mu,\,(r,s)\ne(0,0)}(1-q^rt^s)$. The expansion of $e_n$ in the modified Macdonald polynomials is \cite[Proposition~3.11]{Hai02}, \cite{GHT99}
\begin{equation}\label{eq:en}
e_n=\sum_{|\mu|=n}\frac{M\,\Pi_\mu B_\mu\,\Ht_\mu}{w_\mu}.
\end{equation}

\begin{theorem}\label{thm:zerodelta}
Let $A$ be a direct summand of a direct sum of bundles $B^{\otimes l}$ on $H_n$, with fibre characters $A_\mu$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{zd-a} $H^i(Z_n,P^*\otimes A)=0$ for $i>0$, and the Frobenius series of $H^0(Z_n,P^*\otimes A)$ is
\[
\omega\sum_{|\mu|=n}\frac{M\,\Pi_\mu B_\mu\,A_\mu\,\Ht_\mu}{w_\mu}.
\]
\item\label{zd-b} For partitions $\lambda,\kappa$ the Frobenius series of $\sgn\otimes H^0(Z_n,P^*\otimes\SF_\lambda B\otimes\SF_\kappa\Bp)$ is $\Delta_{s_\lambda}\Delta'_{s_\kappa}e_n$.
\item\label{zd-c} Write the elements of $N(n,l+1)$ as $\sum_{f,i}g_{f,i}\,\eps_f\otimes\eps_i$ with $f:[l]\to[n]$ and $i\in[n]$, and those of $N(n,l+2)$ as $\sum g_{f,i,j}\,\eps_f\otimes\eps_i\otimes\eps_j$. Then $H^0(Z_n,P^*\otimes B^{\otimes l})$ is the quotient of $N(n,l+1)$ by the submodule generated by the elements
\[
\sum_{f,i}x_i\,g_{f,i}\,\eps_f\otimes\eps_i,\qquad \sum_{f,i}y_i\,g_{f,i}\,\eps_f\otimes\eps_i\qquad(g\in N(n,l+1))
\]
and $\sum_{f,i}g_{f,i,i}\,\eps_f\otimes\eps_i$ with $g\in N(n,l+2)$ and $\sum_jg_{f,i,j}=0$ for all $f$ and $i$.
\end{enumerate}
\end{theorem}

\begin{proof}
Tensor \eqref{eq:koszul} with $P^*\otimes A$. By Theorem~\ref{thm:A} every term is acyclic, so $\RG(Z_n,P^*\otimes A)$ is represented by the complex of global sections, which lies in nonpositive degrees. This proves the vanishing and gives an exact sequence
\begin{equation}\label{eq:presentation}
\Gamma\bigl(H_n,P^*\otimes A\otimes B\otimes(\Bp\oplus\OO^2)\bigr)\xrightarrow{\ \mu\ }\Gamma(H_n,P^*\otimes A\otimes B)\longrightarrow H^0(Z_n,P^*\otimes A)\longrightarrow0 .
\end{equation}
The fibre of $\sum_k(-1)^k\bw^k(\Bp\oplus\OO^2)$ at $I_\mu$ has character $M\,\Pi_\mu$. So the formula in (a) is \eqref{eq:local}. The fibre characters of $\SF_\lambda B$ and $\SF_\kappa\Bp$ are $s_\lambda[B_\mu]$ and $s_\kappa[B_\mu-1]$, and tensoring with $\sgn$ removes $\omega$. With \eqref{eq:en} this proves (b). Part (c) is \eqref{eq:presentation} for $A=B^{\otimes l}$. By Theorem~\ref{thm:sections} the first two terms are given by $N(n,l+1)$ and by the elements of $N(n,l+2)$ whose last factor lies in $\Bp=\ker\Tr$. The map $\mu$ is multiplication by $x$ and $y$ in the last factor of $N(n,l+1)$ and the product of the last two factors of $N(n,l+2)$, and $\eps_i\eps_j=\delta_{ij}\eps_i$.
\end{proof}

Theorem~\ref{thm:B}(i) is part (b) with $\kappa=\varnothing$ or $\lambda=\varnothing$. Haiman left the identification of the spaces of sections of $P^*\otimes B^{\otimes l}$ on $H_n$ and $Z_n$ open \cite[after Conjecture~3.22]{Hai02}. Theorem~\ref{thm:sections} and part (c) give both.

\begin{example}\label{ex:two}
For $n=2$ one has $Z_2=\mathbb P^1$, $B|_{Z_2}=\OO\oplus\OO(1)$ and $P^*|_{Z_2}=\OO\oplus\sgn\otimes\OO(-1)$. So
\[
H^0(Z_2,P^*\otimes B^{\otimes l})=\bigoplus_{k=0}^l\binom lk\Bigl(H^0(\mathbb P^1,\OO(k))\oplus\sgn\otimes H^0(\mathbb P^1,\OO(k-1))\Bigr),
\]
of dimension $\sum_k\binom lk(2k+1)=2^l(l+1)$. For $l=0,1,2,3$ this is $1,4,12,32$.
\end{example}

The same argument applies to ideals supported on a curve.

\begin{proposition}\label{prop:curves}
Let $(a,b)\ne(0,0)$ and let $L\subset H_n$ be the zero scheme of the section $\beta\mapsto\Tr(x^ay^b\beta)$ of $B^*$. Its points are the ideals supported on the curve $x^ay^b=0$. For every partition $\lambda$ and $i>0$ one has $H^i(L,P^*\otimes\SF_\lambda B)=0$, and the Frobenius series of $\sgn\otimes H^0(L,P^*\otimes\SF_\lambda B)$ is
\[
\Delta_{s_\lambda}\Bigl(e_n\Bigl[\tfrac{1-q^at^b}{M}\,Z\Bigr]\Bigr).
\]
In particular the coefficients of this function in the Schur basis lie in $\N[[q,t]]$.
\end{proposition}

\begin{proof}
The section vanishes at $I$ if and only if $x^ay^b$ is nilpotent on $\C[x,y]/I$. The ideals supported on $k$ points of a curve form a family of dimension $k+(n-k)=n$, so $L$ has codimension $n=\operatorname{rk}B$ in the smooth variety $H_n$. The Koszul complex with the terms $\bw^kB$, shifted by the weight $(q^at^b)^k$, resolves $\OO_L$. Tensored with $P^*\otimes\SF_\lambda B$ its terms have no higher cohomology by Theorem~\ref{thm:A}. By \eqref{eq:local} the Frobenius series is $\sum_\mu s_\lambda[B_\mu]\prod_{(r,s)\in\mu}(1-q^{a+r}t^{b+s})\,\Ht_\mu/w_\mu$. Since $\prod_{(r,s)\in\mu}(1-uq^rt^s)=\Ht_\mu[1-u]$ \cite{Mac95}, the Cauchy formula $e_n[UZ/M]=\sum_\mu\Ht_\mu[U]\Ht_\mu[Z]/w_\mu$ \cite{GHT99} with $U=1-q^at^b$ gives the claim.
\end{proof}

\subsection{A symmetric generating series}\label{ss:series}
Let $W$ be a second alphabet. For $n,m\ge1$ define
\begin{equation}\label{eq:Mnm}
\cM_{n,m}(Z,W)=\omega_Z\sum_{|\mu|=n}\frac{M\,\Pi_\mu}{w_\mu}\;h_m[B_\mu W]\;\Ht_\mu[Z].
\end{equation}

\begin{proposition}\label{prop:symmetry}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{sym-a} $\cM_{n,m}(Z,W)=\cM_{m,n}(W,Z)$.
\item\label{sym-b} The partial derivative of $\cM_{n,m}$ with respect to $p_1[W]$ is
\[
\sum_{|\lambda|=m-1}\omega\bigl(\Delta_{s_\lambda}e_n\bigr)[Z]\;s_\lambda[W],
\]
the Frobenius series of the $S_n\times S_{m-1}$-module $H^0(Z_n,P^*\otimes B^{\otimes(m-1)})$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The Cauchy formula for the modified Macdonald polynomials is $e_m[UW/M]=\sum_{|\lambda|=m}\Ht_\lambda[U]\Ht_\lambda[W]/w_\lambda$ \cite{GHT99}. Put $U=MB_\mu$ and apply $\omega_W$ to get $h_m[B_\mu W]=\omega_W\sum_\lambda\Ht_\lambda[MB_\mu]\Ht_\lambda[W]/w_\lambda$. Hence
\begin{equation}\label{eq:double}
\cM_{n,m}(Z,W)=\omega_Z\,\omega_W\sum_{|\mu|=n}\sum_{|\lambda|=m}\frac{M\;\Pi_\mu\,\Ht_\lambda[MB_\mu]}{w_\mu\,w_\lambda}\;\Ht_\mu[Z]\,\Ht_\lambda[W].
\end{equation}
The reciprocity of Macdonald and Koornwinder \cite[Chapter~VI, Section~6]{Mac95}, \cite{GHT99} states that
\[
\Pi_\mu\,\Ht_\lambda[MB_\mu]=\Pi_\lambda\,\Ht_\mu[MB_\lambda].
\]
So \eqref{eq:double} is unchanged when $(\mu,Z)$ and $(\lambda,W)$ are exchanged.

(b) The derivative of $h_m[B_\mu W]$ with respect to $p_1[W]$ is
\[
B_\mu\,h_{m-1}[B_\mu W]=B_\mu\sum_{|\lambda|=m-1}s_\lambda[B_\mu]\,s_\lambda[W].
\]
Now use \eqref{eq:en}, Theorem~\ref{thm:zerodelta}\ref{zd-b} and the decomposition $B^{\otimes(m-1)}=\bigoplus_\lambda\SF_\lambda B\otimes S^\lambda$, where $S^\lambda$ is the irreducible representation of $S_{m-1}$ indexed by $\lambda$.
\end{proof}

\begin{proposition}\label{prop:tq}
At $t=1/q$,
\begin{equation}\label{eq:tq}
\cM_{n,m}(Z,W)\bigr|_{t=1/q}=q^{-(n-1)(m-1)}\;\frac{h_n\bigl[[m]_qZ\bigr]}{[m]_q}\;\frac{h_m\bigl[[n]_qW\bigr]}{[n]_q}.
\end{equation}
\end{proposition}

\begin{proof}
At $t=1/q$ the cell $(1,1)$ has weight $qt=1$. So $\Pi_\mu=0$ unless $\mu$ is a hook $(n-k,1^k)$, and for this hook
\[
B_\mu=\sum_{r=0}^{n-k-1}q^r+\sum_{s=1}^kq^{-s}=q^{-k}[n]_q .
\]
The factors $q^a-q^{-l-1}$ and $q^{-l}-q^{a+1}$ of $w_\mu$ are not zero. Let $\xi_k[Z]$ be the value of $\omega(M\,\Pi_\mu\Ht_\mu/w_\mu)$ at $t=1/q$ for $\mu=(n-k,1^k)$. It does not depend on $m$, and
\[
\cM_{n,m}(Z,W)\bigr|_{t=1/q}=\Bigl(\sum_{k=0}^{n-1}q^{-km}\,\xi_k[Z]\Bigr)\,h_m\bigl[[n]_qW\bigr].
\]
By Proposition~\ref{prop:symmetry}\ref{sym-a} it is also the product of $h_n[[m]_qZ]$ and a function of $W$. Hence there are $c_{n,m}\in\Q(q)$ with
\begin{equation}\label{eq:xi}
\sum_{k=0}^{n-1}q^{-km}\,\xi_k[Z]=c_{n,m}\,h_n\bigl[[m]_qZ\bigr]\qquad(m\ge1).
\end{equation}
Put $u=q^m$. Since $h_n[(1-u)Z']=(1-u)\sum_k(-u)^ks_{(n-k,1^k)}[Z']$, multiplication of \eqref{eq:xi} by $u^{n-1}$ gives
\[
\sum_{k=0}^{n-1}u^{n-1-k}\,\xi_k[Z]=C(u)\sum_{k=0}^{n-1}(-u)^k\,s_{(n-k,1^k)}\Bigl[\frac Z{1-q}\Bigr],\qquad C(u)=(1-u)\,u^{n-1}c_{n,m},
\]
for $u=q,q^2,q^3,\dots$ The left side is a polynomial in $u$ of degree at most $n-1$, and the hook Schur functions on the right are linearly independent. The coefficients of the hooks $k=0$ and $k=n-1$ show that $C(u)$ and $u^{n-1}C(u)$ agree at these infinitely many points with polynomials of degree at most $n-1$. So $C(u)=C$ is constant and $c_{n,m}=C\,q^{-(n-1)m}/(1-q^m)$. For $m=1$ Proposition~\ref{prop:symmetry}\ref{sym-b} gives $\cM_{n,1}(Z,W)=h_n[Z]\,h_1[W]$, hence $c_{n,1}=1/[n]_q$. Therefore $c_{n,m}=q^{-(n-1)(m-1)}/([m]_q[n]_q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:B}(ii)}]
Let $m=l+1$. The derivative of $h_m[[n]_qW]$ with respect to $p_1[W]$ is $[n]_q\,h_l[[n]_qW]$. By Propositions~\ref{prop:symmetry}\ref{sym-b} and~\ref{prop:tq},
\[
\sum_{|\lambda|=l}\omega\bigl(\Delta_{s_\lambda}e_n\bigr)[Z]\Bigr|_{t=1/q}s_\lambda[W]=q^{-(n-1)l}\;\frac{h_n\bigl[[l+1]_qZ\bigr]}{[l+1]_q}\;\sum_{|\lambda|=l}s_\lambda\bigl[[n]_q\bigr]\,s_\lambda[W].
\]
Comparing coefficients of $s_\lambda[W]$ and applying $\omega$ gives the formula. For $q\to1$ it becomes
\begin{equation}\label{eq:qt1}
\Delta_{s_\lambda}e_n\bigr|_{q=t=1}=\frac{s_\lambda(1^n)}{l+1}\;e_n\bigl[(l+1)Z\bigr],
\end{equation}
and the scalar product of $e_n[(l+1)Z]$ with $h_1^n$ is $(l+1)^n$.
\end{proof}

\subsection{Coprime $n$ and $m$}\label{ss:coprime}
Let $F_n^{(m)}=F_n\times_{H_n}\cdots\times_{H_n}F_n$ with $m$ factors. Its points are $(I;p_1,\dots,p_m)$ with $p_j$ in the support of $I$, and its structure sheaf is $B^{\otimes m}$ as a sheaf on $H_n$. Let $\cZ_{n,m}\subset F_n^{(m)}$ be the closed subscheme defined by the image of the $S_m$-invariant map
\begin{equation}\label{eq:kappa}
\Bp\oplus\OO^2\longrightarrow B^{\otimes m},\qquad \beta\mapsto\sum_{j=1}^m\beta(p_j),\quad(1,0)\mapsto\sum_{j=1}^mx(p_j),\quad(0,1)\mapsto\sum_{j=1}^my(p_j).
\end{equation}

\begin{proposition}\label{prop:coprime}
Let $n$ and $m$ be coprime. The underlying space of $\cZ_{n,m}$ is $Z_n$, embedded by $p_1=\dots=p_m=0$. The bigraded $S_n\times S_m$-module $\cM_{n,m}=H^0(\cZ_{n,m},P^*)$ has Frobenius series $\cM_{n,m}(Z,W)$, and $H^i(\cZ_{n,m},P^*)=0$ for $i>0$.
\end{proposition}

\begin{proof}
Let $(I;p_1,\dots,p_m)$ be a point of $\cZ_{n,m}$. For $h\in\C[x,y]$ the section $h-\frac1n\Tr(h)$ of $B$ lies in $\Bp$. So the functionals $\frac1m\sum_j\ev_{p_j}$ and $\frac1n\Tr$ on $\C[x,y]/I$ are equal. Let $p$ be a point of the support of $I$ and $n_p$ its multiplicity. Then $\Tr=\sum_pn_p\ev_p$, and the functionals $\ev_p$ are linearly independent. Therefore
\[
\frac{|\{j:p_j=p\}|}m=\frac{n_p}n .
\]
Since $n$ and $m$ are coprime and $0<n_p\le n$, this forces $n_p=n$. So $I$ is supported at one point $p$ and $p_1=\dots=p_m=p$. The equations $\sum_jx(p_j)=\sum_jy(p_j)=0$ give $p=0$.

The scheme $F_n^{(m)}$ is finite and flat over $H_n$, hence Cohen--Macaulay of pure dimension $2n$. Locally $\cZ_{n,m}$ is defined in it by $n+1$ equations, and it has dimension $n-1$. So these equations form a regular sequence, and the Koszul complex
\[
\cdots\to B^{\otimes m}\otimes\bw^2(\Bp\oplus\OO^2)\to B^{\otimes m}\otimes(\Bp\oplus\OO^2)\to B^{\otimes m}\to\OO_{\cZ_{n,m}}\to0
\]
is exact and $S_m$-equivariant. After tensoring with $P^*$ its terms are acyclic by Theorem~\ref{thm:A}. This gives the vanishing. The $S_m$-character of the fibre of $B^{\otimes m}$ at $I_\mu$ is encoded by $h_m[B_\mu W]$. By \eqref{eq:local} the Frobenius series of $H^0(\cZ_{n,m},P^*)$ is \eqref{eq:Mnm}.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:C}}]
Restriction from $S_n$ to $S_{n-1}$ corresponds to the derivative with respect to $p_1$. By Proposition~\ref{prop:symmetry}\ref{sym-b} the Frobenius series of the two modules in part (i), restricted to $S_{n-1}\times S_{m-1}$, are the mixed second derivatives of $\cM_{n,m}(Z,W)$ and of $\cM_{m,n}(W,Z)$ with respect to $p_1[Z]$ and $p_1[W]$. They are equal by Proposition~\ref{prop:symmetry}\ref{sym-a}. Part (ii) is Propositions~\ref{prop:coprime}, \ref{prop:symmetry} and~\ref{prop:tq}.
\end{proof}

Taking $q\to1$ along $t=1/q$ in \eqref{eq:tq} gives $\frac1mh_n[mZ]\cdot\frac1nh_m[nW]$. For coprime $n$ and $m$ the first factor is the character of $S_n$ on functions on $(\mathbb Z/m)^n/(\mathbb Z/m)$, and the second is the character of $S_m$ on functions on $(\mathbb Z/n)^m/(\mathbb Z/n)$. The coprimality condition can also be tested after restriction.

\begin{corollary}\label{cor:young}
Let $\mathbf a,\mathbf b$ be compositions of $n,m$. On the product of Young subgroups $S_{\mathbf a}\times S_{\mathbf b}$, \eqref{eq:Mnm} is a finite bigraded character if and only if the parts of the two compositions together have greatest common divisor one.
\end{corollary}
\begin{proof}
Choose weights $\alpha_i,\beta_j$ constant on the respective blocks, each list of total one. We want
$\sum_{i\in I}\alpha_i\ne\sum_{j\in J}\beta_j$
except for the two empty sets or the two full sets. An equality is forced on the whole parameter space precisely when $I,J$ take the same fraction of every block, since the block totals in each list vary independently subject to their sum. A proper nonzero such fraction exists precisely when the joint gcd exceeds one. Otherwise avoid the finitely many proper hyperplanes.

On $X_n\times_{H_n}F_n^{(m)}$ impose
\[
       \sum_i\alpha_i\ev_{P_i}=\sum_j\beta_j\ev_{p_j},
       \qquad \sum_i\alpha_i P_i=0 .
\]
Interpolation forces a single support point, and the second equation places it at zero. Again the $n+1$ equations form a regular sequence. Twist by $\sgn_n\otimes\OO(-1)$ and push to $H_n$. The Koszul terms are those of Proposition~\ref{prop:coprime} restricted to the two subgroups, so their cokernel on sections realizes the character.

Conversely take one cycle per block and use \eqref{eq:tq}. Apart from a power of $q$ the value is
\[
               \frac{\prod_i [m]_{q^{a_i}}\prod_j [n]_{q^{b_j}}}
                    {[m]_q[n]_q}.
\]
At a primitive root of order a prime dividing all the parts the numerator is nonzero and the denominator has a double zero. A finite character cannot have this pole.
\end{proof}

\subsection{Degree zero}
We take evaluations at the marks on the universal family. The order of the labels fixes the sign of their exterior product.
\begin{lemma}\label{lem:degreezero}
The elements of bidegree $(0,0)$ in $N(n,l)$ are the linear combinations of the products $\ev_{c_1}\wedge\dots\wedge\ev_{c_n}$, where every $c_i$ is one of $P_1,\dots,P_n,p_1,\dots,p_l$.
\end{lemma}

\begin{proof}
For $l=0$ this is clear. Let $l\ge1$ and $|S|=k\ge1$. By Proposition~\ref{prop:covariants} the part of bidegree $(0,0)$ of $\Np(S,l)$ is
\[
\bigl(\Sym^{l-k}(V^*)\otimes V^{\otimes l}\otimes\det\nolimits^{-1}\bigr)^{\GL_k}=\Hom_{\GL_k}\bigl(\Sym^{l-k}V\otimes\det,\,V^{\otimes l}\bigr),\qquad V=\C^k .
\]
For $k>l$ the summand is zero, so take $k\le l$. The representation $\Sym^{l-k}V\otimes\det$ is irreducible with highest weight $(l-k+1,1^{k-1})$. So by Schur--Weyl duality this space is zero or an irreducible representation of $S_l$. For $J\subseteq[l]$ with $|J|=k$ let $e_J\in\Np(S,l)$ be the product of the $\ev_{p_j}$, $j\in J$, for the points indexed by $S$. Its component at $f$ is $\pm1$ if $f$ maps $J$ bijectively to $S$, and zero otherwise. The $e_J$ span a nonzero $S_l$-stable subspace, hence the whole space. The product of the $\ev_{P_i}$, $i\notin S$, and the $\ev_{p_j}$, $j\in J$, lies in $N(n,l)^{\ge k}$, and its class in $G_k$ is $\pm e_J$ in the summand of $S$. Now use Theorem~\ref{thm:sections}\ref{van-b}.
\end{proof}

\subsection{Generation in small ranks}

The following argument gives an independent proof of generation in small ranks and a consequence for the isospectral commuting variety.

\begin{proposition}\label{prop:generation}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{gen-a} For $k\le3$ points the ring $\C[\fX]$ is generated by the images of $\C[\fC]$ and $\C[X,Y]$. In other words, the isospectral commuting variety of $\mathfrak{gl}_k$ is normal.
\item\label{gen-b} If $n\le3$ or $l\le3$, then $N(n,l)$ is generated over $\C[P_1,\dots,P_n,p_1,\dots,p_l]$ by its elements of bidegree $(0,0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $V=\C^k$ and let $D$ be the quotient of $\C[\fX]$ by the subring generated by $\C[\fC]$ and $\C[X,Y]$. By \cite[Theorem~1.9.1]{Gin12}, for every $r\ge0$,
\[
\bigl(\C[\fX]\otimes\Sym^r(V^*)\otimes V^{\otimes r}\bigr)^{\GL_k}\cong H^0(H_k,P\otimes B^{\otimes r}).
\]
By \ref{H4} the right side is generated over $\C[X,Y][p_1,\dots,p_r]$ by $1$. This element corresponds to $v^{\otimes r}$, and $p_j$ acts on the $j$-th factor $V$ by the matrices $x$ and $y$. So all coefficients of these covariants lie in the subring, and $(D\otimes\Sym^r(V^*)\otimes V^{\otimes r})^{\GL_k}=0$ because $\GL_k$ is reductive. By the Pieri rule $\Sym^r(V^*)\otimes V^{\otimes r}$ with $r=-\lambda_k$ contains the irreducible representation $\SF_\lambda V$ of every highest weight $\lambda=(\lambda_1\ge\dots\ge\lambda_k)$ with $\sum_i\lambda_i=0$ and $\lambda_{k-1}\ge0$. Therefore $(D\otimes\SF_\lambda V)^{\GL_k}=0$ for these $\lambda$. The transposition $(x,y)\mapsto(x^T,y^T)$ is an automorphism of $\fC$ and of $\fX$ that fixes the points $P_i$ and exchanges $V$ and $V^*$. So $(D\otimes\SF_\lambda V)^{\GL_k}=0$ also if $\sum_i\lambda_i=0$ and $\lambda_2\le0$. For $k\le3$ these are all highest weights with $\sum_i\lambda_i=0$. The scalar matrices act trivially on $D$, so no other representations occur in $D$, and $D=0$.

(b) By Theorem~\ref{thm:sections}\ref{van-b} and the proof of Lemma~\ref{lem:degreezero} it is enough to show that $\Np(k,l)$ is generated over $\C[P_1,\dots,P_k,p_1,\dots,p_l]$ by the elements $e_J$, $|J|=k$, for all $k\le\min(n,l)$. By (a) the ring $\C[\fX\times V]$ is generated over $\C[X,Y]$ by the entries of $x$, $y$ and $v$. Since $\GL_k$ is reductive, the covariants in Proposition~\ref{prop:covariants} are the $\C[X,Y]$-linear combinations of covariants of two arbitrary matrices $x,y$ and a vector $v$ with values in $V^{\otimes l}\otimes\det^{-1}$. By the first fundamental theorem for $\operatorname{SL}_k$ \cite{Wey46} these are generated over the invariants of $x$ and $y$ by the following tensors. Choose $J\subseteq[l]$ with $|J|=k$ and words $w_1,\dots,w_l$ in $x$ and $y$, put $v$ in every position $j\notin J$ and the antisymmetric tensor of $V$ in the positions $j\in J$, and apply $w_j$ in every position $j$. On $\fX$ the invariants of $x$ and $y$ lie in $\C[X,Y]$, and $w_j$ acts as the monomial $w_j(p_j)$. By \eqref{eq:pole} the tensor with $w_1=\dots=w_l=1$ is $\pm e_J$.
\end{proof}

\begin{remark}\label{rem:generation}
In arbitrary rank the proof gives a restriction on the normalization quotient $D$ of part (a). By Proposition~\ref{prop:covariants} and Theorem~\ref{thm:detgen}, all covariants with values in $V^{\otimes l}\otimes\det^{-1}$ and with an auxiliary vector variable have coefficients in the subring. Indeed the determinant generators for $\Np$ are the tensors of part (b), and powers of the marked coordinates act by the two matrices. Taking $l=k$ and vector degree zero gives $(D\otimes V^{\otimes k}\otimes\det^{-1})^{\GL_k}=0$. By Schur--Weyl duality and transposition, any highest weight $\lambda$ occurring in $D$ satisfies both $\lambda_1\ge2$ and $\lambda_k\le-2$, in addition to $\lambda_2>0>\lambda_{k-1}$ from part (a).
\end{remark}

The independent rank-three proof above is included for its restriction on possible highest weights in all ranks. Hemelsoet, Lachowska and Qi \cite[Corollary~5.2]{HLQ} prove normality through rank eight and identify normality in type A with triviality of the group action on the principal block centre of the small quantum group.

\section{The module generated by the Vandermonde determinant}\label{sec:vandermonde}

\subsection{Pairings}\label{ss:pairing}
The rest of the paper concerns the superspace coinvariants $R_n$ and the module $\cE_n$. This section describes the annihilator of the module generated by the Vandermonde determinant.

Let $\zeta_1,\dots,\zeta_n$ be commuting variables and let
\[
C_n=\C[\zeta_1,\dots,\zeta_n]/(e_1(\zeta),\dots,e_n(\zeta)).
\]
Since $\prod_i(t-\zeta_i)=t^n$ in $C_n[t]$, one has $\zeta_i^n=0$ in $C_n$. The $S_n$-invariants of $C_n$ are the constants. The ideal of constant coefficient operators that annihilate the Vandermonde determinant is
\begin{equation}\label{eq:steinberg}
\{g\in\C[\zeta]:\ g(\partial)\Delta_n=0\}=(e_1,\dots,e_n)
\end{equation}
\cite{Ste64}. For $f,g\in\C[X,Y,\Theta]$ put
\[
\langle f,g\rangle=\bigl(f(\partial)g\bigr)(0),
\]
where $f(\partial)$ is obtained by replacing $x_i,y_i,\theta_i$ with $\partial_{x_i},\partial_{y_i},\partial_{\theta_i}$; the $\partial_{\theta_i}$ are left derivations. This pairing is perfect in each multidegree. The annihilator of a graded subspace $U$ is written $U^\perp$. If $U$ is closed under all partial derivatives then $U^\perp$ is an ideal, and conversely. In particular $\cH_n=J_n^\perp$. The same notation is used for $\Sym(V\otimes\C^n)$ and $\Sym(V^*\otimes\C^n)$.

\subsection{Several alphabets}\label{ss:several}
Let $\delta_1,\dots,\delta_n$ and $\delta'_1,\dots,\delta'_{n-1}$ be the standard bases of $\C^n$ and $\C^{n-1}$. For a finite-dimensional superspace $W$ define the algebra homomorphism
\begin{equation}\label{eq:sigma}
\sigma_W:\ \Sym(W\otimes\C^n)\longrightarrow\Sym(W\otimes\C^{n-1})\otimes C_n,\qquad
w\otimes\delta_i\longmapsto\sum_{r=1}^{n-1}(w\otimes\delta'_r)\otimes\zeta_i^r .
\end{equation}
It is $S_n$-equivariant for the simultaneous permutation of the $\delta_i$ and the $\zeta_i$, and natural in $W$.

\begin{lemma}\label{lem:functor}
There are $S_n$-modules $Q_\lambda$, independent of $W$, with
$\im\sigma_W\cong\bigoplus_\lambda\SF_\lambda W\otimes Q_\lambda$.
\end{lemma}

\begin{proof}
In degree $d$ the map $\sigma_W$ is obtained from the $S_d\times S_n$-equivariant map
\[
\varphi_d:(\C^n)^{\otimes d}\to(\C^{n-1})^{\otimes d}\otimes C_n,\qquad
\delta_{i_1}\otimes\cdots\otimes\delta_{i_d}\mapsto\sum_{r_1,\dots,r_d}\delta'_{r_1}\otimes\cdots\otimes\delta'_{r_d}\otimes\zeta_{i_1}^{r_1}\cdots\zeta_{i_d}^{r_d}
\]
by tensoring with $W^{\otimes d}$ and taking $S_d$-coinvariants. Taking coinvariants is exact, so $(\im\sigma_W)_d=(W^{\otimes d}\otimes\im\varphi_d)_{S_d}$. Schur--Weyl duality gives the decomposition, for even and for super $W$ \cite{BR87}.
\end{proof}

Let $V$ be a vector space with basis $v_1,\dots,v_k$. Identify $\Sym(V\otimes\C^n)$ with the polynomials in the alphabets $x^{(1)},\dots,x^{(k)}$, and put $\cE_n(V)=\cE_n\cap\Sym(V\otimes\C^n)$. Then $\cE_n(V)=\bigoplus_\lambda\SF_\lambda V\otimes M_\lambda$ with $S_n$-modules $M_\lambda$ that do not depend on $V$, and $\cE_n=\sum_\lambda s_\lambda\otimes\Fr_{M_\lambda}$.

\begin{proposition}\label{prop:several}
For every $V$ one has $\cE_n(V)=(\ker\sigma_{V^*})^\perp$. Consequently $M_\lambda\cong Q_\lambda$ for every $\lambda$.
\end{proposition}

\begin{proof}
Let $A_{a,r}$ $(1\le a\le k,\ 1\le r\le n-1)$ be commuting parameters and set
\[
\Omega=\exp\Bigl(\sum_{a,r}A_{a,r}E^{(r)}_{a,0}\Bigr)\Delta_n(x^{(0)}) .
\]
The operators $E^{(r)}_{a,0}$ commute, lower the degree in $x^{(0)}$, and satisfy $[\partial_{x^{(a)}_i},E^{(r)}_{a,0}]=\partial^{\,r}_{x_i^{(0)}}$. Hence $\Omega$ is polynomial in $A$ and
\begin{equation}\label{eq:taylor}
\frac{\partial\,\Omega}{\partial x_i^{(a)}}=\Bigl(\sum_rA_{a,r}\,\partial^{\,r}_{x_i^{(0)}}\Bigr)\Omega .
\end{equation}
For $f\in\Sym(V^*\otimes\C^n)$ and $h\in\C[\zeta]$, repeated use of \eqref{eq:taylor} gives
\begin{equation}\label{eq:pair}
\bigl(f(\partial)\,h(\partial_{x^{(0)}})\,\Omega\bigr)(0)=\bigl((h\cdot\sigma_{V^*}(f))(\partial_{x^{(0)}})\,\Delta_n(x^{(0)})\bigr)(0),
\end{equation}
where the generator of $\Sym(V^*\otimes\C^{n-1})$ dual to $v_a$ and with index $r$ is $A_{a,r}$. Let $U$ be the span of the coefficients of all monomials in $A$ in the polynomials $h(\partial_{x^{(0)}})\Omega|_{x^{(0)}=0}$. Setting $x^{(0)}=0$ projects onto a weight space for the torus of $\GL_\infty$, so $U\subseteq\cE_n(V)$. By \eqref{eq:pair} and \eqref{eq:steinberg}, $f\in U^\perp$ if and only if $\sigma_{V^*}(f)=0$. Thus $U=(\ker\sigma_{V^*})^\perp$.

It remains to show that $\ker\sigma_{V^*}$ annihilates $\cE_n(V)$. An element $g\in\cE_n(V)$ is obtained from $\Delta_n(x^{(0)})$ by finitely many operators, which involve finitely many alphabets. Let $W$ be the dual of the space spanned by these alphabets and by $V$, and let $\xi^{(a)}_i$ be the variables of $\Sym(W\otimes\C^n)$. The kernel $K=\ker\sigma_W$ is an ideal. It is stable under the derivations
\[
D^{(r)}_{a,b}=\sum_i(\xi_i^{(b)})^r\,\partial/\partial\xi_i^{(a)}
\]
adjoint to $E^{(r)}_{a,b}$, because $\sigma_W D^{(r)}_{a,b}=\widetilde D\sigma_W$ for the $C_n$-linear derivation $\widetilde D$ that sends $A_{a,m}$ to the coefficient of $\zeta^m$ in $(\sum_sA_{b,s}\zeta^s)^r$ and the other generators to zero. If $f\in K$, then the part $f_0$ of $f$ that involves only $\xi^{(0)}$ becomes zero in $C_n$ under $\xi^{(0)}_i\mapsto\zeta_i$, as one sees by setting $A_{0,1}=1$ and all other parameters equal to zero. By \eqref{eq:steinberg}, $\langle f,\Delta_n(x^{(0)})\rangle=\langle f_0,\Delta_n(x^{(0)})\rangle=0$. The space $K^\perp$ therefore contains $\Delta_n(x^{(0)})$ and is closed under the partial derivatives and the operators $E^{(r)}_{a,b}$ in the chosen alphabets, so $g\in K^\perp$. By naturality for the inclusion $V^*\subset W$ given by the chosen basis, $\ker\sigma_{V^*}\subseteq K$, hence $g\in(\ker\sigma_{V^*})^\perp$.

The perfect pairing identifies $\im\sigma_{V^*}$ with the graded dual of $\cE_n(V)$. Comparing $\bigoplus\SF_\lambda(V^*)\otimes Q_\lambda$ with $\bigoplus(\SF_\lambda V)^*\otimes M_\lambda^*$ gives $Q_\lambda\cong M_\lambda^*\cong M_\lambda$.
\end{proof}

\subsection{Superspace}\label{ss:super}
Let $\C^{2|1}$ have even basis vectors $x,y$ of weights $q,t$ and an odd basis vector $\theta$ of weight $u$. Then $\Sym(\C^{2|1}\otimes\C^n)=\C[X,Y,\Theta]$, with $\theta_i=\theta\otimes\delta_i$. The character of $\SF_\lambda(\C^{2|1})$ is obtained from the branching rule: the skew functor $\SF_{\lambda/\mu}$ of an odd line has dimension one if $\lambda/\mu$ is a vertical strip and is zero otherwise. Hence
\begin{equation}\label{eq:superschur}
\operatorname{ch}\SF_\lambda(\C^{2|1})=\sum_{b\ge0}u^b(e_b^\perp s_\lambda)(q,t)=s_\lambda(q,t\,|\,u).
\end{equation}
Lemma~\ref{lem:functor}, Proposition~\ref{prop:several} and \eqref{eq:superschur} give
\begin{equation}\label{eq:skewimage}
\Fr_{\im\sigma_{\C^{2|1}}}(Z;q,t,u)=\sum_{b\ge0}u^b\bigl((e_b^\perp\otimes\Id)\cE_n\bigr)(q,t;Z).
\end{equation}

Let $a(\zeta)=\sum_{r=1}^{n-1}a_r\zeta^r$ and $\alpha(\zeta)=\sum_{r=1}^{n-1}\alpha_r\zeta^r$ with even $a_r$ and odd $\alpha_r$, and define
\begin{equation}\label{eq:tau}
\tau_n:\C[X,Y,\Theta]\to C_n[a_1,\dots,a_{n-1}]\otimes\bw[\alpha_1,\dots,\alpha_{n-1}],\qquad
x_i\mapsto\zeta_i,\quad y_i\mapsto a(\zeta_i),\quad\theta_i\mapsto\alpha(\zeta_i).
\end{equation}

\begin{lemma}\label{lem:normal}
$\ker\sigma_{\C^{2|1}}=\ker\tau_n$.
\end{lemma}

\begin{proof}
Under $\sigma_{\C^{2|1}}$ one has $x_i\mapsto c(\zeta_i)$, $y_i\mapsto a(\zeta_i)$, $\theta_i\mapsto\alpha(\zeta_i)$ with a third generic polynomial $c(\zeta)=\sum_{r=1}^{n-1}c_r\zeta^r$. Setting $c(\zeta)=\zeta$ gives $\tau_n$, so $\ker\sigma_{\C^{2|1}}\subseteq\ker\tau_n$. For the converse invert $c_1$. The substitution $\zeta_i\mapsto c(\zeta_i)$ preserves the ideal generated by the symmetric polynomials without constant term and is an automorphism $\gamma$ of $C_n[c_1^{\pm1},c_2,\dots,c_{n-1}]$, because $c(\zeta)$ has a compositional inverse modulo $\zeta^n$. Let $\tilde a,\tilde\alpha$ be the polynomials with $\tilde a(c(\zeta))\equiv a(\zeta)$ and $\tilde\alpha(c(\zeta))\equiv\alpha(\zeta)$ modulo $\zeta^n$. Then $\sigma_{\C^{2|1}}(f)=\gamma\bigl(\tau_n(f)|_{a=\tilde a,\alpha=\tilde\alpha}\bigr)$, which is zero if $\tau_n(f)=0$.
\end{proof}

\begin{proposition}\label{prop:supermodule}
Let $\cP_n$ be the smallest subspace of $\C[X,Y,\Theta]$ that contains $\Delta_n(X)$ and is closed under $\partial_{x_i},\partial_{y_i},\partial_{\theta_i}$ and the operators $E_r,F_r$ of \eqref{eq:EF}. Then $\cP_n=(\ker\tau_n)^\perp$, and $\cP_n$ is spanned by the polynomials
$\partial_X^\beta E_1^{m_1}\cdots E_{n-1}^{m_{n-1}}F_{r_1}\cdots F_{r_b}\Delta_n(X)$.
\end{proposition}

\begin{proof}
Put $\Omega=\exp\bigl(\sum_ra_rE_r+\sum_rF_r\alpha_r\bigr)\Delta_n(X)$. As in \eqref{eq:taylor},
\[
\partial_{y_i}\Omega=a(\partial_{x_i})\Omega,\qquad\partial_{\theta_i}\Omega=\alpha(\partial_{x_i})\Omega,
\]
and therefore $\bigl(f(\partial)h(\partial_X)\Omega\bigr)(0)=\bigl((h\,\tau_n(f))(\partial_X)\Delta_n(X)\bigr)(0)$ for $f\in\C[X,Y,\Theta]$, $h\in\C[\zeta]$. Hence $(\ker\tau_n)^\perp$ is the span of the coefficients of the polynomials $h(\partial_X)\Omega$ in the parameters, which are the polynomials in the statement. They lie in $\cP_n$. Conversely $\ker\tau_n$ is an ideal, and it is stable under $\sum_ix_i^r\partial_{y_i}$ and $\sum_ix_i^r\partial_{\theta_i}$, because $\tau_n$ intertwines these derivations with $\partial_{a_r}$ and $\partial_{\alpha_r}$. These derivations are adjoint to $E_r$ and $F_r$ up to sign. So $(\ker\tau_n)^\perp$ is closed under the operators that define $\cP_n$. It contains $\Delta_n(X)$, the constant coefficient of $\Omega$.
\end{proof}

An $S_n$-invariant without constant term is mapped by $\tau_n$ to an element whose coefficients are $S_n$-invariants of positive degree in $C_n$, hence to zero. Therefore
\begin{equation}\label{eq:JinK}
J_n\subseteq\ker\tau_n,\qquad \cP_n\subseteq\cH_n .
\end{equation}
Theorem~\ref{thm:F}(i) is the equality $J_n=\ker\tau_n$.

\section{Coinvariants in superspace}\label{sec:super}

\subsection{Sections and coinvariants}\label{ss:sectionscoinv}
Write $\bw^b\Theta$ for the $b$-th exterior power of the span of $\theta_1,\dots,\theta_n$ and $J_{n,b}$ for the component of $J_n$ of degree $b$ in $\Theta$, so that $R_{n,b}=\C[X,Y]\otimes\bw^b\Theta/J_{n,b}$. Let
\[
\epsilon_b:\C[X,Y]\otimes\bw^b\Theta\longrightarrow H^0(Z_n,P\otimes\bw^b\Bpd),\qquad \theta_i\longmapsto\ev_i|_{\Bp}.
\]

\begin{theorem}\label{thm:super}
Let $0\le b\le n-1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{super-a} $H^i(Z_n,P\otimes\bw^b\Bpd)=0$ for $i>0$, and the Frobenius series of $H^0(Z_n,P\otimes\bw^b\Bpd)$ is $\Delta'_{e_{n-1-b}}e_n$.
\item\label{super-b} The map $\epsilon_b$ is surjective, and its kernel is $J_{n,b}$.
\end{enumerate}
\end{theorem}

The bundle $\Bp$ has rank $n-1$ and determinant $\OO(1)$, so $\bw^b\Bpd\otimes\OO(1)\cong\bw^{n-1-b}\Bp$. With \ref{H1} this gives
\begin{equation}\label{eq:switch}
P\otimes\bw^b\Bpd\ \cong\ \sgn\otimes P^*\otimes\bw^{n-1-b}\Bp .
\end{equation}
Part (a) is therefore Theorem~\ref{thm:zerodelta} for $\SF_\kappa\Bp$ with $\kappa=(1^{n-1-b})$. Part (b) is proved in Section~\ref{ss:superproof} from the presentation \eqref{eq:presentation}, whose terms are described in Section~\ref{ss:generators}.

\subsection{The chart of curves}\label{ss:chart}
Let $U_x\subset H_n$ be the open set of ideals $I$ for which $1,x,\dots,x^{n-1}$ is a basis of $\C[x,y]/I$.

\begin{lemma}\label{lem:chart}
The kernel of $\epsilon_b$ is the component of $\ker\tau_n$ of degree $b$ in $\Theta$.
\end{lemma}

\begin{proof}
On $U_x$ the ideal $I$ is generated by $\prod_i(x-\zeta_i)$ and $y-\sum_{r=0}^{n-1}a_rx^r$ with uniquely determined $a_r$ and elementary symmetric functions $e_i(\zeta)$. These are coordinates on $U_x\cong\C^{2n}$. The variety $\Spec\C[\zeta_1,\dots,\zeta_n,a_0,\dots,a_{n-1}]$ with $P_i=(\zeta_i,\sum_ra_r\zeta_i^r)$ is finite and birational over the normal variety $\rho^{-1}(U_x)$, so it is equal to $\rho^{-1}(U_x)$. The zero fibre is defined by the vanishing of the polarized power sums $\sum_ix_i^ry_i^s$, $r+s>0$. On $U_x$ they vanish if and only if $e_1(\zeta)=\cdots=e_n(\zeta)=0$ and $a_0=0$. Hence
\[
Z_n\cap U_x=\Spec\C[a_1,\dots,a_{n-1}],\qquad P|_{Z_n\cap U_x}=C_n[a_1,\dots,a_{n-1}].
\]
The traces of $x,\dots,x^{n-1}$ vanish on $Z_n\cap U_x$, so these sections form a basis of $\Bp$ there. Let $\alpha_1,\dots,\alpha_{n-1}$ be the dual basis of $\Bpd$. Then $\ev_i|_{\Bp}=\sum_r\zeta_i^r\alpha_r=\alpha(\zeta_i)$ and $y_i=a(\zeta_i)$. So the restriction of $\epsilon_b$ to $Z_n\cap U_x$ is $\tau_n$ in degree $b$. The restriction of sections to $Z_n\cap U_x$ is injective because $Z_n$ is integral and $P\otimes\bw^b\Bpd$ is locally free.
\end{proof}

By \eqref{eq:skewimage} and Lemma~\ref{lem:normal}, the Frobenius series of the image of $\epsilon_b$ is
\begin{equation}\label{eq:imeps}
\Fr_{\im\epsilon_b}(Z;q,t)=\bigl((e_b^\perp\otimes\Id)\cE_n\bigr)(q,t;Z).
\end{equation}

\subsection{Contraction with a point}\label{ss:generators}
Sections of a bundle $P\otimes A\otimes B$ on $H_n$ are sections of $P\otimes A$ on $F_n$. They are families of sections indexed by the points $p=P_1,\dots,P_n$ of $F_n$, and we write $g(p)$ for such a family. On $F_n$ the functional $\ev_p\in B^*$ is defined, with $\ev_p=\theta_i$ for $p=P_i$. Let $K=\ker(\ev_p:B|_{F_n}\to\OO_{F_n})$. Both $K$ and $\Bp$ are complements of $\OO\cdot1$ in $B|_{F_n}$, so
\begin{equation}\label{eq:Kiso}
K\cong B/\OO\cong\Bp|_{F_n},\qquad \beta\mapsto\beta-\tfrac1n\Tr(\beta).
\end{equation}
The contraction $\iota_p$ with $\ev_p$ maps $\bw^{j+1}B|_{F_n}$ onto $\bw^jK$.

\begin{lemma}\label{lem:onepoint}
Every element of $H^0(H_n,P\otimes\bw^bB^*\otimes B)$ has the form
\[
g(p)=\sum_{|S|=b}F_S(p)\,\theta_S+\sum_{|R|=b-1}G_R(p)\,\ev_p\wedge\theta_R,\qquad F_S,G_R\in\C[X,Y][p].
\]
\end{lemma}

\begin{proof}
Write $g=\sum_ig_i\otimes\eps_i$ as in Lemma~\ref{lem:sections}\ref{sec-b}, where $g_i=g(P_i)$, and fix $S$. For $a,c\notin S$ the coefficients $g_i^S$ of $\theta_S$ satisfy $g_a^S-g_c^S\in I_{ac}$. By \ref{H4} for the points $P_i$, $i\notin S$, there is $F_S$ with $g_i^S=F_S(P_i)$ for all $i\notin S$. Subtract $\sum_SF_S(p)\theta_S$. Now $g_i^S=0$ unless $i\in S$. For $|R|=b-1$ and $i\notin R$ let $h_i$ be the coefficient of $\theta_i\wedge\theta_R$ in $g_i$. For $a,c\notin R$ the coefficient of $(\theta_a+\theta_c)\wedge\theta_R\otimes(\eps_a-\eps_c)$ in $g$ is $\frac14(h_a-h_c)$, so $h_a-h_c\in I_{ac}$. Hence there is $G_R$ with $h_i=G_R(P_i)$ for all $i\notin R$, and the remaining section is $\sum_RG_R(p)\,\ev_p\wedge\theta_R$.
\end{proof}

\begin{proposition}\label{prop:contraction}
Let $j,k\ge0$, and let $q$ be a further point of $\C^2$. The map
\[
\kappa_{j,k}:H^0\bigl(H_n,P^*\otimes\bw^{j+1}B\otimes\bw^{k+1}B\bigr)\otimes\C[q]\to H^0\bigl(F_n,P^*\otimes\bw^jK\otimes\bw^kK\bigr),
\]
$g\mapsto(\iota_p\otimes\iota_p)(g)|_{q=p}$, is surjective.
\end{proposition}

\begin{proof}
Let $\mathsf B$ and $\mathsf C$ be the source and the target of $\kappa_{j,k}$, as modules over $\C[P_1,\dots,P_n,q]$, and let $\mathsf A=H^0(H_{n+1},P^*\otimes\bw^{j+1}\Bp\otimes\bw^{k+1}\Bp)$ for the points $P_1,\dots,P_n$ and $P_{n+1}=q$. We claim that there is an exact sequence
\begin{equation}\label{eq:ABC}
0\to\mathsf A\to\mathsf B\xrightarrow{\ \kappa_{j,k}\ }\mathsf C .
\end{equation}
Map $\Bp$ on $H_{n+1}$ to $\bigoplus_{i\le n}\OO\,\eps_i$ by $\beta\mapsto\sum_{i\le n}(\beta(P_i)-\beta(q))\eps_i$. By \eqref{eq:Blocal} the image of $\rho^*\Bp$ near $D_{ab}$ is given by the same formula as for $B$ on $H_n$ if $a,b\le n$, and near $D_{c,n+1}$ it is $\OO(-D_{c,n+1})\eps_c\oplus\bigoplus_{i\ne c}\OO\,\eps_i$. Since $(J\OO)^{-1}=\OO(D_{ab})$ there, $\mathsf A$ is the submodule of all $g\in\mathsf B$ for which the terms with $\eps_c$ in both exterior factors have coefficients in $(q-P_c)$, for $c=1,\dots,n$. This is the condition $\kappa_{j,k}(g)=0$.

We prove by induction on $n$, for all $j,k\ge-1$ and with $\bw^{-1}K=0$, that the cokernel $\mathsf Q$ of $\kappa_{j,k}$ is zero. If $j=-1$ or $k=-1$ then $\mathsf C=0$. Let $j,k\ge0$. If $n=1$ then $K=0$ and only $j=k=0$ matters, where $\kappa_{0,0}$ is the surjection $\C[P_1,q]\to\C[P_1]$. If $n=2$ then $K$ has rank one, and $\mathsf C=0$ unless $j,k\le1$. For $j=k=0$ the map $N(2,2)\to N(2,1)$, $(g_{ij})\mapsto(g_{11},g_{22})$ is surjective. In the other cases $\mathsf C$ consists of pairs $(h_1,h_2)$, the values at $p=P_1$ and $p=P_2$, and \eqref{eq:Blocal} gives the following description. For $(j,k)=(1,0)$ and $(0,1)$ the elements of $\mathsf B$ are the pairs $(g_1,g_2)$ with $g_i\in\C[P_1,P_2,q]$ and $g_1-g_2\in I_{12}$, those of $\mathsf C$ satisfy $h_1-h_2\in I_{12}$, and $h_i=g_i|_{q=P_i}$ for a suitable choice of signs. For $(j,k)=(1,1)$ the elements of $\mathsf B$ are the $g\in I_{12}\subset\C[P_1,P_2,q]$, those of $\mathsf C$ satisfy $h_1,h_2\in I_{12}$ and $h_1-h_2\in I_{12}^2$, and $h_i=g|_{q=P_i}$. The first map is clearly surjective. For the second, if $h_1-h_2=\sum_{\alpha,\beta}(P_1-P_2)^\alpha(P_1-P_2)^\beta u_{\alpha\beta}$ with $|\alpha|=|\beta|=1$, then $g=h_2+\sum_{\alpha,\beta}(q-P_2)^\alpha(P_1-P_2)^\beta u_{\alpha\beta}$ is mapped to $(h_1,h_2)$.

Let $n\ge3$. First, $\mathsf Q$ is supported on the small diagonal $P_1=\dots=P_n=q$. At a point of $(\C^2)^{n+1}$ whose entries are not all equal, separate the $n+1$ points into two nonempty groups as in Step~1 of Section~\ref{ss:proof}. If $q$ is separated from all $P_i$, then $\mathsf C$ becomes zero. Otherwise let $S''$ be the set of the $P_i$ in the group of $q$ and $S$ the set of the others. Then $B=B_S\oplus B_{S''}$, $K=B_S\oplus K_{S''}$, and $\kappa_{j,k}$ becomes the sum over $a,d$ of the tensor products of $H^0(H_S,P^*\otimes\bw^aB\otimes\bw^dB)$ with the maps $\kappa_{j-a,k-d}$ for $S''$. These are surjective by induction.

Let $\dd$ be the ideal of the small diagonal of the $n+1$ points. By Theorem~\ref{thm:A} and Lemma~\ref{lem:local}\ref{loc-a}, $H^i_\dd(\mathsf A)=0$ for $i\le n-1$. Similarly $H^i_\dd(\mathsf B)=0$ for $i\le n$, since $q$ is a free variable. By \eqref{eq:Kiso}, $\mathsf C=H^0(H_n,P^*\otimes B\otimes\bw^j\Bp\otimes\bw^k\Bp)$, and $q$ acts on it as $p\in\{P_1,\dots,P_n\}$, so $H^i_\dd(\mathsf C)=H^i_{\dd_{[n]}}(\mathsf C)=0$ for $i\le n-2$. Let $\mathsf I$ be the image of $\kappa_{j,k}$. The sequences $0\to\mathsf A\to\mathsf B\to\mathsf I\to0$ and $0\to\mathsf I\to\mathsf C\to\mathsf Q\to0$ give injections
\[
\mathsf Q=H^0_\dd(\mathsf Q)\hookrightarrow H^1_\dd(\mathsf I)\hookrightarrow H^2_\dd(\mathsf A)=0,
\]
because $H^0_\dd(\mathsf C)=0$, $H^1_\dd(\mathsf B)=0$ and $2\le n-1$.
\end{proof}

By \ref{H1}, $P\otimes\bw^bB^*\cong\sgn\otimes P^*\otimes\bw^{n-b}B$, where $\omega\in\OO(-1)\otimes\bw^{n-b}B$ corresponds to the form $\beta\mapsto\omega\wedge\beta$ on $\bw^bB$. For $\beta\in\bw^bK$ one has $\iota_p(\omega\wedge\beta)=\iota_p(\omega)\wedge\beta$. So the contraction $\iota_p$ on $\bw^{n-b}B$ corresponds to the restriction $\bw^bB^*\to\bw^bK^*$, whose kernel is $\ev_p\wedge\bw^{b-1}B^*$.

\subsection{Proof of Theorem~\ref{thm:super}\ref{super-b}}\label{ss:superproof}
For a section $g$ of $P\otimes\bw^bB^*\otimes B$ put $\av(g)=\frac1n\sum_{i=1}^ng(P_i)\in\C[X,Y]\otimes\bw^b\Theta$. The support of an ideal in $Z_n$ is the origin with multiplicity $n$, so on the reduced scheme $Z_n$ the map $\frac1n\Tr:B\to\OO_{Z_n}$ is the evaluation at the origin. This is the map $B\to\OO_{Z_n}$ in \eqref{eq:koszul}.

\smallskip
\emph{Surjectivity.} By \eqref{eq:switch}, Theorem~\ref{thm:A} and \eqref{eq:koszul}, every element of $H^0(Z_n,P\otimes\bw^b\Bpd)$ is the image of a section of $P\otimes\bw^b\Bpd\otimes B$ on $H_n$. The surjection $\bw^bB^*\to\bw^b\Bpd$ splits, so this section lifts to a section $g$ of $P\otimes\bw^bB^*\otimes B$, and the element is $\epsilon_b(\av(g))$.

\smallskip
\emph{The kernel contains $J_{n,b}$.} The ideal $J_n$ is generated by the elements
\begin{equation}\label{eq:gens}
\sum_ix_i^ry_i^s\quad(r+s>0),\qquad \sum_ix_i^ry_i^s\theta_i\quad(r,s\ge0)
\end{equation}
\cite{OZ20}. The first are zero on $Z_n$. The image of the second in $\Bpd$ is the functional $\beta\mapsto\Tr(x^ry^s\beta)$ on $\Bp$. At an ideal in $Z_n$ its value is $n$ times the value of $x^ry^s\beta$ at the origin, which is zero because $\Tr\beta=0$.

\smallskip
\emph{The kernel is contained in $J_{n,b}$.} Let $g$ be a section of $P\otimes\bw^bB^*\otimes B$, in the form of Lemma~\ref{lem:onepoint}, and let $h\in\C[X,Y][p]$. By \eqref{eq:gens},
\begin{equation}\label{eq:average}
\sum_ih(P_i)g(P_i)\equiv n\,h(0)\sum_SF_S(0)\,\theta_S,\qquad \sum_i\theta_i\wedge g(P_i)\equiv0\pmod{J_n},
\end{equation}
where $h(0),F_S(0)\in\C[X,Y]$ are the values at $p=0$. Two consequences follow. First, $\av(xg)$ and $\av(yg)$ lie in $J_n$. Second, if $\sum_ig(P_i)=0$, then $n\sum_SF_S(0)\theta_S\in J_n$ by \eqref{eq:average} for $h=1$, and therefore $\sum_ih(P_i)g(P_i)\in J_n$ for every $h$.

Let $f\in\C[X,Y]\otimes\bw^b\Theta$ with $\epsilon_b(f)=0$. Regard $f$ as a section of $P\otimes\bw^bB^*\otimes B$ that does not depend on $p$. Its image in $P\otimes\bw^b\Bpd\otimes B$ goes to zero in $H^0(Z_n,P\otimes\bw^b\Bpd)$. By \eqref{eq:presentation} it is $xg_1+yg_2+\mu(\gamma)$ with sections $g_1,g_2$ of $P\otimes\bw^b\Bpd\otimes B$ and $\gamma$ of $P\otimes\bw^b\Bpd\otimes B\otimes\Bp$, where $\mu$ multiplies the last two factors. Lift $g_1,g_2,\gamma$ along the split surjection $\bw^bB^*\to\bw^b\Bpd$, whose kernel is $\Tr\wedge\bw^{b-1}B^*$. Then
\[
f=xg_1+yg_2+\mu(\gamma)+\Tr\wedge g_3
\]
for a section $g_3$ of $P\otimes\bw^{b-1}B^*\otimes B$. Apply $\av$. The left side stays $f$. The terms $\av(xg_1)$, $\av(yg_2)$ and $\av(\Tr\wedge g_3)=\sum_i\theta_i\wedge\av(g_3)$ lie in $J_n$. It remains to show that $\av(\mu(\gamma))\in J_n$.

Write $\gamma(p,p')$ for the values of $\gamma$ at the points $p,p'\in\{P_1,\dots,P_n\}$ of the last two factors. Then $\sum_j\gamma(p,P_j)=0$ and $\mu(\gamma)(p)=\gamma(p,p)$. For fixed $p$ the function $\gamma(p,p')-\gamma(p,p)$ of $p'$ lies in $K$. By Proposition~\ref{prop:contraction} with $(j,k)=(n-b-1,1)$ there are $h_r\in\C[p]$ and sections $\omega_r$ of $P\otimes\bw^bB^*\otimes\bw^2B$ on $H_n$, that is, families $\omega_r(p,p')=-\omega_r(p',p)$, such that
\[
\gamma(p,p')-\gamma(p,p)-\sum_rh_r(p)\,\omega_r(p,p')
\]
is zero after restriction to $\bw^bK^*$. Since $\ev_p(1)=1$, one has $B^*|_{F_n}=\OO\,\ev_p\oplus(B/\OO)^*$. So this difference is $\ev_p\wedge g(p,p')$ for a section $g$ of $P\otimes\bw^{b-1}B^*\otimes B\otimes B$. Summation over $p'=P_1,\dots,P_n$ gives
\[
-n\,\gamma(p,p)=\sum_rh_r(p)\,g_r(p)+\ev_p\wedge\sum_jg(p,P_j),\qquad g_r(p)=\sum_j\omega_r(p,P_j).
\]
Now sum over $p=P_1,\dots,P_n$. Since $\sum_ig_r(P_i)=\sum_{i,j}\omega_r(P_i,P_j)=0$, the first term gives an element of $J_n$ by the second consequence of \eqref{eq:average}. The second term gives an element of $J_n$ by the second congruence in \eqref{eq:average}. Hence $\av(\mu(\gamma))\in J_n$ and $f\in J_{n,b}$.\qed

\subsection{Independent weights on all labels}\label{ss:independent}

Let $a=(a_1,\ldots,a_n)\in\C^n$ and $G_a=\{\sigma\in S_n:\sigma a=a\}$. In the polynomial superalgebra on $P_i=(x_i,y_i)$ and $\theta_i$ let $J(a)$ be generated by
\[
 \sum_i a_i h(P_i)\quad (h(0)=0),\qquad
 \sum_i a_i h(P_i)\theta_i\quad(h\in\C[x,y]).
\]
Write $R(a)$ for the quotient and $R_b(a)$ for its part of exterior degree $b$. Only the first set of generators needs weights when all $a_i$ are nonzero, since one may rescale $\theta_i$.

\begin{theorem}\label{thm:independent}
The algebra $R(a)$ is finite dimensional if and only if
\begin{equation}\label{eq:allweights}
        \sum_{i\in I}a_i\ne0\quad(\varnothing\ne I\subseteq[n]).
\end{equation}
On this open set it is a trigraded vector bundle. For every $0\le b<n$ its character in exterior degree $b$ is the restriction to $G_a$ of the character with Frobenius series $\Delta'_{e_{n-1-b}}e_n$. Higher exterior degrees vanish.

For arbitrary commuting and anticommuting alphabets impose the relations $\sum_i a_i h(P_i)=0$ for all positive-degree monomials in a single label, now including its odd coordinates. Under \eqref{eq:allweights} the entire Schur multiplicity space for each $\lambda$ with $\lambda_3\le1$ has the ordinary unweighted character restricted to $G_a$.
\end{theorem}

\begin{proof}
If a nonempty set has sum zero, its points may all move together, with the other points and the odd coordinates zero. Conversely interpolation separates each nonzero point in a solution of the even equations, so \eqref{eq:allweights} forces all points to be zero. The odd ideal is nilpotent.

Normalize the sum of the $a_i$ to one. Work on $X_n\times_{H_n} F_n$, with $p$ the last mark, and put $L=\sum a_i\ev_i$. Impose
\[
                    p=0,\qquad \ev_p=L\quad\text{on }B.
\]
The second equation uses $B/\OO$, of rank $n-1$. The equations have punctual support by the preceding interpolation, and every punctual ideal occurs. The ambient space is Cohen--Macaulay of dimension $2n$, being finite flat over $H_n$. Thus the $n+1$ equations form a regular sequence. Write $Y_a$ for their zero scheme and $K_L=\ker L$. Projection along the unit identifies $K_L$ with the pullback of $B/\OO$, so $\bw^b K_L^*$ is a pullback as well.

After tensoring the Koszul resolution by this bundle and pushing to $H_n$, all terms are acyclic by \eqref{eq:switch} and Theorem~\ref{thm:A}. Their characters as $G_a$-modules are independent of $a$. The complex of sections has cohomology only in degree zero. At equal weights the zero scheme is the base change of \eqref{eq:koszul} to $X_n$, giving Theorem~\ref{thm:super}. It remains to identify the quotient by the displayed generators for general $a$.

Send $\theta_i$ to $\ev_i|_{K_L}$. The relations hold scheme-theoretically because $L(h\beta)=h(p)\beta(p)$ on $Y_a$. For a section $g$ of Lemma~\ref{lem:onepoint} put $A(g)=\sum_i a_i g(P_i)$. On $Y_a$ this replaces the last mark by $p$. Since restriction from $B^*$ to $K_L^*$ splits, the degree-zero Koszul term and this averaging show surjectivity. The two congruences needed for injectivity are
\[
 A(hg)\equiv h(0)\sum_S F_S(0)\theta_S,\qquad
 \sum_i a_i\theta_i\wedge g(P_i)\equiv0\pmod{J(a)} .
\]
They follow at once by substituting the two kinds of rows in Lemma~\ref{lem:onepoint}. In particular $A(g)=0$ implies $A(hg)\in J(a)$.

A relation lifts by the first Koszul differential to
\[
 f=xg_1+yg_2+\mu(\gamma)+L\wedge g_3,\qquad
               \sum_j a_j\gamma(p,P_j)=0 ,
\]
where $x,y$ are the coordinates of $p$. Here the last tensor factor in $\gamma$ is $K_L$, because the map $\ev_p-L$ on the quotient by constants becomes multiplication on this complement. Averaging kills the first, second and fourth terms modulo $J(a)$. Apply Proposition~\ref{prop:contraction} to $\gamma(p,p')-\gamma(p,p)$ as in the proof above. Summing in $p'$ with weights $a_j$ gives
\[
 -\gamma(p,p)=\sum_r h_r(p)g_r(p)+\ev_p\wedge g'(p),
 \qquad g_r(p)=\sum_j a_j\omega_r(p,P_j).
\]
Antisymmetry gives $A(g_r)=\sum_{i,j}a_i a_j\omega_r(P_i,P_j)=0$. The two congruences now kill $A(\mu(\gamma))$. Since $A(f)=f$, the kernel is $J(a)$ in the stated degree. The odd linear equation eliminates one generator. Constant ranks of the presentation in each degree give local freeness, with finitely many degrees by the character formula.

Finally the quotient in varying alphabets is a polynomial functor, since the defining power sums are images of the positive symmetric powers under a weighted diagonal map. Over characteristic zero the multiplicity spaces are obtained by multilinearization and are independent of the alphabet. The Schur functions on $\C^{2|1}$ with $\lambda_3\le1$ are nonzero and linearly independent \cite{BR87}. Comparing the characters already proved recovers each such space.
\end{proof}

The condition on the weights also describes the local structure at the boundary. This uses all the equations, including nilpotents.
\begin{corollary}\label{cor:zeroblocks}
Suppose a solution has distinct nonzero support points with label sets $I_1,\ldots,I_d$ and remaining labels $I_0$ at zero. Near this solution, in completed local rings, the algebra is the product of independent systems in the following sense. Take the completed tensor product of $R(a|_{I_0})$ at zero and, for each $j>0$, the algebra
\[
       \C[[u_j,v_j]]\otimes\bw(\eta_j)\otimes
         \widehat{R(a|_{I_j\setminus\{i_j\}})}_0
                \qquad(i_j\in I_j).
\]
The empty system is $\C$. In particular if every moving block is minimal of sum zero and $I_0$ contains no nonempty zero sum, the transverse even length in exterior degree zero is
\[
                (|I_0|+1)^{|I_0|-1}\prod_{j=1}^d |I_j|^{|I_j|-2}.
\]
\end{corollary}
\begin{proof}
Choose a linear form separating the support points and zero. The products of its linear factors for different blocks are comaximal over the completed base. Include a factor at zero in the zero block even when it is empty. Chinese remaindering gives polynomial selectors, with coefficients in that base, which equal one on one block and zero on the others. Those selecting moving blocks vanish at zero. Thus the equations separate, and all monomials, including the constant, may be tested on each moving block. Each has sum zero. Subtract the even and odd coordinates of its chosen label from every coordinate there. Expanding in either direction removes the chosen label from all positive-degree equations and leaves its coordinates free. The length follows from the ordinary diagonal coinvariant dimension in each factor.
\end{proof}

\subsection{All associated primes with an exterior alphabet}\label{ss:assweights}

The decomposition at a support point also detects embedded components. We give the result for $d\ge1$ commuting alphabets and one exterior alphabet, using all weighted moments as in Theorem~\ref{thm:independent}. Depth and associated primes refer to the resulting finite module over the polynomial ring of the even coordinates. Discard labels of weight zero at first. Each such label contributes a free point and an exterior generator.

For a disjoint collection of nonempty zero-sum sets $I_1,\ldots,I_l$, let $L(I_1,\ldots,I_l)$ be the linear space where the labels of each set coincide and all remaining labels $I_0$ are at the origin. Allow the empty collection. We take the whole space in the discarded coordinates.

\begin{theorem}\label{thm:associated}
The associated primes of the weighted superspace quotient are precisely the ideals of
\[
 L(I_1,\ldots,I_l)
 \qquad\text{with}\qquad I_0=\varnothing
                  \quad\text{or}\quad \sum_{i\in I_0}a_i\ne0 .
\]
At a closed point with $l$ distinct nonzero locations among the retained labels, stationary set $I_0$ and $z$ discarded labels, the depth is
\[
 d\left(z+l+\mathbf1_{\{I_0\ne\varnothing,\ \sum_{i\in I_0}a_i=0\}}\right).
\]
For $d\ge2$, the following criterion holds both with the exterior alphabet and for the even quotient alone. The quotient is Cohen--Macaulay if and only if the retained weights have no nonempty zero sum or the full retained set is their only nonempty zero sum.
\end{theorem}

\begin{proof}
First take a nonempty list of $h$ nonzero weights with nonzero total. Quotient the odd span by $\sum a_i\theta_i=0$ and take the product $\omega$ of a basis of this $(h-1)$-dimensional space. It survives since setting all even coordinates to zero leaves the full exterior algebra of that space. Wedge the equation $\sum a_i x_i\theta_i=0$ in any even row with all complementary products. We obtain $(x_i-x_h)\omega=0$ for every $i<h$, by eliminating $\theta_h$. The linear even equation and the nonzero total then give $x_i\omega=0$ for every $i$. This is a socle vector, also when $h=1$. If the total is zero, subtract the last point including its odd coordinate. Translation in the moment equations splits off a free point and a free exterior generator, leaving the list with its last weight removed, now of nonzero total.

The proof of Corollary~\ref{cor:zeroblocks} works in $d$ dimensions using a separating linear form. Each moving block leaves, after translation, a list of total $-a_i\ne0$. The stationary block contributes a free point precisely in the additional case indicated. All residual factors of nonzero total have the socle vector just constructed. Their tensor product survives completion since it survives after the even variables are set to zero. The free even parameters are regular, and after quotienting by them this vector gives depth zero. This proves the formula, with the ground field in place of an empty residual product.

At the generic point of a displayed linear space the moving coordinates are parameters in the residue field. The same splitting shows that its prime is associated if and only if the stationary block contributes no free point. For completeness, there are no further primes. At a prime of the support group labels by equality of their even coordinates in its residue field, with zero coordinates forming the stationary block. Chinese remaindering is valid on a neighborhood where the separating differences are units. There the surviving relations after subtracting each moving point involve only relative and stationary coordinates. The given prime contains all those coordinates. Any additional equation on the free locations would give a nonzero polynomial in free variables in the prime, a non-zero-divisor. This excludes a proper subvariety of the corresponding linear space.

For the Cohen--Macaulay assertion, the two stated cases give a finite algebra or its product with a free point, by interpolation and translation. Conversely, the irreducible components are the maximal displayed spaces under inclusion. They correspond to disjoint minimal zero-sum blocks with a remainder containing no nonempty zero sum. If there is more than one component, localize at the generic point of an intersection of two distinct components of maximum intersection dimension. Every component through this point has codimension of intersection at least $d$ inside it, since coincidence and vanishing conditions occur in groups of $d$. The punctured local spectrum is disconnected. Depth at least two would make it connected, by the local cohomology sequence for the punctured spectrum. This rules out Cohen--Macaulayness for either module, since the even quotient is a direct summand of full dimension in the exterior case.

If there is a unique component and the two stated cases fail, there is at least one moving block and it is proper. Its weighted linear sum in one row vanishes in the localization at the generic point by separation, yet is nonzero in the ring because the only linear relation in that row uses every retained label. An element killed by a denominator outside the unique minimal prime forces an embedded associated prime. This also excludes Cohen--Macaulayness.
\end{proof}

For example at weights $(1,\ldots,1,-k)$ with $1\le k<n$ the superspace quotient has precisely the $\binom nk$ moving components and the embedded origin.

\subsection{Changing the moment of each order}\label{ss:orders}

Let \(V\) be the row space, with odd variables allowed. We can also deform the relations after eliminating one label. Write \(u_i\) for the vector at label \(i\), put \(P_0=\sum_{i=1}^n u_i\), and impose
\begin{equation}\label{eq:ordermoments}
           \sum_{i=1}^n h(u_i)=a_r h(P_0)
          \qquad(\deg h=r\ge2)
\end{equation}
for all homogeneous monomials of one label. Denote the quotient by \(A_n(a)\) and the ordinary unweighted diagonal coinvariants by \(R_n(V)\).

\begin{corollary}\label{cor:powerparameter}
Let \(a_r=c^{r-1}\). For \(c\notin\{0,1,1/2,\ldots,1/n\}\), every row \(\lambda\) with \(\lambda_3\le1\) in \(A_n(a)\) has the label character of \(\operatorname{Res}_{S_n}^{S_{n+1}}R_{n+1}(V)\) on that row. The family in two even alphabets, with or without an additional odd alphabet, is free over the indicated parameter ring. The two-even-alphabet dimension is \((n+2)^n\). In exterior degree \(b\le n\) the Frobenius series with the odd alphabet is
\[
                  e_{1,Z}^\perp\Delta'_{e_{n-b}}e_{n+1}(Z).
\]
\end{corollary}
\begin{proof}
Use weights \((1,\ldots,1,-1/c)\). The linear equations set \(u_{n+1}=cP_0\). Substitution gives \eqref{eq:ordermoments}, and \eqref{eq:allweights} holds precisely at the stated nonzero parameters. Apply Theorem~\ref{thm:independent}, branching and the two-alphabet dimension theorem \cite{Hai02}. The parameter ring is a localization of a principal ideal domain.
\end{proof}

The coefficients \(a_r\) can vary independently in a range that includes \(c=0\) and all the infinite-dimensional fibres. In fact the following result permits an arbitrary change to each moment by terms of positive \(P_0\)-degree, provided that the changes preserve the label action, row functor and grading.

\begin{theorem}\label{thm:orders}
Work over the polynomial ring in the $a_r$, or after any scalar extension or specialization over $\C$. In every row type through total degree $n$, filtering by powers of the ideal of the coordinates of $P_0$ gives
\[
       \operatorname{gr} A_n(a)\cong \Sym(V)\otimes R_n(V).
\]
The same conclusion holds for any homogeneous perturbation of the moments of order at least two by terms of positive $P_0$-degree preserving the row and label actions. The symmetric degree records the filtration. The multiplicity spaces are free with label character given by restriction from $n+1$. More generally, one can give the labels weights $w_i$ satisfying \eqref{eq:allweights}, replacing the left side of \eqref{eq:ordermoments} by $\sum_i w_i h(u_i)$ and $P_0$ by $\sum_i w_i u_i$. Then the same formula holds with weighted coinvariants on the right and with the character restricted to the stabilizer of the weights.
\end{theorem}

We include the deletion argument because it also determines the character on the right. For ordinary rows of alphabet $X$ put $\Omega[X]=\sum_{j\ge0}h_j[X]$.
\begin{lemma}\label{lem:weighteddelete}
For a finite set $A$ with weights having no nonempty zero sum let $K(A)$ be the Koszul complex on all positive weighted power sums over $S(A)=\Sym(V\otimes\C^A)$. Write $R(A)=H_0K(A)$. Count each exterior generator with the degree of its moment. Then
\[
                  H_jK(A)_d=0\qquad(j>0,\ d<|A|+j).
\]
In particular through degree $n$ the character of $R([n])$ is the restriction of Bergeron's formula \cite[Section~4, (33)]{B13}
\[
                    h_n[Z\Omega[X]]/h_n[\Omega[X]] .
\]
\end{lemma}
\begin{proof}
First prove by induction through degree $d$ that positive homology vanishes in degrees $e\le d$ on at least $e$ labels. Degree zero is immediate. Assume this up to $d$.

\emph{Separating columns.} For disjoint $A,B$ with inherited weights, choose graded lifts of $R(A)$ to $S(A)$. Through degree $\min(d,|A|)$ multiplication identifies
\[
             S(B)\otimes R(A)\ \xrightarrow{\ \sim\ }\ R(A\sqcup B).
\]
Indeed filter the moment complex by the ideal of the columns of $B$, with exterior generators in filtration zero. The first differential uses only $A$, and its homology in this range is concentrated in degree zero. The lifts give the identity on the associated graded and respect multiplication in the $B$ columns.

This yields the stronger vanishing in the lemma for $e\le d$. Add $j$ fresh labels $B$, choosing their weights to preserve the nonzero sums. Take the double Koszul complex on all moments and the coordinates of $B$. Taking coordinate homology first recovers $K(A)$. For $|A|+j>e$ the other order leaves the coordinate complex on $R(A\sqcup B)$. At homological index $j$ the largest coefficient degree in the three relevant terms is $e-j+1\le |A|$. The preceding description turns them into the corresponding terms of the coordinate complex on the polynomial algebra $S(B)$ tensored with $R(A)$. This proves the vanishing.

\emph{Deletion.} In degree $e\le d$ on $N\ge e+2$ labels the maps setting a single column to zero on $R([N])$ are jointly injective. To see this, sum the complexes $K([N]\setminus I)_e$ over omitted sets $I$ of size $r$, using the alternating deletion differential increasing $r$. Taking deletion cohomology first gives zero, since each monomial with its fixed exterior symbol gives the augmented simplex on the unused labels, of which there is at least one. In the other order use total degree $r-j$, with $j$ the moment homological degree. The joint kernel occupies $(0,0)$ on the second page. No differential enters it, and every higher target $(j+1,j)$, $j\ge1$, vanishes already on the first page by $N-j-1+j>e$. This proves injectivity.

\emph{One new row.} For $N\ge d+1$ the map in degree $d$
\[
 \Sym(V)\otimes R([N])\longrightarrow R([N])^{\oplus N},
              \qquad f\otimes g\longmapsto(w_i f(u_i)g)_i
\]
is injective. For an element $\sum_\alpha v^\alpha g_\alpha$ of its kernel, summing all evaluations gives $(\sum_iw_i)g_0=0$. Take the least surviving $s=|\alpha|>0$. Since each $w_i\ne0$, the part of degree $s$ in the $i$th column filtration gives $g_\alpha|_{u_i=0}=0$ for every $|\alpha|=s$, by separating this column. Deletion applies in degree $d-s$ and gives a contradiction.

In degree $d+1$ take the part linear in a fresh row $z$. It contains either a coefficient $z_i$ or one exterior generator for $\sum_i w_i z_i f(u_i)$. Taking homology first on the old moments leaves precisely the injective map above. Every nonempty Schur functor has a part linear in a new row in sufficiently many variables by branching. The complexes are polynomial functors, so this proves the induction in all row dimensions.

Finally the Euler character through degree $n$ divides the character of the polynomial ring by that of the polynomial algebra on formal moments. The former is $h_n[Z\Omega[X]]$ before restriction. The latter has character $h_n[\Omega[X]]$ through degree $n$, since a multiset of positive monomials of this total degree has at most $n$ members and can be padded by units. This proves the formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orders}]
Set $v_i=u_i-P_0/\sum_j w_j$. Give the exterior generators their internal degrees and filtration zero. On the associated graded of the moment complex of orders at least two only the moments of $v_i$ remain, with $\sum_iw_i v_i=0$. This is the ordinary weighted complex after resolving its independent linear equations, tensored with $\Sym(V)$ on $P_0$. By Lemma~\ref{lem:weighteddelete} the homology through degree $n$ lies in degree zero. The filtration is finite there and the graded pieces are free over the parameter ring, proving the assertion including base change. Signed multilinearization gives the same conclusion for superspaces. At unit weights and $a_r=(-1)^{r-1}$ elimination of the last point gives restriction from $n+1$. The lemma identifies the character at all the other weights and parameters.
\end{proof}

For instance, take one even alphabet of weight \(q\) and two odd alphabets of weights \(u,v\). By \cite[Theorem 11.8]{Erc26} the Frobenius series of \eqref{eq:ordermoments} through total degree \(n\) is the truncation of
\[
 \frac{(1+u)(1+v)}{1-q}
 \sum_{i+j<n}u^iv^j
       \left.\Theta_{e_i}\Theta_{e_j}\nabla e_{n-i-j}\right|_{t=0}.
\]
The two free odd total coordinates account for the numerator even when all the \(a_r\) vanish.

\section{Proofs of the superspace theorems}\label{sec:proofs}

\subsection{Theorems \ref{thm:D}, \ref{thm:E} and \ref{thm:F}(i)}
By Theorem~\ref{thm:super}, $\epsilon_b$ induces isomorphisms of bigraded $S_n$-modules
\begin{equation}\label{eq:identify}
R_{n,b}\cong H^0(Z_n,P\otimes\bw^b\Bpd)\qquad(0\le b\le n-1)
\end{equation}
with Frobenius series $\Delta'_{e_{n-1-b}}e_n$. For $b\ge n$ one has $R_{n,b}=0$ because $\sum_i\theta_i\in J_n$. This is Theorem~\ref{thm:D}.

The image of $\epsilon_b$ is all of $H^0(Z_n,P\otimes\bw^b\Bpd)$. By \eqref{eq:imeps} its Frobenius series is the left side of Theorem~\ref{thm:E} for $a=n-1-b$, which proves Theorem~\ref{thm:E}.

Lemma~\ref{lem:chart} and Theorem~\ref{thm:super}\ref{super-b} give $\ker\tau_n=J_n$. By Proposition~\ref{prop:supermodule}, $\cP_n=(\ker\tau_n)^\perp=J_n^\perp=\cH_n$, and $\cP_n$ is spanned by the polynomials in Theorem~\ref{thm:F}(i).\qed

\subsection{Theorem~\ref{thm:F}(ii)}
For a finite-dimensional superspace $W$ let $J_n(W)\subset\Sym(W\otimes\C^n)$ be the ideal generated by the $S_n$-invariants without constant term. The quotient $R_n(W)=\Sym(W\otimes\C^n)/J_n(W)$ is a quotient of functors, so as in Lemma~\ref{lem:functor}
\[
R_n(W)=\bigoplus_\lambda\SF_\lambda W\otimes C'_\lambda
\]
with $S_n$-modules $C'_\lambda$ independent of $W$; compare \cite{Len26}. For a vector space $V$ one has $\cH_n(V)=J_n(V^*)^\perp$, hence $\cH_n(V)=\bigoplus_\lambda\SF_\lambda V\otimes C_\lambda$ with $C_\lambda\cong C'_\lambda$. The map $\sigma_W$ kills $J_n(W)$, because the $S_n$-invariants of positive degree in $C_n$ are zero. It induces surjections $C'_\lambda\to Q_\lambda$. For $W=\C^{2|1}$ the kernel of $\sigma_W$ is $\ker\tau_n=J_n=J_n(W)$ by Lemma~\ref{lem:normal}. So $C'_\lambda\to Q_\lambda$ is an isomorphism whenever $\SF_\lambda(\C^{2|1})\ne0$, that is, whenever $\lambda_3\le1$ \cite{BR87}. By Proposition~\ref{prop:several}, the intersection of $\cE_n$ with $\Sym(V\otimes\C^n)$ is contained in $\cH_n(V)$ and has multiplicity spaces $M_\lambda\cong Q_\lambda$. For $\lambda_3\le1$ the two $\SF_\lambda V$-isotypic components have the same finite multiplicities and are equal. The displayed identity in Theorem~\ref{thm:F}(ii) is the decomposition of $R_n(\C^{2|1})=R_n$ together with \eqref{eq:superschur} and Theorem~\ref{thm:D}.\qed

\subsection{Multiplicities}\label{ss:mult}
The super Schur functions in Theorem~\ref{thm:F}(ii) factor \cite{BR87}:
\begin{equation}\label{eq:factor}
\begin{aligned}
s_{(a)}(q,t\,|\,u)&=h_a(q,t)+u\,h_{a-1}(q,t),\\
s_{(a,b,1^c)}(q,t\,|\,u)&=(q+u)(t+u)\,u^c\,s_{(a-1,b-1)}(q,t)\qquad(b\ge1).
\end{aligned}
\end{equation}
Put $\Phi_n(u)=\sum_bu^b\Delta'_{e_{n-1-b}}e_n$. The substitution $u=-q$ removes all partitions with more than one part and gives
\[
\Phi_n(-q)=\sum_{a\ge0}t^a\,\Fr_{C_{(a)}} ,
\]
the graded Frobenius series of the coinvariants $C_n$ in one alphabet of degree $t$. For the other partitions this leaves
\begin{equation}\label{eq:extract}
\frac{\Phi_n(u)-\sum_as_{(a)}(q,t\,|\,u)\,\Fr_{C_{(a)}}}{(q+u)(t+u)}=\sum_{a\ge b\ge1,\ c\ge0}u^c\,s_{(a-1,b-1)}(q,t)\,\Fr_{C_{(a,b,1^c)}} .
\end{equation}
These formulas compute $C_\lambda$ for all $\lambda$ with $\lambda_3\le1$ from the functions $\Delta'_{e_a}e_n$. For $n\le6$ they give all nonzero $C_\lambda$, by Theorem~\ref{thm:H}(ii).

\subsection{Corollary~\ref{cor:dim}}\label{ss:dim}
Since $e_k[B_\mu]=e_k[B_\mu-1]+e_{k-1}[B_\mu-1]$, one has $\Delta_{e_k}=\Delta'_{e_k}+\Delta'_{e_{k-1}}$, and $\Delta'_{e_n}e_n=0$. Therefore
\begin{equation}\label{eq:twodeltas}
\sum_{k=0}^nu^{n-k}\,\Delta_{e_k}e_n=(1+u)\sum_{b=0}^{n-1}u^b\,\Delta'_{e_{n-1-b}}e_n .
\end{equation}
By Theorem~\ref{thm:B}(ii) the scalar product of $\Delta_{e_k}e_n$ with $h_1^n$ at $q=t=1$ is $\binom nk(k+1)^{n-1}=\frac1{n+1}\binom{n+1}{k+1}(k+1)^n$. With Theorem~\ref{thm:D} this gives
\[
(1+u)\sum_bu^b\dim R_{n,b}=\frac1{n+1}\sum_{k=1}^{n+1}\binom{n+1}kk^n\,u^{n+1-k}.
\]
The value at $u=1$ gives the total dimension.\qed

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$n$&$b=0$&$1$&$2$&$3$&$4$&$5$&$\dim R_n$\\
\midrule
$1$&1&&&&&&1\\
$2$&3&1&&&&&4\\
$3$&16&11&1&&&&28\\
$4$&125&131&31&1&&&288\\
$5$&1296&1829&731&79&1&&3936\\
$6$&16807&29849&17026&3454&191&1&67328\\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{The dimensions of $R_{n,b}$. For $2\le n\le6$ the trigraded Hilbert series of $\C[X,Y,\Theta]/J_n$ was also computed from a Gr\"obner basis over $\mathbb F_{32003}$; it agrees with Theorem~\ref{thm:D} in every degree.}
\label{tab:dims}
\end{table}

\section{Higher diagonal coinvariants}\label{sec:higher}

\subsection{Powers of the alternating ideal}\label{ss:powers}
For a finite-dimensional superspace $W$ let $\cA_W\subset\Sym(W\otimes\C^n)$ be the ideal generated by the alternating elements, that is, by all $g$ with $wg=\sgn(w)g$ for $w\in S_n$, and put
\[
R_n^{(m)}(W)=\sgn^{\otimes(m-1)}\otimes\cA_W^{\,m-1}/J_n(W)\cA_W^{\,m-1}\qquad(m\ge1).
\]
For $m=1$ this is $R_n(W)$. The ideals and their products are natural in $W$. As in Lemma~\ref{lem:functor}, $R_n^{(m)}(W)=\bigoplus_\lambda\SF_\lambda W\otimes C^{(m)}_\lambda$ with $S_n$-modules $C^{(m)}_\lambda$ that do not depend on $W$, and $\cE^{(m)}_n=\sum_\lambda s_\lambda\otimes\Fr_{C^{(m)}_\lambda}$.

Let $\C^{2|j}$ have even basis vectors of weights $q,t$ and odd basis vectors of weights $u_1,\dots,u_j$. Then
\[
\Sym(\C^{2|j}\otimes\C^n)=\C[X,Y,\Theta^{(1)},\dots,\Theta^{(j)}],\qquad \Theta^{(i)}=(\theta^{(i)}_1,\dots,\theta^{(i)}_n),
\]
with $j$ anticommuting alphabets. A subscript $\mathbf b=(b_1,\dots,b_j)$ denotes the component of degree $b_i$ in $\Theta^{(i)}$ for every $i$. Iterating \eqref{eq:superschur} gives
\begin{equation}\label{eq:superj}
\operatorname{ch}\SF_\lambda(\C^{2|j})=\sum_{\mathbf b}u^{\mathbf b}\,(e_{b_1}^\perp\cdots e_{b_j}^\perp s_\lambda)(q,t)=:s_\lambda(q,t\,|\,u_1,\dots,u_j).
\end{equation}
So the Frobenius series of $R_n^{(m)}(\C^{2|j})_{\mathbf b}$ is $\bigl((e_{b_1}^\perp\cdots e_{b_j}^\perp\otimes\Id)\cE^{(m)}_n\bigr)(q,t;Z)$.

\begin{lemma}\label{lem:powers}
Let $r\ge0$ and $W=\C^{2|j}$. Let $\Gamma_{r,\mathbf b}$ be the space of all $g\in\Sym(W\otimes\C^n)_{\mathbf b}$ with the following property for all $a\ne c$. In the expansion of $g$ in products of the $\theta^{(i)}_a\pm\theta^{(i)}_c$ and the $\theta^{(i)}_k$ with $k\ne a,c$, the coefficient of a product with $s$ factors $\theta^{(i)}_a-\theta^{(i)}_c$ lies in $I_{ac}^{\,r-s}$ whenever $s<r$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{pow-a} $\Gamma_{r,\mathbf b}\cong\sgn^{\otimes r}\otimes H^0\bigl(H_n,P\otimes\OO(r)\otimes\bigotimes_i\bw^{b_i}B^*\bigr)$, with $\theta^{(i)}_k=\ev_k$ in the $i$-th exterior power.
\item\label{pow-b} $(\cA_W^{\,r})_{\mathbf b}\subseteq\Gamma_{r,\mathbf b}$, and equality holds if $r\ge j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \ref{H2}, $\rho^*\OO(r)=(J\OO_{X_n})^r\otimes\sgn^{\otimes r}$, and $(J\OO_{X_n})^r|_{U_{ac}}=\OO(-rD_{ac})$. The proof of Lemma~\ref{lem:sections}\ref{sec-b} applies with $\OO(-rD_{ac})$ in place of $\OO$.

(b) By (a), $\Gamma_{r,\mathbf b}\,\Gamma_{r',\mathbf b'}\subseteq\Gamma_{r+r',\mathbf b+\mathbf b'}$, and $\Gamma_{0,\mathbf b}$ is the whole component. Let $g$ be alternating of degree $\mathbf b$, and let $h$ be the coefficient of a product with $s=0$. The transposition of $a$ and $c$ fixes this product and changes the sign of $g$. So $h$ changes its sign when $P_a$ and $P_c$ are exchanged, and $h\in I_{ac}$. Hence $g\in\Gamma_{1,\mathbf b}$, and the inclusion follows.

Let $r\ge j$. Since $\bw^{b}B^*\otimes\OO(1)\cong\bw^{n-b}B$,
\begin{equation}\label{eq:unwind}
P\otimes\OO(r)\otimes\bigotimes_{i=1}^j\bw^{b_i}B^*\ \cong\ P\otimes\bigl(\bw^nB\bigr)^{\otimes(r-j)}\otimes\bigotimes_{i=1}^j\bw^{n-b_i}B .
\end{equation}
This is a direct summand of $P\otimes B^{\otimes l}$ for some $l$. By \ref{H4} its sections are spanned over $\C[X,Y]$ by tensor products of $r$ sections of the form $\beta_1\wedge\dots\wedge\beta_p$, $\beta_k\in\C[x,y]$. For $p=n$ such a section is the alternating polynomial $\det(\beta_k(P_i))$. For $p=n-b_i$ it is the form $\eta\mapsto\beta_1\wedge\dots\wedge\beta_p\wedge\eta$ on $\bw^{b_i}B$, which is
\[
\sum_{|T|=b_i}\pm\det\bigl(\beta_k(P_a)\bigr)_{k\le p,\ a\notin T}\;\theta^{(i)}_T .
\]
Up to a scalar this is the alternating sum of the $S_n$-translates of $\beta_1(P_1)\cdots\beta_p(P_p)\,\theta^{(i)}_{p+1}\cdots\theta^{(i)}_n$. So the sections are $\C[X,Y]$-linear combinations of products of $r$ alternating elements.
\end{proof}

\subsection{The last exterior factor}\label{ss:last}
At $j=m$ the determinant twists in \eqref{eq:unwind} leave one copy of $\OO(-1)$. Theorem~\ref{thm:detgen} deals with that twist. We keep extra marked points in the calculation, since two of them will give the relations on the zero fibre.

Write $S=\Sym(\C^{2|m}\otimes\C^n)$, $\cA=\cA_{\C^{2|m}}$, $J=J_n(\C^{2|m})$, and
\[
 L_{\mathbf b}=P\otimes\OO(m-1)\otimes\bigotimes_{a=1}^m\bw^{b_a}B^* .
\]
Let $z_i=(x_i,y_i,\theta_i^{(1)},\ldots,\theta_i^{(m)})$. At a marked point $p=P_i$ we write $z(p)=z_i$. A function of one such argument is a polynomial in two even and $m$ odd variables with scalar coefficients.

\begin{lemma}\label{lem:block}
In the coordinates of Lemma~\ref{lem:powers}, the values of every global section of $L_{\mathbf b}\otimes B^{\otimes d}$ at $p_1,\ldots,p_d$ are sums of
\begin{equation}\label{eq:marked}
  a\,h_1(z(p_1))\cdots h_d(z(p_d)),\qquad a\in\cA^{m-1}.
\end{equation}
The same expressions work at all tuples of indices, including repetitions. In particular $(\cA^{m-1})_{\mathbf b}=\Gamma_{m-1,\mathbf b}$.
\end{lemma}

\begin{proof}
The value of $\bw^b B^*$ is a form. To write its coefficients as polynomials we use the complementary minors in $\bw^{n-b}B$, with the volume form in the order $1,\ldots,n$. In detail, put $d_a=n-b_a$. Then
\[
 L_{\mathbf b}\cong\sgn\otimes P^*\otimes\bigotimes_{a=1}^m\bw^{d_a}B .
\]
Apply Theorem~\ref{thm:detgen} to the $m$ blocks of $d_a$ slots and the $d$ further slots, and alternate within the blocks. A polynomial multiplier splits into sums of products of polynomials in the individual points, with coefficients in $\C[X,Y]$. We describe the result for one generator $D_{I,T}$ with these multipliers.

Say that a slot is selected if it belongs to $T$. Let $r_a$ be the number selected in block $a$ and $h$ the number selected among the extra slots. Then $|I|=\sum_a r_a+h$. For each block we may take the multipliers at its selected slots to be the same polynomial $F_a$. In fact exchanging two of these slots changes the signs of both the generator and the exterior projection. The projected expression is symmetric multilinear in their multipliers, so polarization proves the assertion. For an empty selection $F_a$ is arbitrary.

Form an $n$ by $(n-r_a)$ matrix $U_a$ with columns the evaluations of the unselected multipliers in block $a$, followed by $b_a$ copies of $(\theta_i^{(a)})_i$. In the next determinant products are taken in column order. The first $|I|$ columns are even. For $D_a=\operatorname{diag}(F_a(P_i))$ write $D_a|_I$ for its columns in $I$. The $h$ rows of $E$ are the coordinate rows $\eps_{i_v}^*$ of the selected extra points $p_v=P_{i_v}$. Up to a fixed nonzero scalar and the multipliers at the extra points, the desired expression is
\begin{equation}\label{eq:block}
 \det\begin{pmatrix}
 D_1|_I&U_1&0&\cdots&0\\
 D_2|_I&0&U_2&\cdots&0\\
 \vdots&\vdots&&\ddots&\vdots\\
 D_m|_I&0&0&\cdots&U_m\\
 E|_I&0&0&\cdots&0
 \end{pmatrix}.
\end{equation}
Indeed expansion in the first columns assigns each label of $I$ once, with the permutation sign of $D_{I,T}$. In each block the assigned labels occupy the selected slots. The other columns give the complementary minor, with the last $b_a$ columns producing $b_a!$ times its exterior monomial. Permuting assignments within a block contributes the same summand $r_a!$ times. This verifies the formula, including signs up to the fixed choice of orders.

Replace $F_1$ by $1+vF_1$ over $\C[[v]]$ and take the coefficient of $v^{r_1}$ at the end. Thus $D_1$ is invertible. Subtract $D_aD_1^{-1}$ times the first block of rows from block $a>1$, and $ED_1^{-1}$ times the same rows from the bottom block. These are even row operations. Expanding in the first columns now removes the rows $I$ of the first block and contributes the factor $\prod_{i\in I}(1+vF_1(P_i))$. In the remaining matrix, block $a>1$ has entries
\[
 \bigl(-D_aD_1^{-1}U_1,\;0,\ldots,U_a,\ldots,0\bigr),
 \qquad\text{and the bottom rows start with }-ED_1^{-1}U_1.
\]
Each of the $m-1$ full blocks consists of the values of the same list of functions at $z_1,\ldots,z_n$. Every maximal minor of such a block is alternating. Each bottom row depends only on its own marked point. Expanding by row blocks thus gives \eqref{eq:marked}, since the remaining rows of the first block contribute scalar-ring coefficients in $S$. For odd columns the extra sign in a block expansion is the sign of the reordering of the odd columns, fixed by the column subsets. Every coefficient of the formal series uses only finite sums. This argument also covers $m=1$ and $I=\varnothing$. For $d=0$ the other inclusion is Lemma~\ref{lem:powers}.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.36cm,y=-.32cm,font=\footnotesize]
\def\grid#1#2#3#4#5{\fill[#5] (#1,#2) rectangle (#3,#4);}
\foreach \dx in {0,24}{
\begin{scope}[xshift=\dx*.36cm]
\foreach \a in {0,4,8}{
\draw[black!20] (0,\a) rectangle (13,\a+4);}
\draw[black!20] (0,12) rectangle (13,13);
\foreach \a/\b/\c/\d in {4/0/7/4,7/4/10/8,10/8/13/12}{
\grid{\a}{\b}{\c}{\d}{paleblue}
\draw[accblue] (\a,\b) rectangle (\c,\d);}
\foreach \i/\j in {5.5/1,8.5/2,11.5/3}{\node[accblue] at (\i,4*\j-2) {$U_{\j}$};}
\end{scope}}
\foreach \a in {0,4,8}{\foreach \i in {0,...,3}{\fill[accamber] (\i+.1,\a+\i+.1) rectangle ++(.8,.8);}}
\fill[accamber] (2.1,12.1) rectangle ++(.8,.8);
\foreach \i in {0,...,3}{\fill[accamber] (24+\i+.1,\i+.1) rectangle ++(.8,.8);}
\fill[paleamber] (28,4) rectangle (31,13);
\draw[accamber] (28,4) rectangle (31,13);
\foreach \i/\lab in {6/2,10/3}{\node[accamber] at (29.5,\i) {$V_{\lab}$};}
\draw[accamber] (28,12)--(31,12);
\node[accamber] at (29.5,12.5) {$v$};
\draw[-{Latex[length=2mm]},thick,accblue] (14.2,6.5)--(22.8,6.5);
\node[above] at (18.5,6.5) {eliminate};
\node[below] at (18.5,6.5) {first columns};
\draw[accblue,line width=.7pt] (27.8,4.1) rectangle (37.2,7.9);
\draw[accblue,line width=.7pt] (27.8,8.1) rectangle (37.2,11.9);
\node[below] at (6.5,13.5) {three blocks and a marked point};
\node[below] at (30.5,13.5) {two alternants and one value};
\end{tikzpicture}
\caption{In \eqref{eq:block} take $m=3$, $n=4$, $I=[4]$, $r_1=r_2=r_3=1$ and $p=P_3$. The boxes on the right enclose the two full row blocks. Here $V_a=-D_aD_1^{-1}U_1$ and $v$ is the third row of $-D_1^{-1}U_1$. The marked row can be averaged independently of the two alternating minors.}
\label{fig:block}
\end{figure}

\subsection{Coinvariants with marked points}\label{ss:polygraphs}

Fix $m\ge1$ and $l\ge0$. A mark takes the value of one of the $n$ points, including its odd coordinates. Let $z'_1,\ldots,z'_l$ be $l$ more copies of $z=(x,y,\theta^{(1)},\ldots,\theta^{(m)})$. Let $G_{n,l}$ be the image of the polynomial superalgebra in the old and new variables under
\[
                   f\longmapsto
        \bigl(f(z_1,\ldots,z_n,z_{\sigma(1)},\ldots,z_{\sigma(l)})\bigr)_
                       {\sigma:[l]\to[n]} .
\]
Equivalently, divide by the intersection of the graph ideals $(z'_j-z_{\sigma(j)}:j\le l)$. The generators of each such ideal include the odd differences. Put $M=\cA^{m-1}G_{n,l}$, where the alternating ideal uses only the first $n$ labels. Thus Lemma~\ref{lem:block} identifies $M_{\mathbf b}$, up to the sign twist of Lemma~\ref{lem:powers}, with the sections of $L_{\mathbf b}\otimes B^{\otimes l}$. Indeed each expression in \eqref{eq:marked} is a section since evaluating a marked point on $B$ is a regular functional on the universal family.

For weights $a_i,c_j\in\C$ let $J(a,c)$ in $G_{n,l}$ be generated by
\[
          \sum_{i=1}^n a_i h(z_i)+\sum_{j=1}^l c_j h(z'_j),
                \qquad h(0)=0.
\]
Define
\[
         Q_{n,l}^{(m)}(a,c)=
         \sgn_n^{\otimes(m-1)}\otimes\bigl(M/J(a,c)M\bigr) .
\]
In exterior multidegree $\mathbf b$ write
$D_{\mathbf b}=\prod_{u=1}^m\Delta'_{e_{n-1-b_u}}$,
using zero for a negative elementary index.

\begin{theorem}\label{thm:graphs}
The whole quotient is finite dimensional if and only if
\begin{equation}\label{eq:graphweights}
 \sum_i a_i+\sum_j c_j\ne0,\qquad
 \sum_{i\in I}a_i+\sum_{j\in J_0}c_j\ne0
 \quad(\varnothing\ne I\subsetneq[n],\ J_0\subseteq[l]).
\end{equation}
There it forms a multigraded vector bundle. In degree $\mathbf b$ the character on the stabilizer of $(a,c)$ in $S_n\times S_l$ is the restriction of
\begin{equation}\label{eq:graphchar}
            \sum_{\lambda\vdash l}s_\lambda[W]\,
                            \Delta_{s_\lambda}D_{\mathbf b}e_n[Z],
\end{equation}
where $W$ records the marks. If some marks have weight zero, one may require positive degree in each of a specified set of these marks, taking the image of the product of their variable ideals times $M$. For the corresponding block of marks the operator in \eqref{eq:graphchar} is then primed. More precisely, for blocks of sizes $u,v$ with the last $v$ so specified, the coefficient of $s_\lambda[W_1]s_\mu[W_2]$ before restriction is
$\Delta_{s_\lambda}\Delta'_{s_\mu}D_{\mathbf b}e_n$.
\end{theorem}

\begin{proof}
The reduced support of $M$ is the entire union of graphs. On each graph a power of an ordinary Vandermonde belongs to $M$ and is nonzero on a dense open set. Thus Nakayama's lemma detects the support of the quotient by intersecting the graphs with the moment equations. Interpolation separates the distinct nonzero points. If the total weight vanishes, all points may move together. If a proper block in \eqref{eq:graphweights} has weight zero, put the labels in $I$ at a freely varying point and the other labels at zero. Assign the marks in $J_0$ to the first block and all others to the second. Conversely these are all possible obstructions, proving the criterion.

Normalize the total to one. Add one more mark $p$ on
$X_n\times_{H_n} F_n^{(l+1)}$, denoting the previous marks by $p_j$. Define $Y$ there by
\begin{equation}\label{eq:pointmoment}
        p=0,\qquad \ev_p=\mathcal L,\qquad
        \mathcal L=\sum_i a_i\ev_{P_i}+\sum_j c_j\ev_{p_j}.
\end{equation}
The last equation is on $B/\OO$. Interpolation shows that the underlying space is the punctual fibre. Since the ambient scheme is finite flat over $H_n$, these $n+1$ equations of codimension $n+1$ form a regular sequence. On the ambient scheme put $K=\ker\ev_p$. This ideal is isomorphic to $B/\OO$ by projection along the unit. Use on $Y$ the bundle
\[
           T=\OO(m-1)\otimes\bigotimes_{u=1}^m\bw^{b_u}K^* .
\]
After pushforward the terms of its Koszul resolution are acyclic by Theorem~\ref{thm:A}. Indeed the ordered cover gives $P$, and complementary exterior powers change $P\otimes T$ into $\sgn\otimes P^*\otimes\bigotimes_u\bw^{n-1-b_u}\Bp$. The other factors are tensor powers of $B$ and exterior powers of $B/\OO$, with the two coordinate shifts. This also explains the zero convention if $b_u\ge n$.

We identify the cokernel on sections. Send a polynomial family in $M_{\mathbf b}$ to the section obtained by restricting every exterior factor to $K$. For any positive monomial $h$ the weighted sum vanishes there. To see this, evaluate the odd factors against elements of $K$. Equation \eqref{eq:pointmoment} evaluates the resulting product at $p$, where the even coordinates vanish and every element of $K$ vanishes. This argument works over the scheme, including its nilpotents.

For the inverse, lift the exterior factors along $B^*\to K^*$, which splits along the unit. A section of the term of degree zero now has the form $v(p)$ in Lemma~\ref{lem:block}, with $l$ marks retained throughout. Send it to the class of
\[
         A_p v=\sum_i a_i v(P_i)+\sum_j c_j v(p_j).
\]
For $v(p)=h(z(p))w$ with $w\in M$ the result is $h(0)w$ modulo $J(a,c)M$. This kills changes of lift since each has a factor $\ev_p$ in some exterior block, and Lemma~\ref{lem:block} applies also in the lower degrees. It kills the two coordinate differentials as well. For the remaining differential lift the $B/\OO$ input to $B$ and denote its mark by $p'$. The projection to $B/\OO$ discards a constant, which cancels in the difference. Before averaging the image is
\[
                v(p,p)-A_{p'}v(p,p').
\]
By \eqref{eq:marked} we may take $v(p,p')=h(z(p))h'(z(p'))w$. Averaging gives zero because $(hh')(0)=h(0)h'(0)$. Conversely, modulo the differential and restriction to $K$ every factor $h(z(p))$ reduces to its constant term. Thus sections independent of $p$ span and the two maps are inverse, with the sign twist specified above.

The character of the resolution is independent of the weights on their stabilizer. At $a_i=1/n$, $c_j=0$ we have Haiman's resolution \eqref{eq:koszul} with $l$ free tautological factors. Theorem~\ref{thm:zerodelta} and Schur--Weyl duality give \eqref{eq:graphchar}. Each graded piece of the polynomial presentation now has constant rank, and only finitely many survive.

Finally a mark of weight zero leaves a free factor $B$ on $Y$. It splits as $\OO\oplus K$ by evaluation at $p$. Each positive monomial at this mark lies in the $K$ summand after restriction. Conversely projection onto this summand discards the constant and retains every positive monomial in the spanning expressions \eqref{eq:marked}. Repeating on the specified marks gives the asserted image, with $B$ replaced by $K\cong\Bp$ there. This gives the primed factors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:restriction}]
Use one exterior alphabet, of degree $b=n-1-i$. Take $n+d$ ordered points of weight one, and two sets of marks of weight zero of sizes $|\lambda|$ and $|\mu|$. Require positive degree at each mark of the second set. Now regard the last $d$ ordered points as marks of weight one on the first $n$.

This operation gives a surjection of the two polynomial quotients. Indeed every assignment in the target is an assignment in the source followed by the indicated identifications. For the old marks one may choose their images among the first $n$ already in the source. Thus the intersection of graph ideals can only increase. The weighted sums are the same polynomials on the two sides, and every product with positive factors in the specified old marks lifts to such a product. Here $m=1$, so no alternating factor is needed in either lift. Both weight systems satisfy \eqref{eq:graphweights}.

Take the $\lambda$- and $\mu$-multiplicity spaces on the old marks and the $\rho$-multiplicity space on the $d$ labels. These operations preserve the surjection. By Theorem~\ref{thm:graphs} the source has the first character in \eqref{eq:restrictionDelta}, since $n+d-1-b=i+d$. The target has the second. The map commutes with $\GL_2$ acting on the even rows. Its kernel proves the asserted Schur positivity. Products follow by the Littlewood--Richardson rule separately in the two alphabets of eigenvalues.
\end{proof}

For example, with $n=2$, $d=1$, $i=0$ and $F=1$ we get
\[
 s_1^\perp\Delta'_{e_1}e_3-\Delta_{e_1}e_2
         =(q+t)s_2[Z]+(q+t+q^2+qt+t^2)s_{11}[Z].
\]
The quotient also explains why all Schur indices occur in one exterior alphabet. The index is carried by the marks, so its width puts no condition on the exterior degree.

\begin{proposition}\label{prop:boundary}
For $m\ge1$ and $0\le b_a\le n$, restriction to the zero fibre and to $\Bp$ gives an isomorphism
\[
 \sgn^{\otimes(m-1)}\otimes(\cA^{m-1}/J\cA^{m-1})_{\mathbf b}
 \ \longrightarrow\
 H^0\Bigl(Z_n,P\otimes\OO(m-1)\otimes\bigotimes_a\bw^{b_a}\Bpd\Bigr).
\]
\end{proposition}

\begin{proof}
Take $l=0$ and $a_i=1/n$ in Theorem~\ref{thm:graphs}. The positive power sums generate the invariant ideal by expanding products and removing repeated indices in orbit sums, keeping the odd factors in their given order. On $Z_n$ the normalized trace is evaluation at the origin, so $K=\Bp$ and the isomorphism just proved is the asserted restriction.
\end{proof}

\begin{theorem}\label{thm:higher}
Let $0\le j\le m$. For $\mathbf b=(b_1,\dots,b_j)$ with $0\le b_i\le n-1$ the restriction of forms to $\Bp$ and of sections to $Z_n$ induces an isomorphism
\[
R_n^{(m)}(\C^{2|j})_{\mathbf b}\ \cong\ H^0\Bigl(Z_n,\ P\otimes\OO(m-1)\otimes\bigotimes_{i=1}^j\bw^{b_i}\Bpd\Bigr),
\]
and the Frobenius series of both sides is
$\nabla^{m-j}\,\Delta'_{e_{n-1-b_1}}\cdots\Delta'_{e_{n-1-b_j}}\,e_n$. If $b_i\ge n$ for some $i$, then $R_n^{(m)}(\C^{2|j})_{\mathbf b}=0$.
\end{theorem}

\begin{proof}
When $j=m$, Proposition~\ref{prop:boundary} gives the isomorphism, and Theorem~\ref{thm:zerodelta} applied to the complementary exterior powers of $\Bp$ gives its character. Degrees above $n$ vanish in the exterior algebra. Setting some degrees to zero also proves the result for $j<m$. We give the direct proof in that range, which only needs the positive twist. Let $r=m-1\ge j$ and write $\mathcal L$ for the bundle on the right side. As in \eqref{eq:unwind}, with $\bw^b\Bpd\otimes\OO(1)\cong\bw^{n-1-b}\Bp$,
\begin{equation}\label{eq:unwind2}
\mathcal L\cong P\otimes\OO(r-j)\otimes\bigotimes_{i=1}^j\bw^{n-1-b_i}\Bp .
\end{equation}

\emph{The restriction to $Z_n$.} Put $G=H^0(H_n,\mathcal L)$ and $\mathfrak s=\C[X,Y]^{S_n}_+$. By \eqref{eq:unwind2} and \ref{H4}, the bundles $\mathcal L\otimes B^{\otimes k}$ have no higher cohomology, and the multiplication maps
\begin{equation}\label{eq:mults}
G\otimes\C[p]\to H^0(H_n,\mathcal L\otimes B),\qquad G\otimes\C[p]\otimes\C[p']\to H^0(H_n,\mathcal L\otimes B\otimes B)
\end{equation}
are surjective. The Koszul resolution \eqref{eq:koszul} gives an exact sequence
\[
H^0\bigl(H_n,\mathcal L\otimes B\otimes(\Bp\oplus\OO^2)\bigr)\xrightarrow{\ \mu\ }H^0(H_n,\mathcal L\otimes B)\to H^0(Z_n,\mathcal L)\to0 .
\]
The second map sends $g\otimes h$ to $h(0)\,g|_{Z_n}$, so $G\to H^0(Z_n,\mathcal L)$ is surjective. For a section $u$ of $\mathcal L\otimes B$ put $\av(u)=\frac1n\sum_iu(P_i)\in G$. Then
\[
\av(g\otimes h)=\tfrac1n\sum_ih(P_i)\,g\equiv h(0)\,g\pmod{\mathfrak sG}.
\]
By \eqref{eq:mults} the image of $\mu$ is spanned by the elements $x(g\otimes h)$, $y(g\otimes h)$ and $g\otimes h\bigl(h'-\frac1n\sum_ih'(P_i)\bigr)$, and $\av$ maps all of them to $\mathfrak sG$. If $g|_{Z_n}=0$, then $g\otimes1$ is in the image of $\mu$ and $g=\av(g\otimes1)\in\mathfrak sG$. Conversely $\mathfrak s$ vanishes on $Z_n$. Therefore
\begin{equation}\label{eq:GmodS}
H^0(Z_n,\mathcal L)=G/\mathfrak sG .
\end{equation}

\emph{The ideal $J_n(W)$.} Let $W=\C^{2|j}$ and $\cA=\cA_W$. By Lemma~\ref{lem:powers}, $(\cA^r)_{\mathbf b}=\Gamma_{r,\mathbf b}$ for every $\mathbf b$. Since $B^*=\OO\,\Tr\oplus\Bpd$, the restriction $\Gamma_{r,\mathbf b}\to G$ is surjective, and its kernel is the sum over $i$ of the products of $\sum_k\theta^{(i)}_k\in J_n(W)$ with $(\cA^r)_{\mathbf b^{(i)}}$, where $\mathbf b^{(i)}$ is obtained from $\mathbf b$ by lowering $b_i$ by one. With \eqref{eq:GmodS}, the map $(\cA^r)_{\mathbf b}\to H^0(Z_n,\mathcal L)$ is surjective, and its kernel is contained in $J_n(W)\cA^r$. For the converse, $J_n(W)$ is generated by the elements
\[
\sum_{k=1}^nh(P_k)\,\theta^{(i_1)}_k\cdots\theta^{(i_s)}_k,\qquad h\in\C[x,y],\quad i_1<\dots<i_s,\quad h(0)=0\text{ if }s=0
\]
\cite{OZ20}. As a section of $(B^*)^{\otimes s}$ this is $(\beta_1,\dots,\beta_s)\mapsto\Tr(h\beta_1\cdots\beta_s)$. At an ideal in $Z_n$ the elements of $\Bp$ are nilpotent, because the trace is $n$ times the value at the origin. So $h\beta_1\cdots\beta_s$ is nilpotent for $\beta_1,\dots,\beta_s\in\Bp$, and its trace is zero. Since $Z_n$ is reduced, $J_n(W)\cA^r$ restricts to zero.

\emph{Characters.} The twist by $\sgn^{\otimes r}$ in Lemma~\ref{lem:powers}\ref{pow-a} is the one in the definition of $R^{(m)}_n$. By \ref{H1}, $\mathcal L\cong\sgn\otimes P^*\otimes\OO(m-j)\otimes\bigotimes_i\bw^{n-1-b_i}\Bp$, and $\OO(1)$ has the fibre character $e_n[B_\mu]$ at $I_\mu$. Theorem~\ref{thm:zerodelta} gives the Frobenius series.

Finally let $b_i\ge n$. For $b_i>n$ the component of degree $b_i$ in $\Theta^{(i)}$ is zero. For $b_i=n$ one has $\bw^n\Bpd=0$, and the decomposition of $B^*$ shows that $(\cA^r)_{\mathbf b}\subseteq J_n(W)\cA^r$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:G}(i)}]
Put $c=\kappa_1$. By Theorem~\ref{thm:higher} with $j=c$,
\begin{equation}\label{eq:eperp}
\bigl((e_{b_1}^\perp\cdots e_{b_c}^\perp\otimes\Id)\cE_n^{(m)}\bigr)(q,t;Z)=\nabla^{m-c}\,\Delta'_{e_{n-1-b_1}}\cdots\Delta'_{e_{n-1-b_c}}e_n
\end{equation}
for all integers $b_i$: both sides are zero if some $b_i$ is negative or at least $n$, because $e_a[B_\mu-1]=0$ for $a\ge n$. The dual Jacobi--Trudi formula $s_\kappa=\det(e_{\kappa'_i-i+k})_{1\le i,k\le c}$ turns \eqref{eq:eperp} into
\[
\bigl((s_\kappa^\perp\otimes\Id)\cE_n^{(m)}\bigr)(q,t;Z)=\nabla^{m-c}\,\Delta'_g\,e_n,\qquad g=\det\bigl(e_{n-1-\kappa'_i+i-k}\bigr)_{1\le i,k\le c}.
\]
If $\kappa$ has at least $n$ parts, the first row of the determinant is zero. Otherwise reversing the order of the rows and columns shows that $g=s_\nu$ for the partition $\nu$ with the columns $\nu'_i=n-1-\kappa'_{c+1-i}$, $1\le i\le c$. Since $\nabla=\Delta'_{e_{n-1}}$ and $B_\mu-1$ has $n-1$ terms, $\nabla^{m-c}\Delta'_{s_\nu}=\Delta'_{s_\eta}$, where $\eta$ is obtained from $\nu$ by adding $m-c$ columns of length $n-1$. This is $\eta=\kappa^\vee$. The case $\kappa=(1^b)$ is $\nabla^{m-1}\Delta'_{e_{n-1-b}}e_n$, and $\nabla$ commutes with $\Delta'_{e_{n-1-b}}$.
\end{proof}

For $\kappa=(d)$ with $d\le m$ this gives the component of degree $d$ in a third commuting alphabet: its Frobenius series is $\Delta'_{s_\eta}e_n$ with $\eta=(m^{n-2},m-d)$. In general part (i) determines every $C^{(m)}_\lambda$ with $\lambda_3\le m$, because the functions $s_\lambda(q,t\,|\,u_1,\dots,u_m)$ with $\lambda_3\le m$ are linearly independent \cite{BR87}.

\subsection{The top degree of one anticommuting alphabet}\label{ss:top}
Let $V$ be a vector space of any finite dimension, $A=\Sym V$, $\mathsf S=A^{\otimes n}=\Sym(V\otimes\C^n)$, and let $\C^{0|1}$ be an odd line. Then
\[
\Sym\bigl((V\oplus\C^{0|1})\otimes\C^n\bigr)=\mathsf S\otimes\bw\Theta .
\]
Write $J$ and $\cA$ for the ideals $J_n(V\oplus\C^{0|1})$ and $\cA_{V\oplus\C^{0|1}}$ of this ring, $J_0=J_n(V)$ and $\cA_0=\cA_V$ for those of $\mathsf S$. For $\beta\in A$ let $\beta(P_i)\in \mathsf S$ be the image of $\beta$ in the $i$-th tensor factor, and put $p_\beta=\sum_i\beta(P_i)$.

Let $\mathsf E=\bigoplus_i\mathsf S\,\eps_i$ and regard $\theta_1,\dots,\theta_n$ as the dual basis. For $\omega\in\bw^p\mathsf E$ define $*\omega\in \mathsf S\otimes\bw^{n-p}\Theta$ by
\[
\omega\wedge\eta=(*\omega)(\eta)\;\eps_1\wedge\dots\wedge\eps_n\qquad(\eta\in\bw^{n-p}\mathsf E).
\]
For a form $\varphi$ let $\varphi\lrcorner$ be the contraction $\bw^p\mathsf E\to\bw^{p-\deg\varphi}\mathsf E$. Contracting the equation $\omega\wedge\eta=0$, $\eta\in\bw^{n-p+1}\mathsf E$, with $\theta_i$ gives $\theta_i\wedge*\omega=\pm*(\theta_i\lrcorner\omega)$, and therefore
\begin{equation}\label{eq:star}
\varphi\wedge*\omega=\pm*(\varphi\lrcorner\omega),
\end{equation}
with a sign that depends only on the degrees. For $\beta\in A$ put $\hat\beta=\sum_i\beta(P_i)\eps_i\in\mathsf E$, and let $e=\hat1=\sum_i\eps_i$ and $\tau=\sum_i\theta_i\in J$. Then
\[
*(\hat\beta_1\wedge\dots\wedge\hat\beta_p)=\sum_{|T|=n-p}\pm\det\bigl(\beta_k(P_a)\bigr)_{k\le p,\ a\notin T}\;\theta_T
\]
is alternating.

\begin{lemma}\label{lem:grassmann}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{gr-a} The component $\cA_b$ is spanned over $\mathsf S$ by the elements $*(\hat\beta_1\wedge\dots\wedge\hat\beta_{n-b})$ with $\beta_k\in A$.
\item\label{gr-b} $\cA^r=\cA_0^{\,r-1}\cA$ for $r\ge1$.
\item\label{gr-c} $\cA_n\subseteq J\cA$ and $\cA_{n-1}=\mathsf S\,{*e}+(J\cA)_{n-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $p=n-b$. The alternating elements of degree $b$ are spanned by the alternating sums $[\beta\,|\,\gamma]$ of the $S_n$-translates of
\[
\beta_1(P_1)\cdots\beta_p(P_p)\,\gamma_1(P_{p+1})\theta_{p+1}\cdots\gamma_b(P_n)\theta_n,\qquad\beta_k,\gamma_k\in A .
\]
It is symmetric in $\gamma_1,\dots,\gamma_b$. If all $\gamma_k=1$, it is a multiple of $*(\hat\beta_1\wedge\dots\wedge\hat\beta_p)$. For $\gamma\in A$ and $c<b$, multiplication by $p_\gamma$ gives
\begin{align*}
p_\gamma\,[\beta\,|\,\gamma_1,\dots,\gamma_c,1^{b-c}]={}&(b-c)\,[\beta\,|\,\gamma_1,\dots,\gamma_c,\gamma,1^{b-c-1}]\\
&+\sum_{k\le p}[\dots,\gamma\beta_k,\dots|\,\gamma_1,\dots,\gamma_c,1^{b-c}]+\sum_{k\le c}[\beta\,|\dots,\gamma\gamma_k,\dots,1^{b-c}],
\end{align*}
where $1^{b-c}$ stands for $b-c$ entries equal to one. Induction on $c$ shows that all alternating elements are in the span. By \eqref{eq:star}, $\theta_i\wedge*(\hat\beta_1\wedge\dots\wedge\hat\beta_p)$ is an $\mathsf S$-linear combination of elements of the same form. So the span is an ideal.

(b) By (a) it suffices to consider $*\omega\wedge*\omega'$ with $\omega\in\bw^p\mathsf E$ and $\omega'=\hat\beta_1\wedge\dots\wedge\hat\beta_{p'}$. By \eqref{eq:star} it is $\pm*(*\omega\lrcorner\omega')$, and
\[
*\omega\lrcorner\omega'=\sum_{|C|=n-p}\pm\,(*\omega)(\hat\beta_C)\;\hat\beta_{[p']\setminus C},\qquad\hat\beta_C=\bigwedge_{k\in C}\hat\beta_k .
\]
For $\omega$ of the form in (a), $(*\omega)(\hat\beta_C)$ is the determinant of $n$ elements of $A$ at the $n$ points and lies in $\cA_0$. So $\cA^2\subseteq\cA_0\cA$.

(c) By \eqref{eq:star} for $\varphi=\tau$ and $\omega=e\wedge\hat\beta$, with $\tau(e)=n$ and $\tau(\hat\beta)=p_\beta$,
\begin{equation}\label{eq:taue}
\tau\wedge*(e\wedge\hat\beta)=\pm\bigl(n\,{*\hat\beta}-p_\beta\,{*e}\bigr),\qquad \tau\wedge*e=\pm n\,\theta_1\wedge\dots\wedge\theta_n .
\end{equation}
The left sides are in $J\cA$. Now use (a) for $b=n-1$ and $b=n$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:G}(ii)}]
The component of degree $b$ in $\Theta$ of $R_n^{(m)}(V\oplus\C^{0|1})$ is $\bigoplus_\lambda\SF_\lambda(V\oplus\C^{0|1})_b\otimes C^{(m)}_\lambda$, and $\SF_\lambda(V\oplus\C^{0|1})_b$ has the $\GL(V)$-character $e_b^\perp s_\lambda$. Put $r=m-1$.

\emph{Degree $n$.} For $r\ge1$, Lemma~\ref{lem:grassmann}\ref{gr-b},\ref{gr-c} gives $(\cA^r)_n=\cA_0^{\,r-1}\cA_n\subseteq J\cA^r$. For $r=0$, $\theta_1\cdots\theta_n\in J$ by \eqref{eq:taue}. So $e_n^\perp s_\lambda=0$ whenever $C_\lambda^{(m)}\ne0$ and $\dim V$ is large, which means that $\lambda$ has fewer than $n$ parts.

\emph{Degree $n-1$, $r\ge1$.} By Lemma~\ref{lem:grassmann}, $(\cA^r)_{n-1}=\cA_0^{\,r-1}{*e}+(J\cA^r)_{n-1}$. Hence $a\mapsto a\,{*e}$ is a surjection
\begin{equation}\label{eq:topmap}
\sgn\otimes\cA_0^{\,r-1}\longrightarrow(\cA^r/J\cA^r)_{n-1},
\end{equation}
whose kernel contains $J_0\cA_0^{\,r-1}$. For a form $\eta$ of degree $n-1$ let $\phi(\eta)\in \mathsf S$ be defined by $\tau\wedge\eta=\phi(\eta)\,\theta_1\wedge\dots\wedge\theta_n$. By \eqref{eq:star}, $\phi(*\hat\beta)=\pm p_\beta$, in particular $\phi(*e)=\pm n$. We claim that
\begin{equation}\label{eq:phiJ}
\phi\bigl((J\cA^r)_{n-1}\bigr)\subseteq J_0\cA_0^{\,r-1}.
\end{equation}
The ideal $J$ is generated by the $p_\gamma$, $\gamma\in A$ homogeneous of positive degree, and by $\tau_\gamma=\sum_i\gamma(P_i)\theta_i$, $\gamma\in A$ homogeneous. So $(J\cA^r)_{n-1}$ is spanned by the elements $p_\gamma\,a\,{*\hat\beta}$ and $\tau_\gamma\wedge a\,{*(\hat\beta_1\wedge\hat\beta_2)}$ with $a\in\cA_0^{\,r-1}$. The value of $\phi$ on the first is $\pm a\,p_\gamma p_\beta$. On the second it is
\[
\pm a\,(\tau\wedge\tau_\gamma)(\hat\beta_1\wedge\hat\beta_2)=\pm a\,\bigl(p_{\beta_1}\,p_{\gamma\beta_2}-p_{\beta_2}\,p_{\gamma\beta_1}\bigr).
\]
If $\beta_1$ and $\beta_2$ are homogeneous and $\hat\beta_1\wedge\hat\beta_2\ne0$, one of them, say $\beta_2$, has positive degree, and then $p_{\beta_2},p_{\gamma\beta_2}\in J_0$. This proves \eqref{eq:phiJ}. If $a\,{*e}\in J\cA^r$, then $na=\pm\phi(a\,{*e})\in J_0\cA_0^{\,r-1}$. So \eqref{eq:topmap} induces an isomorphism
\[
(\cA^r/J\cA^r)_{n-1}\cong\sgn\otimes\cA_0^{\,r-1}/J_0\cA_0^{\,r-1}.
\]
After the twist by $\sgn^{\otimes(m-1)}$ the right side is $R_n^{(m-1)}(V)$. This is the statement for $m\ge2$.

\emph{Degree $n-1$, $r=0$.} The map $\phi$ is a surjection $\mathsf S\otimes\bw^{n-1}\Theta\to \mathsf S$ with kernel $\tau\wedge(\mathsf S\otimes\bw^{n-2}\Theta)\subseteq J$. The image of $J$ is generated by the $p_\gamma$, $\gamma$ homogeneous of positive degree, and by the values $\pm(\gamma(P_i)-\gamma(P_k))$ of $\phi$ at $\tau_\gamma\wedge\theta_{[n]\setminus\{i,k\}}$. The quotient is $\C$, spanned by the class of $*e$, on which $S_n$ acts by $\sgn$. So $(e_{n-1}^\perp\otimes\Id)\cE_n^{(1)}=1\otimes e_n$.
\end{proof}

\subsection{Four points}\label{ss:four}
\begin{proof}[Proof of Theorem~\textup{\ref{thm:G}(iii)}]
By part (ii), $C_\lambda^{(m)}=0$ unless $\lambda$ has at most three parts, and $e_3^\perp s_\lambda=s_{\lambda-(1,1,1)}$ if $\lambda$ has three parts and is zero otherwise. So
\[
C^{(m)}_{(\lambda_1,\lambda_2,\lambda_3)}\cong C^{(m-1)}_{(\lambda_1-1,\lambda_2-1,\lambda_3-1)}\qquad(m\ge1,\ \lambda_3\ge1),
\]
with $C^{(0)}_\varnothing=\sgn$ and $C^{(0)}_\lambda=0$ for $\lambda\ne\varnothing$. Hence $C^{(m)}_\lambda\cong C^{(m-i)}_{(\lambda_1-i,\lambda_2-i)}$ for $i=\lambda_3\le m$, and $C^{(m)}_\lambda=0$ for $\lambda_3>m$. For partitions $\nu$ with at most two parts, $\sum_\nu s_\nu(q,t)\Fr_{C_\nu^{(k)}}=\nabla^ke_4$ by Theorem~\ref{thm:higher} with $j=0$.
\end{proof}

For $m=2$ the coefficient of $s_{1111}$ in $\cE^{(2)}_4$ is
\[
s_{12}+s_{10,1}+s_{9,1}+s_{8,2}+s_{7,2}+s_{6,3}+s_{6,2}+s_{4,4}\ +\ s_{7,1,1}+s_{5,2,1}+s_{4,2,1}\ +\ s_{2,2,2},
\]
as in Bergeron's table for the partition $(6,4,2)$ \cite[Section~3]{Be25}. 

\begin{proof}[Proof of Theorem~\textup{\ref{thm:G}(iv)}]
Write $K_n(m)$ for the right side of \eqref{eq:tamari}. The coefficient of $p_\lambda$ is a polynomial in $m$ of degree at most $\ell(\lambda)-2+n$; for $\ell(\lambda)=1$ the factor $(mn+1)^{-1}$ cancels against $\binom{(m+1)n}n$. For $n\ge2$ all coefficients vanish at $m=-1$, and $K_n(0)=\sum_\lambda(-1)^{n-\ell(\lambda)}p_\lambda/z_\lambda=e_n$.

For $\nabla^me_n=\sum_\nu s_\nu(q,t)F^{(m)}_\nu$ put $L_n(m)=\sum_\nu s_\nu(1,1,1)F^{(m)}_\nu$. Since $s_{(\nu_1+i,\nu_2+i,i)}(1,1,1)=s_\nu(1,1,1)$, parts (ii) and (iii) give
\[
\cE_n^{(m)}(1,1,1;Z)=L_n(m)\quad(n\le3),\qquad \cE_4^{(m)}(1,1,1;Z)=\sum_{i=0}^mL_4(i).
\]
So the claim is $L_n(m)=K_n(m)$ for $n\le3$ and $L_4(m)=K_4(m)-K_4(m-1)$, for all $m\ge0$. We show that $L_n(m)$ is a polynomial in $m$ of degree at most $n+1$. Since $s_\nu(1,1,1)=\frac12(\nu_1+2)(\nu_2+1)(\nu_1-\nu_2+1)$,
\begin{equation}\label{eq:diffop}
L_n(m)=\tfrac14\bigl(q\partial_q-t\partial_t\bigr)\bigl(q\partial_q+1\bigr)\bigl(t\partial_t+1\bigr)\Bigl((q-t)\nabla^me_n\Bigr)\Big|_{q=t=1}.
\end{equation}
The derivatives in \eqref{eq:diffop} have order at most three in $\log q$ and $\log t$. They are determined by the coefficients of $\epsilon^k$, $k\le3$, for $q=e^{a\epsilon}$, $t=e^{c\epsilon}$ with generic $a,c$. In $\nabla^me_n=\sum_\mu e_n[B_\mu]^m\,M\Pi_\mu B_\mu\Ht_\mu/w_\mu$ the factor $e_n[B_\mu]^m$ is $\exp(m\epsilon N_\mu)$ with $N_\mu$ linear in $a$ and $c$, and $(q-t)M\Pi_\mu/w_\mu$ has a pole of order at most $2n-(1+2+n-1)=n-2$ at $\epsilon=0$. So the coefficient of $\epsilon^k$ in $(q-t)\nabla^me_n$ is a polynomial in $m$ of degree at most $k+n-2$. Both sides of the claim are therefore polynomials in $m$ of degree at most $n+1$, and it suffices to compare them for $0\le m\le n+1$. For $m=0$ both sides are $e_n$. The other values follow from the Schur expansions of $\nabla^me_n$ for $1\le m\le n+1$. The values of $L_4(m)$ are
\[
\begin{array}{c|rrrrr}
m&s_4&s_{31}&s_{22}&s_{211}&s_{1111}\\\hline
1&1&19&29&72&67\\
2&67&483&490&1010&635\\
3&635&3387&2989&5649&2982\\
4&2982&13726&11292&20304&9705\\
5&9705&40935&32285&56210&25201
\end{array}
\]
in agreement with $K_4(m)-K_4(m-1)$. The coefficient of $p_1^n/n!$ in $K_n(m)$ is $(m+1)^n(mn+1)^{n-2}$, the total dimension.
\end{proof}

\subsection{A realization for every Schur index}
Here is the representation underlying the full rectangle formula. For a partition $\eta$ of length at most $n-1$ choose $m\ge\max(1,\eta_1)$ and put $\kappa=\eta^\vee$. Write $U$ for the standard $m$-dimensional space and $\Pi U$ for the same space in odd parity. Then
\[
 \Fr_{\operatorname{Hom}_{\GL(U)}
  (\SF_{\kappa'}U,\,R_n^{(m)}(\C^2\oplus\Pi U))}
       =\Delta'_{s_\eta}e_n .
\]
Indeed the coefficient of $s_{\kappa'}[U]$ in $s_\lambda(q,t\,|\,U)$ is $s_{\lambda/\kappa}(q,t)$. Thus Theorem~\ref{thm:G}(i) computes precisely the indicated multiplicity space. In particular $\kappa=(m)$ extracts a determinant in the odd variables and gives the degree-$m$ part in the third commuting alphabet. The same space of multiplicities, as a bigraded $S_n$-module, occurs for every allowed choice of $m$ after complementing in the new rectangle.

\subsection{A direct formula for the multiplicities}\label{ss:shift}
Theorem~\ref{thm:G} gives every skew in a rectangle. We can also isolate each individual multiplicity space by removing two letters from the eigenvalue alphabet. For a partition $\eta$, define
\[
 \mathsf{D}_\eta\Ht_\mu=s_\eta[B_\mu-1-q-t]\Ht_\mu .
\]
The subtraction is plethystic. If $\mu$ is a row or a column, one of the two letters being removed is absent. These two exceptional eigenvalues determine where positivity can break down.

\begin{theorem}\label{thm:shift}
Let $n\ge3$ and $\ell(\rho)\le n-1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item For $\ell(\eta)\le n-2$ the expansion of $\mathsf{D}_\eta\Delta'_{s_\rho}e_n$ in $s_{(a,b)}(q,t)s_\nu[Z]$ has nonnegative integer coefficients.
\item Let $m\ge1$, $\ell(\lambda)\le n-1$, $\lambda_3\le d\le\min(\lambda_2,m)$, and put $\gamma=(\lambda_3,\ldots,\lambda_{n-1})$ with zeros appended. Write $\eta$ for the complement of $\gamma$ in $(d^{n-3})$, rotated by $180^\circ$. Then
\begin{equation}\label{eq:directmult}
 \Fr_{C^{(m)}_\lambda}
 =[s_{(\lambda_1-d,\lambda_2-d)}(q,t)]\,\mathsf{D}_\eta\nabla^{m-d}e_n .
\end{equation}
Thus one may take $d=\lambda_3$ for every $\lambda$ detected by Theorem~\ref{thm:G}\textup{(i)}.
\item Suppose $\ell(\eta)=n-2+k$ with $k\ge0$. If $\eta_{n-1}\ge2$ the answer is zero. Otherwise write
$\eta=(\beta_1+1,\ldots,\beta_{n-2}+1,1^k)$.
Put $b(\alpha)=\sum_i(i-1)\alpha_i$ and
\[
 u=|\rho|+b(\rho)+2|\beta|+b(\beta),\qquad
 v=\binom n2+(n-1)(|\rho|+|\beta|)-b(\rho)-b(\beta).
\]
The expansion in \textup{(i)} is nonnegative if and only if $k\le u$ for even $k$, or $k\ge v$ for odd $k$.
\end{enumerate}
\end{theorem}

\begin{proof}
First take $\ell(\eta)\le n-3$. Choose $d\ge\eta_1$, $c\ge\rho_1$ and let $\kappa$ be the complement of $\rho$ in $(c^{n-1})$. Empty rectangles are allowed. Apply $s_\kappa^\perp$ in the first alphabet of $\cE_n^{(c+d)}$, writing $A_\lambda[Z]$ for the resulting coefficients of $s_\lambda$. These are Schur positive by the Littlewood--Richardson rule. Evaluate in two even variables $q,t$ and $d$ odd variables $U=(u_1,\ldots,u_d)$. By \eqref{eq:eperp} and dual Jacobi--Trudi the result is
\begin{equation}\label{eq:moreodd}
 \sum_\lambda s_\lambda(q,t\,|\,U)A_\lambda
 =\sum_{\mu\vdash n} a_\mu \Ht_\mu
       \prod_{j=1}^d\prod_{z\in B_\mu-1}(u_j+z),
 \qquad \Delta'_{s_\rho}e_n=\sum_\mu a_\mu\Ht_\mu .
\end{equation}
Indeed each of the $d$ extra elementary skews contributes its own complementary elementary operator. The remaining $c$ columns give $s_\rho$ as in the proof of Theorem~\ref{thm:G}\textup{(i)}. For $d=0$ the assertion reduces to Theorem~\ref{thm:B} and Theorem~\ref{thm:G}.

Divide both sides by $\prod_j(u_j+q)(u_j+t)$ and expand at infinity in each $u_j$. After multiplying by $\det(u_i^{d-j})$, take the coefficient of $\prod_i u_i^{\gamma'_i+d-i}$, where $\gamma$ is complementary to $\eta$ in $(d^{n-3})$. On the right the divided product is
\[
 \left(\prod_j u_j\right)^{n-3}
 \sum_{\alpha:\,\alpha_1\le d}s_{\alpha'}[U^{-1}]\,
                     s_\alpha[B_\mu-1-q-t].
\]
By the alternant formula precisely $\alpha=\eta$ contributes. On the left, terms with $\lambda_3>d$ vanish. For $\lambda_2<d$, each $s_{\xi'}[U]$ in the expansion of $s_\lambda(q,t\,|\,U)$ has $\xi'_d\le1$. In each monomial of its alternant at least one exponent is at most one, so division makes that exponent negative. All such terms disappear. For $\lambda_2\ge d\ge\lambda_3$ the factorization of Berele and Regev \cite{BR87} cancels the divisor, leaving
$s_{(\lambda_1-d,\lambda_2-d)}(q,t)s_{(\lambda_3,\lambda_4,\ldots)'}[U]$.
Consequently
\begin{equation}\label{eq:allshift}
 \mathsf{D}_\eta\Delta'_{s_\rho}e_n
    =\sum_{a\ge b\ge0}s_{(a,b)}(q,t)\,A_{(d+a,d+b,\gamma)} .
\end{equation}
This proves positivity in the stated range of the calculation. Set $c=m-d$ and $\rho=(c^{n-1})$. Then $\kappa$ is empty and $\Delta'_{s_\rho}=\nabla^c$, proving \eqref{eq:directmult}.

If $\ell(\eta)\ge n-2$, only the row and column fixed points survive, since every other $B_\mu-1-q-t$ consists of $n-3$ ordinary letters. At the row the alphabet is $q^2+\cdots+q^{n-1}-t$. The supersymmetric hook condition gives zero when $\eta_{n-1}\ge2$. Otherwise the factorization gives
\[
 s_\eta[q^2+\cdots+q^{n-1}-t]
   =(-t)^k s_\beta(q^2,\ldots,q^{n-1})\prod_{i=2}^{n-1}(q^i-t).
\]
The row coefficient of $e_n$ is $\prod_{i=1}^{n-1}(q^i-t)^{-1}$ by the Macdonald expansion. Add the transposed term and put
\[
 P(z)=s_\rho(z,\ldots,z^{n-1})s_\beta(z^2,\ldots,z^{n-1})
        \Ht_{(n)}[Z;z,0]=\sum_i z^i P_i[Z].
\]
The answer is
\begin{equation}\label{eq:twopoints}
 (-1)^k\frac{t^kP(q)-q^kP(t)}{q-t}
 =(-1)^k\sum_{i>k}(qt)^k h_{i-k-1}(q,t)P_i
    +(-1)^{k+1}\sum_{i<k}(qt)^i h_{k-i-1}(q,t)P_i .
\end{equation}
All $P_i$ are Schur positive. Their extreme degrees are $u,v$, by the smallest and largest tableau weights and the degrees $0,\binom n2$ of the ordinary coinvariant algebra. Different $i$ give different total degrees, so the two signs cannot cancel. This proves \textup{(iii)} and completes \textup{(i)} at $k=0$.
\end{proof}

The bound $n-2$ in part \textup{(i)} is sharp uniformly in $\rho$. Already $\eta=(1^{n-1})$ and $\rho=\varnothing$ give a negative coefficient in the sign component. Products of primed Schur operators may replace $\Delta'_{s_\rho}$ in \textup{(i)} by Littlewood--Richardson. The same is true for unprimed Schur operators, since their extra letter is $1$. Products of the operators $\mathsf{D}_{\eta}$ are allowed whenever the sum of the lengths of their indices is at most $n-2$.

\section{Any number of alphabets}\label{sec:any}

In this section $m=1$. We write $C_\lambda=C_\lambda^{(1)}$, so $R_n(V)=\Sym(V\otimes\C^n)/J_n(V)=\bigoplus_\lambda\SF_\lambda V\otimes C_\lambda$. Since $\cH_n(V)$ is the annihilator of $J_n(V^*)$ and $S_n$-modules are self-dual, the $\SF_\lambda V$-isotypic component of $\cH_n(V)$ is isomorphic to $\SF_\lambda V\otimes C_\lambda$.

\subsection{The support}\label{ss:support}
Let $\mathfrak h$ be the quotient of $\C^n=\bigoplus_i\C\,\delta_i$ by the line of $S_n$-invariants. The image of $\sum_i\delta_i^2$ in $\Sym^2\mathfrak h$ is nondegenerate, and its stabilizer is the orthogonal group $\mathrm O(n-1)\supset S_n$. For a partition $\lambda$ with $\lambda'_1+\lambda'_2\le n-1$ let $E_\lambda\subset\SF_\lambda\mathfrak h$ be the irreducible representation of $\mathrm O(n-1)$ on the traceless tensors \cite{Wey46}.

\begin{proposition}\label{prop:support}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{supp-a} If $\lambda'_1+\lambda'_2\ge n$, then $C_\lambda=0$. If $\lambda'_1+\lambda'_2\le n-1$, then $C_\lambda$ is a quotient of the restriction of $E_\lambda$ to $S_n$, and it is equal to this restriction if $\lambda_1\le2$.
\item\label{supp-b} If $C_\lambda=0$ and $\lambda\subseteq\mu$, then $C_\mu=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The polarizations of $p_1$ and $p_2$ lie in $J_n(V)$. The quotient of $\Sym(V\otimes\C^n)$ by the polarizations of $p_1$ is $\Sym(V\otimes\mathfrak h)$. The polarizations of $p_2$ generate the ideal of the $\mathrm O(n-1)$-invariants without constant term \cite{Wey46}, and by \cite{How89}
\[
\Sym(V\otimes\mathfrak h)\big/\bigl(\Sym(V\otimes\mathfrak h)^{\mathrm O(n-1)}_+\bigr)\cong\bigoplus_{\lambda'_1+\lambda'_2\le n-1}\SF_\lambda V\otimes E_\lambda .
\]
Since $R_n(V)$ is a quotient of this module, the first two statements follow. As in Lemma~\ref{lem:functor}, the decomposition also holds for superspaces. For $V=\C^{0|2}$ with odd variables $\theta_i,\theta'_i$ the ideal $J_n(V)$ is generated by $\sum_i\theta_i$, $\sum_i\theta'_i$ and $\sum_i\theta_i\theta'_i$, which are polarizations of $p_1$ and $p_2$. So $C_\lambda\cong E_\lambda$ whenever $\SF_\lambda(\C^{0|2})\ne0$, that is, for $\lambda_1\le2$.

(b) By Cauchy's formula $\Sym(V\otimes\C^n)=\bigoplus_\lambda\SF_\lambda V\otimes\SF_\lambda\C^n$, and $C_\lambda=0$ means that $J_n(V)$ contains $\SF_\lambda V\otimes\SF_\lambda\C^n$. The ideal generated by this subspace contains $\SF_\mu V\otimes\SF_\mu\C^n$ for all $\mu\supseteq\lambda$ \cite{DEP80}.
\end{proof}

For $\lambda_1\le2$ the first part is the theorem of Kim and Rhoades on two anticommuting alphabets \cite{KR22}. Theorem~\ref{thm:H}(i) is a restatement of the proposition.

\subsection{At most six points}\label{ss:six}
\begin{proof}[Proof of Theorem~\textup{\ref{thm:H}} for $n\le6$]
If $\lambda_3\ge2$, then $\lambda'_1,\lambda'_2\ge3$ and $\lambda'_1+\lambda'_2\ge6>n-1$. By Proposition~\ref{prop:support}, $C_\lambda=0$. So $\lambda_3\le1$ for all $\lambda$ with $C_\lambda\ne0$, and Theorem~\ref{thm:F}(ii) gives parts (ii) and (iii).

For $n=5$ and $n=6$ we expanded the symmetric functions $\Delta'_{e_a}e_n$ and computed all $C_\lambda$ by the formulas in Section~\ref{ss:mult}. The sum $\sum_\lambda s_\lambda(1,1,1)\Fr_{C_\lambda}$ is \eqref{eq:tamari} with $m=1$, of dimension $6912$ and $153664$. For $n\le4$ part (iv) is contained in Theorem~\ref{thm:G}(iv).
\end{proof}

\begin{table}[t]
\centering\small
\begin{tabular}{c|rrrrrr}
\toprule
$\dim V$&$1$&$2$&$3$&$4$&$5$&$6$\\
\midrule
$n=2$&$2$&$3$&$4$&$5$&$6$&$7$\\
$n=3$&$6$&$16$&$32$&$55$&$86$&$126$\\
$n=4$&$24$&$125$&$400$&$996$&$2123$&$4067$\\
$n=5$&$120$&$1296$&$6912$&$25769$&$77035$&$197927$\\
$n=6$&$720$&$16807$&$153664$&$877403$&$3751076$&$13153046$\\
$n=7$&$5040$&$262144$&$4194304$&$37290243$&$231245808$&$1120686360$\\
\bottomrule
\end{tabular}
\caption{The dimensions of the diagonal coinvariants $R_n(V)$ and of the diagonal harmonics $\cH_n(V)$. The first three columns are $n!$, $(n+1)^{n-1}$ and $2^n(n+1)^{n-2}$.}
\label{tab:alphabets}
\end{table}

\subsection{Highest weight vectors}\label{ss:hwv}
Let $\mathcal H_a\subset\C[x_1,\dots,x_n]$ be the space of $S_n$-harmonic polynomials of degree $a$, that is, of all $h$ with $\sum_i\partial_{x_i}^kh=0$ for $k\ge1$. For $b\ge c$ let $\mathcal S_{b,c}\subset\C[y_1,\dots,y_n,z_1,\dots,z_n]$ be the span of the products of $c$ determinants $\det\bigl(1,y,z\bigr)_{ijk}$ with rows $(1,y_i,z_i),(1,y_j,z_j),(1,y_k,z_k)$ and $b-c$ differences $y_i-y_j$.

\begin{lemma}\label{lem:hwv}
For $\lambda=(a,b,c)$ one has $C_\lambda\cong\bigl\{f\in\mathcal H_a\otimes\mathcal S_{b,c}:\ \sum_ix_i\,\partial_{y_i}f=0\bigr\}$.
\end{lemma}

\begin{proof}
Let $V$ be spanned by the alphabets $x,y,z$. Then $C_\lambda$ is isomorphic to the space of highest weight vectors of weight $\lambda$ in $\cH_n(V)$. These are the polynomials $f$ of degree $(a,b,c)$ in $x,y,z$ with
\[
E_{xy}f=E_{yz}f=0,\qquad P_{rst}f=0\quad(r+s+t>0),
\]
where $E_{xy}=\sum_ix_i\partial_{y_i}$, $E_{yz}=\sum_iy_i\partial_{z_i}$ and $P_{rst}=\sum_i\partial_{x_i}^r\partial_{y_i}^s\partial_{z_i}^t$. Since
\[
[E_{xy},P_{rst}]=-r\,P_{r-1,s+1,t},\qquad[E_{yz},P_{rst}]=-s\,P_{r,s-1,t+1},
\]
the equations $P_{k00}f=0$, $k\ge1$, and $E_{xy}f=E_{yz}f=0$ imply all the others. So the condition is $f\in\mathcal H_a\otimes\C[y,z]$ and $E_{xy}f=E_{yz}f=0$. The equations $P_{010}f=P_{001}f=0$ say that $f$ is invariant under translations of $y$ and of $z$. The translation invariant polynomials of degree $(b,c)$ that are killed by $E_{yz}$ are the highest weight vectors for $\GL_2$ in the polynomials in the differences $y_i-y_j$, $z_i-z_j$, and these are spanned by products of minors \cite{Wey46}, that is, by $\mathcal S_{b,c}$.
\end{proof}

\subsection{Seven points}\label{ss:seven}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round]
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (0.000,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (0.191,3.541) {1};
\fill[fill={rgb,255:red,213;green,225;blue,232},draw=white,line width=0.35pt] (0.381,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (0.572,3.541) {6};
\fill[fill={rgb,255:red,203;green,216;blue,224},draw=white,line width=0.35pt] (0.381,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (0.572,3.921) {15};
\fill[fill={rgb,255:red,199;green,213;blue,222},draw=white,line width=0.35pt] (0.762,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (0.953,3.541) {20};
\fill[fill={rgb,255:red,175;green,194;blue,205},draw=white,line width=0.35pt] (0.762,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (0.953,3.921) {64};
\fill[fill={rgb,255:red,168;green,188;blue,200},draw=white,line width=0.35pt] (0.762,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (0.953,4.303) {84};
\fill[fill={rgb,255:red,181;green,199;blue,210},draw=white,line width=0.35pt] (1.143,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (1.333,3.541) {49};
\fill[fill={rgb,255:red,144;green,169;blue,185},draw=white,line width=0.35pt] (1.143,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (1.333,3.921) {169};
\fill[fill={rgb,255:red,123;green,152;blue,170},draw=white,line width=0.35pt] (1.143,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (1.333,4.303) {280};
\fill[fill={rgb,255:red,128;green,156;blue,173},draw=white,line width=0.35pt] (1.143,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (1.333,4.684) {251};
\fill[fill={rgb,255:red,163;green,185;blue,197},draw=white,line width=0.35pt] (1.524,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (1.715,3.541) {98};
\fill[fill={rgb,255:red,114;green,145;blue,163},draw=white,line width=0.35pt] (1.524,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (1.715,3.921) {343};
\fill[fill={rgb,255:red,87;green,121;blue,142},draw=white,line width=0.35pt] (1.524,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (1.715,4.303) {595};
\fill[fill={rgb,255:red,83;green,118;blue,139},draw=white,line width=0.35pt] (1.524,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (1.715,4.684) {637};
\fill[fill={rgb,255:red,110;green,142;blue,160},draw=white,line width=0.35pt] (1.524,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (1.715,5.065) {371};
\fill[fill={rgb,255:red,144;green,169;blue,185},draw=white,line width=0.35pt] (1.905,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (2.095,3.541) {169};
\fill[fill={rgb,255:red,88;green,122;blue,143},draw=white,line width=0.35pt] (1.905,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (2.095,3.921) {581};
\fill[fill={rgb,255:red,56;green,95;blue,118},draw=white,line width=0.35pt] (1.905,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (2.095,4.303) {979};
\fill[fill={rgb,255:red,53;green,92;blue,116},draw=white,line width=0.35pt] (1.905,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (2.095,4.684) {1028};
\fill[fill={rgb,255:red,80;green,116;blue,137},draw=white,line width=0.35pt] (1.905,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (2.095,5.065) {665};
\fill[fill={rgb,255:red,130;green,158;blue,175},draw=white,line width=0.35pt] (1.905,5.255) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (2.095,5.446) {238};
\fill[fill={rgb,255:red,126;green,155;blue,172},draw=white,line width=0.35pt] (2.286,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (2.477,3.541) {259};
\fill[fill={rgb,255:red,65;green,103;blue,125},draw=white,line width=0.35pt] (2.286,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (2.477,3.921) {852};
\fill[fill={rgb,255:red,34;green,76;blue,101},draw=white,line width=0.35pt] (2.286,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (2.477,4.303) {1330};
\fill[fill={rgb,255:red,38;green,80;blue,104},draw=white,line width=0.35pt] (2.286,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (2.477,4.684) {1261};
\fill[fill={rgb,255:red,74;green,111;blue,132},draw=white,line width=0.35pt] (2.286,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (2.477,5.065) {737};
\fill[fill={rgb,255:red,125;green,154;blue,171},draw=white,line width=0.35pt] (2.286,5.255) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (2.477,5.446) {267};
\fill[fill={rgb,255:red,179;green,197;blue,208},draw=white,line width=0.35pt] (2.286,5.636) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (2.477,5.827) {55};
\fill[fill={rgb,255:red,112;green,143;blue,162},draw=white,line width=0.35pt] (2.667,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (2.857,3.541) {359};
\fill[fill={rgb,255:red,48;green,88;blue,112},draw=white,line width=0.35pt] (2.667,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (2.857,3.921) {1104};
\fill[fill={rgb,255:red,22;green,66;blue,92},draw=white,line width=0.35pt] (2.667,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (2.857,4.303) {1539};
\fill[fill={rgb,255:red,39;green,80;blue,105},draw=white,line width=0.35pt] (2.667,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (2.857,4.684) {1247};
\fill[fill={rgb,255:red,87;green,121;blue,142},draw=white,line width=0.35pt] (2.667,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (2.857,5.065) {595};
\fill[fill={rgb,255:red,145;green,170;blue,185},draw=white,line width=0.35pt] (2.667,5.255) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (2.857,5.446) {168};
\fill[fill={rgb,255:red,194;green,209;blue,218},draw=white,line width=0.35pt] (2.667,5.636) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (2.857,5.827) {27};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (2.667,6.017) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (2.857,6.207) {1};
\fill[fill={rgb,255:red,101;green,133;blue,153},draw=white,line width=0.35pt] (3.048,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (3.239,3.541) {455};
\fill[fill={rgb,255:red,37;green,79;blue,103},draw=white,line width=0.35pt] (3.048,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (3.239,3.921) {1280};
\fill[fill={rgb,255:red,22;green,66;blue,92},draw=white,line width=0.35pt] (3.048,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (3.239,4.303) {1541};
\fill[fill={rgb,255:red,53;green,92;blue,116},draw=white,line width=0.35pt] (3.048,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (3.239,4.684) {1024};
\fill[fill={rgb,255:red,109;green,141;blue,160},draw=white,line width=0.35pt] (3.048,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (3.239,5.065) {377};
\fill[fill={rgb,255:red,170;green,190;blue,202},draw=white,line width=0.35pt] (3.048,5.255) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (3.239,5.446) {76};
\fill[fill={rgb,255:red,212;green,224;blue,231},draw=white,line width=0.35pt] (3.048,5.636) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (3.239,5.827) {7};
\fill[fill={rgb,255:red,93;green,127;blue,147},draw=white,line width=0.35pt] (3.429,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (3.620,3.541) {531};
\fill[fill={rgb,255:red,33;green,76;blue,101},draw=white,line width=0.35pt] (3.429,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (3.620,3.921) {1337};
\fill[fill={rgb,255:red,33;green,75;blue,100},draw=white,line width=0.35pt] (3.429,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (3.620,4.303) {1345};
\fill[fill={rgb,255:red,77;green,113;blue,134},draw=white,line width=0.35pt] (3.429,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (3.620,4.684) {708};
\fill[fill={rgb,255:red,139;green,165;blue,181},draw=white,line width=0.35pt] (3.429,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (3.620,5.065) {195};
\fill[fill={rgb,255:red,194;green,209;blue,218},draw=white,line width=0.35pt] (3.429,5.255) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (3.620,5.446) {27};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (3.429,5.636) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (3.620,5.827) {1};
\fill[fill={rgb,255:red,89;green,123;blue,144},draw=white,line width=0.35pt] (3.810,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.000,3.541) {573};
\fill[fill={rgb,255:red,38;green,80;blue,104},draw=white,line width=0.35pt] (3.810,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (4.000,3.921) {1261};
\fill[fill={rgb,255:red,53;green,92;blue,116},draw=white,line width=0.35pt] (3.810,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (4.000,4.303) {1024};
\fill[fill={rgb,255:red,105;green,137;blue,157},draw=white,line width=0.35pt] (3.810,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.000,4.684) {412};
\fill[fill={rgb,255:red,168;green,188;blue,201},draw=white,line width=0.35pt] (3.810,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (4.000,5.065) {83};
\fill[fill={rgb,255:red,212;green,224;blue,231},draw=white,line width=0.35pt] (3.810,5.255) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (4.000,5.446) {7};
\fill[fill={rgb,255:red,89;green,123;blue,144},draw=white,line width=0.35pt] (4.191,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.381,3.541) {573};
\fill[fill={rgb,255:red,50;green,90;blue,113},draw=white,line width=0.35pt] (4.191,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (4.381,3.921) {1073};
\fill[fill={rgb,255:red,79;green,115;blue,136},draw=white,line width=0.35pt] (4.191,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.381,4.303) {679};
\fill[fill={rgb,255:red,137;green,164;blue,180},draw=white,line width=0.35pt] (4.191,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (4.381,4.684) {201};
\fill[fill={rgb,255:red,193;green,208;blue,218},draw=white,line width=0.35pt] (4.191,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (4.381,5.065) {28};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (4.191,5.255) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (4.381,5.446) {1};
\fill[fill={rgb,255:red,93;green,127;blue,147},draw=white,line width=0.35pt] (4.572,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.763,3.541) {531};
\fill[fill={rgb,255:red,68;green,105;blue,127},draw=white,line width=0.35pt] (4.572,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.763,3.921) {821};
\fill[fill={rgb,255:red,108;green,139;blue,158},draw=white,line width=0.35pt] (4.572,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.763,4.303) {392};
\fill[fill={rgb,255:red,168;green,188;blue,201},draw=white,line width=0.35pt] (4.572,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (4.763,4.684) {83};
\fill[fill={rgb,255:red,212;green,224;blue,231},draw=white,line width=0.35pt] (4.572,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (4.763,5.065) {7};
\fill[fill={rgb,255:red,101;green,133;blue,153},draw=white,line width=0.35pt] (4.953,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (5.144,3.541) {455};
\fill[fill={rgb,255:red,90;green,124;blue,145},draw=white,line width=0.35pt] (4.953,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (5.144,3.921) {560};
\fill[fill={rgb,255:red,139;green,165;blue,181},draw=white,line width=0.35pt] (4.953,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.144,4.303) {195};
\fill[fill={rgb,255:red,193;green,208;blue,218},draw=white,line width=0.35pt] (4.953,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.144,4.684) {28};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (4.953,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.144,5.065) {1};
\fill[fill={rgb,255:red,112;green,143;blue,162},draw=white,line width=0.35pt] (5.334,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (5.524,3.541) {359};
\fill[fill={rgb,255:red,115;green,145;blue,164},draw=white,line width=0.35pt] (5.334,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (5.524,3.921) {336};
\fill[fill={rgb,255:red,168;green,189;blue,201},draw=white,line width=0.35pt] (5.334,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.524,4.303) {82};
\fill[fill={rgb,255:red,212;green,224;blue,231},draw=white,line width=0.35pt] (5.334,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.524,4.684) {7};
\fill[fill={rgb,255:red,126;green,155;blue,172},draw=white,line width=0.35pt] (5.715,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (5.905,3.541) {259};
\fill[fill={rgb,255:red,143;green,169;blue,184},draw=white,line width=0.35pt] (5.715,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.905,3.921) {174};
\fill[fill={rgb,255:red,193;green,208;blue,218},draw=white,line width=0.35pt] (5.715,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.905,4.303) {28};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (5.715,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.905,4.684) {1};
\fill[fill={rgb,255:red,144;green,169;blue,185},draw=white,line width=0.35pt] (6.096,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.287,3.541) {169};
\fill[fill={rgb,255:red,170;green,190;blue,202},draw=white,line width=0.35pt] (6.096,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.287,3.921) {76};
\fill[fill={rgb,255:red,212;green,224;blue,231},draw=white,line width=0.35pt] (6.096,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.287,4.303) {7};
\fill[fill={rgb,255:red,163;green,185;blue,197},draw=white,line width=0.35pt] (6.477,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.668,3.541) {98};
\fill[fill={rgb,255:red,194;green,209;blue,218},draw=white,line width=0.35pt] (6.477,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.668,3.921) {27};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (6.477,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.668,4.303) {1};
\fill[fill={rgb,255:red,181;green,199;blue,210},draw=white,line width=0.35pt] (6.858,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (7.049,3.541) {49};
\fill[fill={rgb,255:red,212;green,224;blue,231},draw=white,line width=0.35pt] (6.858,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (7.049,3.921) {7};
\fill[fill={rgb,255:red,199;green,213;blue,222},draw=white,line width=0.35pt] (7.239,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (7.429,3.541) {20};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (7.239,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (7.429,3.921) {1};
\fill[fill={rgb,255:red,213;green,225;blue,232},draw=white,line width=0.35pt] (7.620,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (7.811,3.541) {6};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (8.001,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (8.191,3.541) {1};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (0.191,3.280) {0};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (1.333,3.280) {3};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (2.477,3.280) {6};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (3.620,3.280) {9};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (4.763,3.280) {12};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (5.905,3.280) {15};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (7.049,3.280) {18};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (8.191,3.280) {21};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (-0.070,3.541) {0};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (-0.070,3.921) {1};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (-0.070,4.303) {2};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (-0.070,4.684) {3};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (-0.070,5.065) {4};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (-0.070,5.446) {5};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (-0.070,5.827) {6};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (-0.070,6.207) {7};
\fill[fill={rgb,255:red,199;green,213;blue,222},draw=white,line width=0.35pt] (8.950,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (9.140,3.541) {20};
\fill[fill={rgb,255:red,166;green,187;blue,199},draw=white,line width=0.35pt] (9.331,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (9.521,3.541) {90};
\fill[fill={rgb,255:red,151;green,175;blue,189},draw=white,line width=0.35pt] (9.331,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (9.521,3.921) {140};
\fill[fill={rgb,255:red,130;green,158;blue,175},draw=white,line width=0.35pt] (9.712,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (9.902,3.541) {237};
\fill[fill={rgb,255:red,101;green,134;blue,154},draw=white,line width=0.35pt] (9.712,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (9.902,3.921) {448};
\fill[fill={rgb,255:red,110;green,142;blue,160},draw=white,line width=0.35pt] (9.712,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (9.902,4.303) {371};
\fill[fill={rgb,255:red,100;green,133;blue,152},draw=white,line width=0.35pt] (10.093,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (10.284,3.541) {461};
\fill[fill={rgb,255:red,66;green,103;blue,126},draw=white,line width=0.35pt] (10.093,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (10.284,3.921) {847};
\fill[fill={rgb,255:red,73;green,110;blue,132},draw=white,line width=0.35pt] (10.093,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (10.284,4.303) {750};
\fill[fill={rgb,255:red,120;green,150;blue,168},draw=white,line width=0.35pt] (10.093,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (10.284,4.684) {294};
\fill[fill={rgb,255:red,75;green,112;blue,133},draw=white,line width=0.35pt] (10.474,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (10.665,3.541) {722};
\fill[fill={rgb,255:red,43;green,84;blue,108},draw=white,line width=0.35pt] (10.474,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (10.665,3.921) {1176};
\fill[fill={rgb,255:red,61;green,99;blue,122},draw=white,line width=0.35pt] (10.474,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (10.665,4.303) {911};
\fill[fill={rgb,255:red,115;green,145;blue,164},draw=white,line width=0.35pt] (10.474,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (10.665,4.684) {336};
\fill[fill={rgb,255:red,181;green,199;blue,210},draw=white,line width=0.35pt] (10.474,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (10.665,5.065) {49};
\fill[fill={rgb,255:red,58;green,97;blue,120},draw=white,line width=0.35pt] (10.855,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (11.045,3.541) {946};
\fill[fill={rgb,255:red,37;green,78;blue,103},draw=white,line width=0.35pt] (10.855,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (11.045,3.921) {1282};
\fill[fill={rgb,255:red,69;green,107;blue,129},draw=white,line width=0.35pt] (10.855,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (11.045,4.303) {798};
\fill[fill={rgb,255:red,132;green,159;blue,176},draw=white,line width=0.35pt] (10.855,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (11.045,4.684) {229};
\fill[fill={rgb,255:red,194;green,209;blue,218},draw=white,line width=0.35pt] (10.855,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (11.045,5.065) {27};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (10.855,5.255) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (11.045,5.446) {1};
\fill[fill={rgb,255:red,51;green,90;blue,114},draw=white,line width=0.35pt] (11.236,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (11.426,3.541) {1059};
\fill[fill={rgb,255:red,46;green,87;blue,111},draw=white,line width=0.35pt] (11.236,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (11.426,3.921) {1128};
\fill[fill={rgb,255:red,93;green,127;blue,147},draw=white,line width=0.35pt] (11.236,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (11.426,4.303) {525};
\fill[fill={rgb,255:red,161;green,183;blue,196},draw=white,line width=0.35pt] (11.236,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (11.426,4.684) {104};
\fill[fill={rgb,255:red,212;green,224;blue,231},draw=white,line width=0.35pt] (11.236,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (11.426,5.065) {7};
\fill[fill={rgb,255:red,53;green,93;blue,116},draw=white,line width=0.35pt] (11.617,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{3.7}{4.3}\selectfont,text=white,inner sep=0] at (11.807,3.541) {1023};
\fill[fill={rgb,255:red,68;green,105;blue,127},draw=white,line width=0.35pt] (11.617,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (11.807,3.921) {819};
\fill[fill={rgb,255:red,124;green,153;blue,171},draw=white,line width=0.35pt] (11.617,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (11.807,4.303) {271};
\fill[fill={rgb,255:red,189;green,205;blue,215},draw=white,line width=0.35pt] (11.617,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (11.807,4.684) {35};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (11.617,4.874) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (11.807,5.065) {1};
\fill[fill={rgb,255:red,65;green,103;blue,125},draw=white,line width=0.35pt] (11.998,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (12.188,3.541) {855};
\fill[fill={rgb,255:red,96;green,130;blue,150},draw=white,line width=0.35pt] (11.998,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (12.188,3.921) {496};
\fill[fill={rgb,255:red,159;green,182;blue,195},draw=white,line width=0.35pt] (11.998,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (12.188,4.303) {110};
\fill[fill={rgb,255:red,211;green,223;blue,230},draw=white,line width=0.35pt] (11.998,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (12.188,4.684) {8};
\fill[fill={rgb,255:red,85;green,120;blue,141},draw=white,line width=0.35pt] (12.379,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (12.569,3.541) {615};
\fill[fill={rgb,255:red,128;green,156;blue,173},draw=white,line width=0.35pt] (12.379,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (12.569,3.921) {251};
\fill[fill={rgb,255:red,189;green,205;blue,215},draw=white,line width=0.35pt] (12.379,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (12.569,4.303) {35};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (12.379,4.493) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (12.569,4.684) {1};
\fill[fill={rgb,255:red,109;green,141;blue,160},draw=white,line width=0.35pt] (12.760,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (12.950,3.541) {377};
\fill[fill={rgb,255:red,161;green,183;blue,196},draw=white,line width=0.35pt] (12.760,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (12.950,3.921) {104};
\fill[fill={rgb,255:red,211;green,223;blue,230},draw=white,line width=0.35pt] (12.760,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (12.950,4.303) {8};
\fill[fill={rgb,255:red,139;green,165;blue,181},draw=white,line width=0.35pt] (13.141,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (13.331,3.541) {195};
\fill[fill={rgb,255:red,189;green,206;blue,215},draw=white,line width=0.35pt] (13.141,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (13.331,3.921) {34};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (13.141,4.112) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (13.331,4.303) {1};
\fill[fill={rgb,255:red,168;green,188;blue,201},draw=white,line width=0.35pt] (13.522,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (13.712,3.541) {83};
\fill[fill={rgb,255:red,211;green,223;blue,230},draw=white,line width=0.35pt] (13.522,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (13.712,3.921) {8};
\fill[fill={rgb,255:red,193;green,208;blue,218},draw=white,line width=0.35pt] (13.903,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (14.093,3.541) {28};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (13.903,3.731) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (14.093,3.921) {1};
\fill[fill={rgb,255:red,212;green,224;blue,231},draw=white,line width=0.35pt] (14.284,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (14.474,3.541) {7};
\fill[fill={rgb,255:red,225;green,234;blue,240},draw=white,line width=0.35pt] (14.665,3.350) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (14.855,3.541) {1};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (9.140,3.280) {1};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (10.284,3.280) {4};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (11.426,3.280) {7};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (12.569,3.280) {10};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (13.712,3.280) {13};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (14.855,3.280) {16};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (8.880,3.541) {1};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (8.880,3.921) {2};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (8.880,4.303) {3};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (8.880,4.684) {4};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (8.880,5.065) {5};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (8.880,5.446) {6};
\fill[fill={rgb,255:red,192;green,149;blue,91},draw=white,line width=0.35pt] (3.900,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (4.090,1.390) {70};
\fill[fill={rgb,255:red,149;green,102;blue,42},draw=white,line width=0.35pt] (4.281,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.471,1.390) {196};
\fill[fill={rgb,255:red,161;green,115;blue,56},draw=white,line width=0.35pt] (4.281,1.581) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.471,1.772) {154};
\fill[fill={rgb,255:red,130;green,80;blue,20},draw=white,line width=0.35pt] (4.662,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.853,1.390) {280};
\fill[fill={rgb,255:red,148;green,100;blue,40},draw=white,line width=0.35pt] (4.662,1.581) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (4.853,1.772) {203};
\fill[fill={rgb,255:red,205;green,167;blue,114},draw=white,line width=0.35pt] (4.662,1.962) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (4.853,2.152) {41};
\fill[fill={rgb,255:red,131;green,82;blue,22},draw=white,line width=0.35pt] (5.043,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (5.234,1.390) {273};
\fill[fill={rgb,255:red,163;green,117;blue,58},draw=white,line width=0.35pt] (5.043,1.581) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (5.234,1.772) {148};
\fill[fill={rgb,255:red,216;green,186;blue,143},draw=white,line width=0.35pt] (5.043,1.962) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.234,2.152) {21};
\fill[fill={rgb,255:red,148;green,100;blue,40},draw=white,line width=0.35pt] (5.424,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (5.614,1.390) {203};
\fill[fill={rgb,255:red,189;green,146;blue,87},draw=white,line width=0.35pt] (5.424,1.581) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.614,1.772) {76};
\fill[fill={rgb,255:red,229;green,207;blue,176},draw=white,line width=0.35pt] (5.424,1.962) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.614,2.152) {7};
\fill[fill={rgb,255:red,172;green,127;blue,68},draw=white,line width=0.35pt] (5.805,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=white,inner sep=0] at (5.995,1.390) {119};
\fill[fill={rgb,255:red,213;green,179;blue,133},draw=white,line width=0.35pt] (5.805,1.581) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.995,1.772) {27};
\fill[fill={rgb,255:red,241;green,227;blue,207},draw=white,line width=0.35pt] (5.805,1.962) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (5.995,2.152) {1};
\fill[fill={rgb,255:red,199;green,157;blue,99},draw=white,line width=0.35pt] (6.186,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.377,1.390) {56};
\fill[fill={rgb,255:red,229;green,207;blue,176},draw=white,line width=0.35pt] (6.186,1.581) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.377,1.772) {7};
\fill[fill={rgb,255:red,216;green,186;blue,143},draw=white,line width=0.35pt] (6.567,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.758,1.390) {21};
\fill[fill={rgb,255:red,241;green,227;blue,207},draw=white,line width=0.35pt] (6.567,1.581) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (6.758,1.772) {1};
\fill[fill={rgb,255:red,230;green,209;blue,179},draw=white,line width=0.35pt] (6.948,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (7.139,1.390) {6};
\fill[fill={rgb,255:red,241;green,227;blue,207},draw=white,line width=0.35pt] (7.329,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (7.520,1.390) {1};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (4.090,1.130) {2};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (4.471,1.130) {3};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (4.853,1.130) {4};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (5.234,1.130) {5};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (5.614,1.130) {6};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (5.995,1.130) {7};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (6.377,1.130) {8};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (6.758,1.130) {9};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (7.139,1.130) {10};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (7.520,1.130) {11};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (3.830,1.390) {2};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (3.830,1.772) {3};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (3.830,2.152) {4};
\fill[fill={rgb,255:red,211;green,177;blue,130},draw=white,line width=0.35pt] (9.350,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (9.540,1.390) {29};
\fill[fill={rgb,255:red,217;green,187;blue,145},draw=white,line width=0.35pt] (9.731,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (9.921,1.390) {20};
\fill[fill={rgb,255:red,241;green,227;blue,207},draw=white,line width=0.35pt] (9.731,1.581) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (9.921,1.772) {1};
\fill[fill={rgb,255:red,230;green,209;blue,179},draw=white,line width=0.35pt] (10.112,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (10.303,1.390) {6};
\fill[fill={rgb,255:red,241;green,227;blue,207},draw=white,line width=0.35pt] (10.493,1.200) rectangle ++(0.381,0.381);
\node[font=\fontsize{4.4}{4.3}\selectfont,text=black!80,inner sep=0] at (10.684,1.390) {1};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (9.540,1.130) {3};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (9.921,1.130) {4};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (10.303,1.130) {5};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=north] at (10.684,1.130) {6};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (9.280,1.390) {3};
\node[font=\fontsize{6}{6}\selectfont,text=black!70,inner sep=0,anchor=east] at (9.280,1.772) {4};
\node[anchor=west,font=\footnotesize,text=accblue,align=left] at (5.400,6.100) {$\lambda_3=0$\\[1pt]{\bfseries 3\,489\,872}};
\node[anchor=west,font=\footnotesize,text=accblue,align=left] at (12.100,5.500) {$\lambda_3=1$\\[1pt]{\bfseries 682\,767}};
\node[anchor=west,font=\footnotesize,text=accamber,align=left] at (7.100,2.200) {$\lambda_3=2$\\[1pt]{\bfseries 21\,527}};
\node[anchor=west,font=\footnotesize,text=accamber,align=left] at (11.000,1.650) {$\lambda_3=3$\\[1pt]{\bfseries 138}};
\node[font=\footnotesize,text=black!75,anchor=west] at (8.432,3.190) {$\lambda_1$};
\node[font=\footnotesize,text=black!75,anchor=south] at (-0.130,6.418) {$\lambda_2$};
\node[anchor=west,align=left,font=\small] at (-0.15,1.75) {$2^7\cdot8^5=\mathbf{4\,194\,304}$};
\end{tikzpicture}

\caption{The diagonal harmonics of seven points in three alphabets. The cell $(\lambda_1,\lambda_2)$ in the diagram for $\lambda_3$ shows the multiplicity $\dim C_\lambda$ of the $\GL_3$-representation $\SF_\lambda\C^3$. The number at each diagram is $\sum\dim\SF_\lambda\C^3\cdot\dim C_\lambda$. The blue part is given by one anticommuting alphabet (Theorem~\ref{thm:F}).}
\label{fig:seven}
\end{figure}
\begin{proof}[Proof of Theorem~\textup{\ref{thm:H}} for $n=7$]
By Theorem~\ref{thm:F}(ii) the components with $\lambda_3\le1$ are generated by the Vandermonde determinant and are given by \eqref{eq:extract}. If $C_\lambda\ne0$ and $\lambda_3\ge2$, then $\lambda'_1+\lambda'_2\le6$ gives $\lambda'_1=\lambda'_2=3$, so $\lambda=(a,b,c)$ with $c\ge2$. For these $\lambda$ and every irreducible character $\chi$ of $S_7$ we computed two numbers modulo the prime $2^{31}-1$.

\emph{Upper bound.} By Lemma~\ref{lem:hwv} the multiplicity of $\chi$ in $C_\lambda$ is the dimension of the kernel of $E_{xy}$ on $c_\chi(\mathcal H_a\otimes\mathcal S_{b,c})$, where $c_\chi$ is a Young symmetrizer. The dimension of this space is known from the characters. The rank of $E_{xy}$ on it is at least the rank modulo a prime of the values of $E_{xy}f$ at given points, for elements $f=c_\chi(h\otimes e)$ with derivatives $h$ of $\Delta_7(x)$ and products $e$ as in the definition of $\mathcal S_{b,c}$.

\emph{Lower bound.} Let $\cE_7(V)=\bigoplus_\lambda\SF_\lambda V\otimes M_\lambda$, so $\dim M_\lambda\le\dim C_\lambda$. By Proposition~\ref{prop:several}, $M_\lambda\cong Q_\lambda$. The products of $c$ determinants $\det(1,x,y,z)_{ijkl}$, $b-c$ determinants $\det(1,x,y)_{ijk}$ and $a-b$ differences $x_i-x_j$ span the highest weight vectors of weight $\lambda$ in $\Sym(V\otimes\C^7)$ modulo the ideal of the polarizations of $p_1$, which lies in the kernel of $\sigma_V$. So the multiplicity of $\chi$ in $Q_\lambda$ is the rank of $\sigma_V$ on the span of the elements $c_\chi f$ with such products $f$. It is at least the rank modulo a prime of a matrix of values of linear functionals on the elements $\sigma_V(c_\chi f)$.

The files \texttt{highest\_weight.cpp} and \texttt{check\_seven\_points.py} in the ancillary directory implement these two tests. The first uses a fixed seed to choose derivatives, minors and evaluation points. Every rank used is witnessed by independent rows modulo the prime. The second computes the source multiplicity from the ordinary harmonic character and the two-row Schur functor on the reflection representation. The two bounds agree in all cases. The result is $C_\lambda\ne0$ for the $26$ partitions with $\lambda_3\ge2$ that are contained in one of
\[
(11,2,2),\quad(9,3,2),\quad(7,4,2),\quad(6,3,3),\quad(4,4,3),
\]
with the dimensions in Figure~\ref{fig:seven}, and $C_\lambda=0$ for
\[
\lambda=(12,2,2),\ (10,3,2),\ (8,4,2),\ (5,5,2),\ (7,3,3),\ (5,4,3),\ (4,4,4).
\]
Every other $\lambda$ with $\lambda_3\ge2$ and three rows contains one of these seven partitions, so $C_\lambda=0$ by Proposition~\ref{prop:support}\ref{supp-b}. Since $M_\lambda\cong C_\lambda$ in all cases, $\cH_7(V)=\cE_7(V)$ for every $V$. The components with $\lambda_3\le1$ contribute $4172639$ to the dimension in three alphabets and the $26$ others contribute $21665$. The sum $\sum_\lambda s_\lambda(1,1,1)\Fr_{C_\lambda}$ is \eqref{eq:tamari} with $n=7$ and $m=1$.
\end{proof}

The first component that is not determined by one anticommuting alphabet is $\lambda=(2,2,2)$. By Proposition~\ref{prop:support}\ref{supp-a} it is the restriction of $E_{(2,2,2)}$ from $\mathrm O(6)$ to $S_7$, with Frobenius series $s_{43}+s_{331}+s_{322}+s_{2221}$ and dimension $70$.

\section{Generation and the second skew identity}\label{sec:second}

In the ordinary Vandermonde replace the column of power $a$ by an inert column $\eta=(\eta_i)$. Write $M_a$ for the space generated by the same derivatives and polarizations in the ordinary rows. Total differentiation gives the next seed up to a nonzero scalar. Put $M_n=0$, $S_a=M_a/M_{a+1}$, and use brackets for the stable character with row and label alphabets. Setting $\eta_i=1$ gives the trace $S_0\to\cE_n$.

For $\lambda\vdash d$ write
\begin{equation}\label{eq:budget}
 e_j(\lambda)=\sum_i(\lambda_i-2j-1)_+,\qquad
 L(\lambda)=\min_{j\ge0}\left\lceil
                 \frac{jd+e_j(\lambda)}{j+1}\right\rceil ,
 \qquad u_+=\max(u,0).
\end{equation}
In particular $L(\lambda)\le d-\ell(\lambda)$ by taking $j=0$. Adding a box increases $L$ by at most one.

\begin{maintheorem}\label{thm:second}
For $\lambda\vdash d$, $\mu\vdash n$ and $n\ge2$, the following assertions hold in the component $(\lambda,\mu)$.
\[
\begin{array}{ll}
 \mu_1>L(\lambda)&\cE_n=\cH_n,\\[2pt]
 \mu_1>L(\lambda)+1&S_0\xrightarrow{\ \mathrm{trace}\ }\cE_n
                                       \text{ is an isomorphism},\\[2pt]
 \mu_1>L(\lambda)+2&e_1^\perp[S_0]=[M_1]
                               =\sum_{a=1}^{n-1}[S_a].
\end{array}
\]
In the last line $e_1^\perp$ acts on the row alphabet. In all three lines we may replace $L(\lambda)$ by the smaller of itself and $\min_j((n-\mu_1+1)j+e_j(\lambda))$. Alternatively the three conclusions hold respectively for $d\le n-\mu_2$, $d\le n-\mu_2-2$ and $d\le n-\mu_2-3$. In particular the first and last assertions hold at every label if $n>d+L(\lambda)$ and $n>d+L(\lambda)+3$, respectively.
\end{maintheorem}

The last line is Bergeron's second skew identity \cite[Conjecture~1.3, (20)]{Be22}. For instance if $\lambda=(3^l)$ then $L(\lambda)=\lceil3l/2\rceil$. More generally, for a partition with at most $h$ boxes after the first three columns the bound is at most $\lceil(d+h)/2\rceil$. The choice of $j$ in \eqref{eq:budget} allows the columns to grow with the degree.

\subsection{Interpolation}

\begin{lemma}\label{lem:budget}
Choose $p$ active labels among $N=m+p$, $m\ge1$. For each row take an independent polynomial $c_a(T)$ of degree less than $N$ with zero constant term. In the ordinary coinvariant ring
$C_N=\C[z_1,\ldots,z_N]/(e_1,\ldots,e_N)$ with the coefficients of these polynomials adjoined, the substitution
\[
                 X_{ai}\longmapsto c_a(z_i),\qquad 1\le i\le p ,
\]
is injective on the row component $\lambda$ of the polynomial ring on the active labels if $m>L(\lambda)$. The bound $m>(p+1)j+e_j(\lambda)$ for any one $j$ also suffices, as does $m>d-t$ if every monomial uses at least $t$ labels.
\end{lemma}

\begin{proof}
Take a nonzero polynomial of this type and set all active labels outside a minimal support to zero. In the target, quotient by the corresponding roots. We are left with $u$ active labels, $m$ others and every word using all $u$. Constants are immediate. Multilinearize in the rows, preserving supports. Choose a word assigning the slots to labels with nonzero coefficient and lexicographically largest multiplicity vector $(r_1,\ldots,r_u)$. For each slot assigned to $i$ take
\[
                 c(T)=T\prod_{h>i}^{u}(T-z_h).
\]
Only that word survives. In fact each slot can only move to an earlier label, and the first change in the counts would increase the vector. Up to a nonzero constant the result is
\[
                   F=\prod_i z_i^{r_i}\prod_{i<h}(z_i-z_h)^{r_i}.
\]

Choose integers $v_i\ge0$ with
\begin{equation}\label{eq:paircost}
       v_i+v_h\ge r_i-1\quad(i<h),\qquad
       r_i+\sum_{h\ne i}v_h\le m\quad(1\le i\le u).
\end{equation}
Put $a_i=1+v_i$ and multiply $F$ by
\[
 G=\prod_i z_i^{m-r_i-\sum_{h\ne i}v_h}
          \prod_{i<h}(z_i-z_h)^{a_i+a_h-1-r_i}.
\]
The alternating coefficient at $m,m+1,\ldots,m+u-1$ of $FG$ is, up to sign,
\[
 \operatorname{CT}\frac{FG\prod_{i<h}(1-z_h/z_i)}
                           {\prod_i z_i^{m+i-1}}
  =\pm\operatorname{CT}\prod_{i\ne h}(1-z_i/z_h)^{a_i}
  =\pm\frac{(\sum_i a_i)!}{\prod_i a_i!}.
\]
Here $\operatorname{CT}$ takes the constant term and the last equality is Dyson's identity \cite{Good}. Indeed each pair contributes the monomial $z_i^{a_h-1}z_h^{a_i}$ on converting to the directed factors. Multiplying by powers $0,\ldots,m-1$ on the other labels gives a nonzero alternation in Vandermonde degree. Every element of the symmetric ideal in that degree alternates to zero, since there are no alternants of smaller degree.

It remains to make the choice in \eqref{eq:paircost}. Taking $v_i=r_i-1$ works if $m>d-u$. For each $j\ge0$ we can instead take
\[
                      v_i=j+(r_i-2j-1)_+ .
\]
Then $v_h\ge j$ and $r_i-v_i\le j+1$. The second bound holds for $m>(u+1)j+e_j(\lambda)$, since the decreasing rearrangement of the weight $(r_i)$ is dominated by $\lambda$ by the Cauchy decomposition. In particular the sum of the positive parts above a fixed threshold cannot increase. Finally
\[
           \min(d-u,(u+1)j+e_j(\lambda))
                  \le\left\lfloor\frac{jd+j+e_j(\lambda)}{j+1}\right\rfloor
                  =\left\lceil\frac{jd+e_j(\lambda)}{j+1}\right\rceil
\]
by taking the weighted average. This proves both assertions.
\end{proof}

\subsection{The first degree of relations}

The interpolation bound for a prescribed support misses one degree in each Specht module. At this degree we use alternation before setting any roots to zero.

\begin{lemma}\label{lem:columns}
On $p$ active labels of type $\tau\vdash p$ the substitution of Lemma~\ref{lem:budget} is injective through degree $m+p-\tau_1$. This holds also for $m=0$ if $p>0$. We may include one extra active label fixed by $S_p$, increasing the total number of roots by one and keeping the same bound.
\end{lemma}
\begin{proof}
Use $\tau_1=0$ for the empty partition. Put $a=\tau_1$, $u=p-a$. Each word uses at least $u$ of the $p$ labels, since the permutations of its unused labels fix it. By Pieri this is necessary for its orbit to contain $\tau$. If $m=0$, the same support bound leaves only degree $u$ to consider, apart from constants. Otherwise Lemma~\ref{lem:budget} leaves just degree $d=m+u$ and words of minimum support $u$. At that support the extra label, if present, is unused. When $u=0$ a nonzero homogeneous polynomial of positive degree has larger support, so assume $u>0$.

Suppose a copy of $S^\tau$ lies in the kernel. Restrict to a set of $u$ labels on which this copy has nonzero restriction, setting all other active columns to zero. Fill a tableau of shape $\tau$ with these labels below the first row. Its polytabloid has nonzero restriction. Indeed the restriction map factors through averaging on the first row and is equivariant on the remaining letters. The fixed space of that row is the irreducible of shape $(\tau_2,\tau_3,\ldots)$ by Pieri. The average of the polytabloid is nonzero since the original tabloid has coefficient one.

Write $f$ for the image of this polytabloid before restriction. After substitution it is alternating in each tableau column. Divide by the product of the column Vandermondes. The quotient still vanishes in the ordinary coinvariant ring. In fact one may alternate the coefficients of an expression in the elementary generators of the ideal and divide each alternating coefficient separately. Set the first-row roots and the extra root, if present, to zero. This gives a relation in $C_d$. Multiply back the column Vandermondes below the first row. Each remaining root has lost one factor, so for the nonzero restriction $f_0$ we have
\[
                     \frac{f_0(c(z))}{z_1\cdots z_u}=0
                                  \quad\text{in } C_d[c].
\]
The division here takes place on polynomial representatives. Every word of $f_0$ uses all $u$ labels. The interpolation in Lemma~\ref{lem:budget} now gives $F/(z_1\cdots z_u)$, with the same notation. Powers through $u$ are available even when $m=0$, since $a\ge1$. Take $v_i=r_i-1$ in that proof. Each left side of the second inequality in \eqref{eq:paircost} decreases by one, to $d-u=m$. Thus the same nonzero constant term gives a contradiction.
\end{proof}

Consequently for $\mu\ne(n)$ the ordinary substitution is faithful throughout the range preceding the first relations of \cite[Theorems~10.8--10.9]{Erc26}. The determinant test also applies to the two adjacent degrees needed for the inert column.

\subsection{A distinguished label}
\begin{proof}[Proof of Theorem~\ref{thm:second}]
Take a set $B$ of $m$ labels and write $A=[n]\setminus B$. In the dual of the full harmonics, invariants under $S_B$ are represented by polynomials on $A$. Indeed the polarized sums on $B$ can be replaced by their negatives on $A$, and products of the sums span by induction on the number of distinct indices. The same assertion holds for the quotient dual to $\cE_n$. By the substitution description of Section~\ref{sec:vandermonde}, Lemma~\ref{lem:budget} proves that the two invariant spaces are the entire polynomial component on $A$ when $m>L(\lambda)$. As $S^\mu$ has $S_B$-invariants for $m=\mu_1$, this gives generation.

Add a label $0$ and use the cofactor
\[
          \sum_{i=0}^n(-1)^i\eta_i\Delta_{\{0,\ldots,n\}\setminus i}.
\]
Its operator space restricts to $M_0$ on setting $X_0=\eta_0=0$, where $X_i$ denotes the column of all ordinary coordinates. The inverse replaces $X_i,\eta_i$ by $X_i-X_0,\eta_i-\eta_0$. Indeed the cofactor and its descendants are invariant under the two translations. For ordinary translations, commuting a total derivative past a polarization gives a positive invariant derivative, which kills every complementary Vandermonde and hence its descendants by the same commutator. The inert translation follows by a repeated constant column. The polarizations descend, and differentiation at $0$ becomes negative total differentiation. The sum of the images of these derivatives is precisely $M_1$. To see this upstairs, all derivatives at $0$ commute past a polarization up to derivatives at $0$ of positive order. Conversely those images form a stable subspace by the same commutator, and the first derivative of the seed gives the required seed downstairs. This argument also proves stability under adding rows, so we may test multiplication by a coordinate in a fresh row.

The graded dual of this cofactor space is the image of
\begin{equation}\label{eq:inertimage}
                (f_i)_i\longmapsto\sum_{i=0}^n z_i^n f_i(c(z))
                     \quad\text{in }C_{n+1}[c].
\end{equation}
Here $f_i$ is a polynomial in the columns other than $i$, and the fixed shift $n$ is suppressed. In fact $\partial_{x_i}^n$ on $\Delta_{n+1}$ gives the signed complementary Vandermonde with a common scalar. Normal ordering as in Section~\ref{sec:vandermonde} applies to the cofactor, since the higher polarizations in the source row kill each summand. Also $z_i^{n+1}=0$ and multiplication by $z_i^n$ identifies the coinvariants on its complement with its image, by the ordinary coinvariant basis.

On $S_B$-invariants we may take just $i\in A^+=A\cup\{0\}$ and $f_i$ on $A^+\setminus i$. For $i\in B$, average first over $B\setminus i$ and eliminate the symmetric sums on that set on the complement of $i$. The resulting common coefficient on $A^+$ can be moved to the other terms by $\sum z_i^n=0$.

The dual of $S_0$ is the common kernel of the coordinates at zero. By using a fresh row with polynomial $T$, this is the kernel of $z_0$ on \eqref{eq:inertimage}. For $i\in A$ multiply any vector in that kernel by $\prod_{j\in A^+\setminus i}z_j$. This includes $z_0$ and isolates the $i$th coefficient. Deleting $i$ leaves the test of $f_i$ on $p=|A|$ active roots multiplied by their product. That product reduces the number of symmetric labels from $m$ to $m-1$.

For the last assertion, the active subring is $\C[z_1,\ldots,z_p]/(h_{m+1},\ldots,h_{m+p})$ by inversion of the elementary series and freeness over the elementary functions of the remaining roots. Its length is $(m+p)!/m!$. Multiplication by $z_1\cdots z_p$ kills $h_m$ by the complete function recurrence. Modulo this product the last relation is redundant by the same recurrence, so the quotient has length $p(m+1)\cdots(m+p-1)$ by the degrees of the homogeneous parameters. Subtraction gives $(m+p-1)!/(m-1)!$, proving the assertion for $p>0$.

For $m>L(\lambda)+1$, Lemma~\ref{lem:budget} now forces each $f_i=0$ for $i\in A$. The term at zero is exactly the dual trace and is killed by $z_0$. This proves the second assertion. Moreover the remaining terms of \eqref{eq:inertimage}, modulo the term at zero, are independent. Renaming $0$ as $i$ in each of them identifies the invariant dual of $M_1$ in row type $\lambda$ with the corresponding component of
\[
                  \C^A\otimes\operatorname{Sym}(V\otimes\C^A)
\]
in dual row variables. If $A$ is empty this space is zero. For $m>L(\lambda)+2$ the trace assertion and the first assertion apply to every row shape one box above $\lambda$. Taking degree one in a new row in those polynomial components gives precisely the same character by Pieri.

This proves the equality after applying $h_m^\perp$ in the label alphabet for every such $m$. Descend in $m$. Among label shapes of first part $m$ this operation simply deletes the first row, and smaller first parts give zero. This proves the third assertion. For the refinement depending on $n-\mu_1$ use the second test of Lemma~\ref{lem:budget} with $p=n-m$. Its bound increases by at most one on adding a box and decreases weakly in the descent from larger $m$.

For the alternative bounds keep the $S_A$-type $\tau=(\mu_2,\mu_3,\ldots)$ in the calculation. Lemma~\ref{lem:columns} gives $d\le m+p-\tau_1=n-\mu_2$ in the ordinary case. In the isolated coefficient with $i\ne0$ the $p-1$ letters of $A\setminus i$ have first part at most $\tau_1$ by branching. The extra active label is zero. After the product test there are $m-1$ symmetric labels, giving the bound $(m-1)+(p-1)-\tau_1=n-\mu_2-2$. For $m=1$, when $p=1$ this bound is negative, and otherwise Lemma~\ref{lem:columns} applies with no symmetric labels. Skewing costs one more degree. Descending in the first part still works since $s_\tau$ in $h_m^\perp s_\nu$ implies $\nu_2\le\tau_1$.

Finally a monomial in ordinary degree $d$ uses at most $d$ labels, or $d+1$ with one inert entry or an extra linear row. Pieri then gives the two all-label bounds.
\end{proof}

\subsection*{Open question}
For all $n$ and every number of rows, is the full space of diagonal harmonics generated by the Vandermonde under partial differentiation and higher polarization?

\end{document}